\documentclass{article}

\usepackage{arxiv}
\usepackage{paper}
\RequirePackage{amsthm}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\N}{\mathbb{N}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\Bo}{\{0,1\}}
\newcommand{\Ftwo}{\mathbb{F}_2}
\newcommand{\monus}{\mathbin{\dot{-}}}
\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\eps}{\varepsilon}
\newcommand{\vr}{\operatorname{var}}
\newcommand{\vars}{\operatorname{vars}}
\newcommand{\lit}{\operatorname{lit}}
\newcommand{\Cl}{\operatorname{Cl}}
\newcommand{\scope}{\operatorname{scope}}
\newcommand{\exb}{\operatorname{ex}}
\newcommand{\plays}{\operatorname{plays}}
\newcommand{\pack}{\operatorname{pack}}
\newcommand{\Ker}{\operatorname{Ker}}
\newcommand{\pins}{\operatorname{pins}}
\newcommand{\forb}{\operatorname{forb}}
\newcommand{\Fal}{\mathcal{F}}
\newcommand{\Fails}{\Psi}
\newcommand{\Cube}{\mathcal{Q}}
\newcommand{\Sp}{\mathcal{S}}
\newcommand{\ov}[3]{#1[#2\mapsto #3]}
\newcommand{\inn}[2]{#1^{\langle #2\rangle}}
\newcommand{\out}[2]{#1^{\langle\neg #2\rangle}}
\newcommand{\litW}[2]{\lit_{#2}(#1)}
\newcommand{\Budget}{\mathrm{Budget}}
\newcommand{\lad}{\operatorname{lad}}
\newcommand{\sel}{\operatorname{sel}}
\newcommand{\Cell}{\mathsf{Cell}}
\newcommand{\Keys}{\mathsf{Key}}
\newcommand{\Inp}{\mathsf{In}}
\newcommand{\Ch}{\mathsf{Ch}}
\newcommand{\Tb}{\mathsf{Tb}}
\newcommand{\Pf}{\mathsf{Pf}}
\newcommand{\slot}{\operatorname{slot}}
\newcommand{\esc}{\mathsf{esc}}
\newcommand{\dis}{\mathsf{dis}}
\newcommand{\usev}{\mathsf{use}}
\newcommand{\axv}{\mathsf{ax}}
\newcommand{\dig}{\mathsf{dig}}
\newcommand{\DNF}{\mathrm{DNF}}
\newcommand{\cost}{\operatorname{cost}}
\newcommand{\price}{\operatorname{rows}}
\newcommand{\nv}{\operatorname{nv}}
\newcommand{\Chk}{\mathrm{Check}}
\newcommand{\enc}[1]{\langle #1\rangle}
\newcommand{\bin}{\operatorname{bin}}
\newcommand{\blen}{\operatorname{len}}
\newcommand{\frm}{\operatorname{fr}}
\newcommand{\Legal}{\mathrm{Legal}}
\newcommand{\GT}{\mathrm{True}}
\newcommand{\Sat}{\mathrm{Sat}}
\newcommand{\Halts}{\mathrm{Halts}}
\newcommand{\Outputs}{\mathrm{Outputs}}
\newcommand{\Misses}{\mathrm{Miss}}
\newcommand{\rev}{cada2849423a33ee92582b424f7c9881e5c7292c8cc785e5f742f5f8d61fbb18}

\title{QBF with few existential variables at bounded alternation}

\author{Yifeng Li\,\orcidlink{0009-0001-3340-8104}\\
  Department of Information Engineering and Computer Science\\
  University of Trento, Trento, Italy\\
  \texttt{yifeng.li@studenti.unitn.it}}

\date{}

\renewcommand{\shorttitle}{QBF with few existential variables at bounded alternation}

\hypersetup{
  pdftitle={QBF with few existential variables at bounded alternation},
  pdfauthor={Yifeng Li},
  pdfsubject={For quantified Boolean formulas with a CNF matrix of width d, parameterised by the number k of existential variables, we show that forall-exists-forall-exists d-QBF is decidable in time 2\textasciicircum O(k\textasciicircum e) times a polynomial, where e = 1+(d-1)(d-2), that under the Satisfiability Hypothesis this exponent cannot be lowered to e-eps for any eps > 0, and that every fixed number of rounds admits a polynomial kernel in k.},
  pdfkeywords={quantified Boolean formulas, parameterised complexity, existential variables, bounded alternation, satisfiability hypothesis, kernelisation, formal verification}
}

\begin{document}
\maketitle

\begin{abstract}
We study quantified Boolean formulas in prenex form whose matrix is a CNF formula with clauses of at
most $d$ literals, parameterised by the number $k$ of existential variables. Grigorjew and Lampis
asked whether double-exponential dependence on $k$ is necessary already for four quantifier blocks
at bounded clause width. For every fixed $d\ge3$ we show that formulas with the prefix
$\forall\exists\forall\exists$ can be decided in time $2^{O_d(k^e)}$ times a polynomial in the
input length, where $e=1+(d-1)(d-2)$. We give a polynomial-time reduction that maps a 3-CNF formula
with $M$ clauses to a four-block formula with $k^e=O_d(M)$ that is true exactly when the 3-CNF
formula is unsatisfiable. Hence, for nondecreasing $g$, a four-block algorithm with running time $2^{g(k^e)}$ times a
polynomial gives a 3-SAT algorithm with running time $2^{g(O_d(n))}$ times a polynomial on formulas
with $n$ variables and $O(n)$ clauses, and under the Satisfiability Hypothesis of Stearns and Hunt
the exponent $e$ cannot be lowered to $e-\eps$ for any $\eps>0$. For every fixed $d\ge1$ and fixed number $t$ of rounds, the running time is
$2^{O_{d,t}((k+1)^{d^t})}$ times a polynomial in the input length. A single reverse scan, the
reduction rule of kernels for $d$-Hitting Set, retains $O_{d,t}((k+1)^{d^{t+1}})$ clauses and
preserves truth under every prefix of $t$ rounds that covers all variables and has at most $k$
existential variables. The proofs rest on small certificates. For the prefix $\forall\exists$, an
outer assignment without an inner completion fails on a whole subcube fixed by at most
$R_d(k)=\sum_{j<d}(d-j)\tbinom kj$ positions, which yields running time $2^{O_d(k^{d-1})}$ times a
polynomial, and under the same hypothesis the exponent $d-1$ cannot be lowered to $d-1-\eps$ for
$d\ge3$. For fixed $d\ge3$, the least certificate size
that suffices for all four-block formulas with at most $k$ existential variables is
$\Theta_d(k^e)$. The same bounds limit CNF encodings of disjunctions with auxiliary variables, and
for $d\ge3$ matching encodings show that one more quantifier round raises the number of encodable
inputs from $\Theta_d(k^{d-1})$ to $\Theta_d(k^e)$. The main structural results and the single-tape
machine bounds are formalised in Lean~4. The four-block lower bound is formalised conditional on
the sparse form of the hypothesis stated as Hypothesis (S'). The derivation of (S') from the
hypothesis and the comparison with multi-tape machines are given in the text.
\end{abstract}


\section{Introduction}

A quantified Boolean formula (QBF) in prenex form is a CNF formula preceded by a sequence of
quantifier blocks. Deciding its truth is PSPACE-complete \cite{stockmeyer1973word}, and with a fixed
number of alternations and an existential innermost block it is complete for the corresponding
level of the polynomial hierarchy \cite{stockmeyer1976polynomial,wrathall1976complete}. We consider
$d$-QBF, where every clause has at most $d$ literals, with the number $k$ of existential variables
as the parameter and no bound on the number of universal variables.

Eriksson et al.\ \cite{eriksson2024solving} showed that QBF is fixed-parameter tractable in $k+d$,
with running time $(2^kd)^{O(2^kd)}\abs\varphi$ \cite[Theorem~9]{eriksson2024solving}, and asked
whether the running time can be brought down to $2^{O(k^c)}$ for some fixed $c$
\cite[Section~6]{eriksson2024solving}. Without a bound on the width, $\forall\exists$-QBF is
W[1]-hard in $k$ \cite[Theorem~15]{eriksson2024solving}, and they proved under the Strong
Exponential Time Hypothesis that $\forall\exists$ 3-QBF has no $c^k\abs\varphi^{O(1)}$ algorithm
\cite[Theorem~17]{eriksson2024solving}. Grigorjew and Lampis \cite{grigorjew2026dqbf} proved under
the Exponential Time Hypothesis (ETH) \cite{impagliazzo2001complexity} that 4-QBF with $n$ variables
has no $2^{2^{o(k)}}n^{O(1)}$ algorithm \cite[Theorem~1, p.~18:5]{grigorjew2026dqbf}. Their
reduction uses roughly $\log\log n$ alternations \cite[Section~5]{grigorjew2026dqbf}. For the
prefix $\forall\exists$ they proved under ETH that no algorithm runs in time
$2^{o(k^{d-1})}\abs\varphi^{O(1)}$ for $d\ge3$, and gave an upper bound $k^{O_d(k^{d-1})}$
\cite[Theorems~2 and~3, pp.~18:7--18:8]{grigorjew2026dqbf}. ETH has since been refuted
\cite{openai2026eth,anthropic2026sat,mazor2026counting}, and with it the Strong Exponential Time
Hypothesis, which implies ETH \cite{impagliazzo2001which}. The three lower bounds above are
therefore historical, proved under hypotheses that are now known to be false. This paper uses
instead the Satisfiability Hypothesis (SH) of Stearns and Hunt \cite{stearns1990power,mit2026eth},
which states that for every $\eps>0$ CNF-SAT on inputs of length $L$ cannot be solved in time
$O(2^{L^{1-\eps}})$. By the size formulation of the MIT Hardness Group \cite[Lemma~2.1]{mit2026eth}
it is equivalent to the statement that for every $\eps>0$ no algorithm decides 3-SAT on formulas
with $n$ variables and $m$ clauses in time $2^{O((n+m)^{1-\eps})}$. The reduction in the proof of
Theorem~2 of Grigorjew and Lampis \cite[pp.~18:7--18:8]{grigorjew2026dqbf} is stated for 3-DNF
formulas with $n$ variables and $m=O(n)$ terms, and it produces in polynomial time an equivalent
$\forall\exists$ $d$-QBF with $O_d(m^{1/(d-1)})$ existential variables. The construction uses the
bound on $m$ only where it pads the number of terms to a $(d-1)$-th power by repeating terms. For
arbitrary $m\ge1$ this padding multiplies the number of terms by at most $2^{d-1}$, so the
construction applies to every $m$ with the same bound on the number of existential variables. Applied to the negated clauses of a 3-CNF formula with $m$ clauses, it gives a
$\forall\exists$ $d$-QBF that is true exactly when the formula is unsatisfiable. The same holds for
the reduction of Calabro, Impagliazzo and Paturi \cite[Lemma~3 and Corollary~1]{calabro2013exact},
which produces $O_d(m^{1/(d-1)})$ existential variables in polynomial time. With these reductions
the exponent transfer theorem of the MIT Hardness Group \cite[Theorem~3.1]{mit2026eth}, applied with
$b=1/(d-1)$, shows under SH that for every $d\ge3$ and every $\eps>0$ no algorithm decides
$\forall\exists$ $d$-QBF in time $2^{O(k^{d-1-\eps})}\abs\varphi^{O(1)}$. Grigorjew and Lampis closed
by asking what happens for a constant number of alternations, in particular whether
double-exponential dependence on $k$ is necessary already for four quantifier blocks at bounded
clause width \cite[Section~5, p.~18:12]{grigorjew2026dqbf}.

\Cref{sec:prelim} fixes the notation. A prefix $P$ is a sequence of $t$ rounds $(U_i,E_i)$, read as
$\forall U_1\exists E_1\cdots\forall U_t\exists E_t$, with existential variables
$\exb(P)=\bigcup_iE_i$. For a clause set $K$, $\Fal_P(K)$ is the set of assignments of the free
variables at which the QBF $P\colon K$ is false. For four blocks we write $e=e_d=1+(d-1)(d-2)$,
$\psi(h)=7h^2+8h+5$, $A_d=(2\psi(d-2))^{e_d}$ and $C_d=(1+2(2d+3)^{d-2})\,d$. The algorithmic results
use deterministic single-tape Turing machines and prefix-free binary codes (\cref{sec:codes}). A word
$w$ encodes a \emph{tagged instance}, a list of tags $\mathtt Y,\mathtt X,\mathtt U,\mathtt V$ for the
variables $0,1,\dots,N-1$ together with a CNF formula over them, and $\kappa(w)$ is the number of
entries tagged $\mathtt X$ or $\mathtt V$, or $0$ if $w$ encodes no instance. The instance is
\emph{legal for width $d$} if its formula has width at most $d$ and mentions only the variables
$0,\dots,N-1$. Let $L_d$ be the set of codes of instances that are legal for width $d$ and for which
$\forall Y\exists X\forall U\exists V\colon F$ is true.

\begin{theorem}[four blocks, upper bound]\label{thm:algorithm}
For every $d\ge3$ there are a deterministic single-tape Turing machine $\mathsf m$, a constant $c\in\N$
and a polynomial $P$ such that on every input $w\in\Bo^*$, $\mathsf m$ halts within
$2^{c(\kappa(w)+1)^{e}}P(\abs w)$ steps and accepts if and only if $w\in L_d$.
\end{theorem}

\begin{theorem}[four blocks, reduction from 3-SAT]\label{thm:reduction}
Let $d\ge3$.
\begin{enumerate}
\item There are a deterministic single-tape Turing machine and polynomials $P,Q$ such that for every
3-CNF formula $\Phi$ with $n$ variables and $M\ge1$ clauses, given by its word $\enc\Phi$, the machine
computes within $P(\abs{\enc\Phi})$ steps the code $\enc p$ of a tagged instance $p$ that is legal for
width $d$, whose formula $\forall Y\exists X\forall U\exists V\colon F$ is true if and only if $\Phi$
is unsatisfiable, whose number $k(p)$ of existential variables satisfies $k(p)^{e}\le A_d\,M$, and
with $\abs{\enc p}\le Q(n+M)$.
\item Let $c\in\N$ and let $g\colon\N\to\N$ be nondecreasing. If a deterministic single-tape Turing
machine decides, for every tagged instance $p$ that is legal for width $d$, the truth of its formula
within $2^{g(k(p)^{e})}S(\abs{\enc p})$ steps for a polynomial $S$, then such a machine decides the
satisfiability of every 3-CNF formula with $n$ variables and $1\le M\le cn$ clauses within
$2^{g(A_d\,c\,n)}P'(n)$ steps for a polynomial $P'$.
\end{enumerate}
\end{theorem}

Part~(1) is a polynomial-time many-one reduction from 3-UNSAT, the set of unsatisfiable 3-CNF
formulas, to the truth of four-block formulas. Part~(2) is the corresponding transfer of running
times to 3-SAT, in which the composed machine complements the answer of the solver. This transfer is
unconditional. A machine that decides the four-block problem within $2^{g(k^e)}$ steps times a
polynomial, for a nondecreasing $g$, gives a machine that decides 3-SAT on formulas with $n$
variables and at most $cn$ clauses within $2^{g(A_dcn)}$ steps times a polynomial, so every faster
four-block algorithm gives a correspondingly faster 3-SAT algorithm. Relative to the following
hypothesis, Part~(2) yields a lower bound that matches \cref{thm:algorithm} up to an arbitrary
$\eps>0$ in the exponent. For an integer $r\ge1$ and $g,f\colon\N\to\N$ we say that $g$ satisfies
the \emph{power bound} $\mathrm{PB}_r(g,f)$ if there are $B,K\in\N$ with $g(n)^r\le B\,f(n)^{r-1}$
for all $n\ge K$. For $f(n)=n^a$ with $a>0$ this says $g(n)=O(n^{a-a/r})$.

\begin{definition}[sparse satisfiability hypothesis]\label{def:sparse}
\emph{Hypothesis (S')} states that there is $c\in\N$ such that for no integer $r\ge1$, no function
$g\colon\N\to\N$ with $\mathrm{PB}_r(g,n\mapsto n)$ and no polynomial $P$ is there a deterministic
single-tape Turing machine that, for all $n,M\in\N$ with $1\le M\le cn$ and every 3-CNF formula
$\Phi$ with $n$ variables and $M$ clauses, halts on $\enc\Phi$ within $2^{g(n)}P(n)$ steps with
answer $1$ if and only if $\Phi$ is satisfiable.
\end{definition}

The Satisfiability Hypothesis implies (S') with $c=1$. By the size formulation
\cite[Lemma~2.1]{mit2026eth} with $k=3$, SH says that for every $\eps>0$ no algorithm decides the
satisfiability of 3-CNF formulas with $n$ variables and $m$ clauses in time
$2^{O((n+m)^{1-\eps})}$, where $n$ counts unused variables and a clause has at most three distinct
literals. Let $\Phi$ be such a formula. If $m=0$, then $\Phi$ is satisfiable, and if $\Phi$ contains
the empty clause, it is unsatisfiable. Otherwise each clause with one or two literals is padded to
three literals by repeating one of its literals, and the result is read as a 3-CNF source
(\cref{sec:codes}) with $n'=\max\{n,m\}$ variables and $M=m$ clauses. A source only requires its
literal indices to be below $n'$, and the variables from $n$ to $n'-1$ occur in no clause, so the
source is satisfiable if and only if $\Phi$ is. We have $1\le M\le n'\le n+m$, and the word of the
source is computed in time polynomial in $n+m$. Suppose that a single-tape machine of the kind that (S') excludes
for $c=1$ exists, for some $r\ge1$, some $g$ with $g(n)^r\le Bn^{r-1}$ for $n\ge K$ and some
polynomial $P$. Running it on the source decides the satisfiability of $\Phi$ within
$2^{g(n')}P(n')$ steps, and $g(n')\le B(n+m)^{1-1/r}$ for $n'\ge K$. So 3-SAT is decided in time
$2^{O((n+m)^{1-\eps})}$ with $\eps=1/\max\{r,2\}$, which contradicts SH.

\begin{corollary}[four blocks, lower bound]\label{cor:sh}
Assume Hypothesis (S') and let $d\ge3$. For every integer $r\ge1$ and every $\rho\colon\N\to\N$ with
$\mathrm{PB}_r(\rho,k\mapsto k^{e})$ there are no deterministic single-tape Turing machine and
polynomial $P$ such that on every input $w\in\Bo^*$ the machine halts within
$2^{\rho(\kappa(w))}P(\abs w)$ steps and accepts if and only if $w\in L_d$.
\end{corollary}

The condition $\mathrm{PB}_r(\rho,k\mapsto k^e)$ says $\rho(k)=O(k^{e-e/r})$. For $\eps>0$ and
$\rho(k)\le Ck^{e-\eps}$, it holds for every integer $r\ge e/\eps$, so the corollary excludes running
time $2^{O(k^{e-\eps})}$ times a polynomial for every $\eps>0$. A multi-tape machine that halts on
$w$ within $T(w)$ steps is simulated by a single-tape machine within $O((\abs w+T(w))^2)$ steps, by
the simulation argument of Hartmanis and Stearns \cite[Theorem~6]{hartmanis1965computational}
(\cref{lem:simulation}). For $T(w)\le2^{\rho(\kappa(w))}P(\abs w)$ this is at most
$2^{2\rho(\kappa(w))}P_2(\abs w)$ for a polynomial $P_2$, and $(2\rho(k))^r\le2^rB\,k^{e(r-1)}$
whenever $\rho(k)^r\le B\,k^{e(r-1)}$, so $\mathrm{PB}_r(2\rho,k\mapsto k^e)$ follows from
$\mathrm{PB}_r(\rho,k\mapsto k^e)$ and the corollary also excludes multi-tape machines. So for every
fixed $d\ge3$, $\forall\exists\forall\exists$ $d$-QBF is decidable in time $2^{O(k^{e})}$ times a
polynomial and, under SH, not in time $2^{O(k^{e-\eps})}$ times a polynomial for any $\eps>0$. This
answers the question of Grigorjew and Lampis for four blocks at every fixed width. The problem is
not double-exponential in $k$, and under SH the exponent $e$ cannot be lowered to $e-\eps$ for any
$\eps>0$. At $d=4$, the width of their double-exponential lower bound, $e=7$. Their question
whether that lower bound extends to width~$3$ with unbounded alternation
\cite[Section~5]{grigorjew2026dqbf} remains open, as do the exact exponents for more than two
rounds. For every fixed number of rounds, however, the running time stays single-exponential in a
polynomial of $k$. The algorithmic statement uses \emph{round instances} (\cref{sec:codes}), lists of
natural numbers that tag variable $i$ with $2j$ for $U_{j+1}$ and $2j+1$ for $E_{j+1}$, together with a
CNF formula, and $\kappa_\circ(w)$ is the number of odd tags of the instance that $w$ encodes, or $0$.

\begin{theorem}[bounded rounds]\label{thm:rounds}
For all $d\ge1$ and $t\in\N$ there are a deterministic single-tape Turing machine, a constant
$c\in\N$ and a polynomial $P$ such that on every input $w\in\Bo^*$ the machine halts within
$2^{c(\kappa_\circ(w)+1)^{d^t}}P(\abs w)$ steps and accepts if and only if $w$ is the code of a round
instance that is legal for $d$ and $t$, that is, all its tags are below $2t$, its formula has width at
most $d$ and its variables are below the length of its tag list, and whose closed formula $\forall U_1\exists E_1\cdots\forall U_t\exists E_t\colon F$ is true.
\end{theorem}

The algorithm restricts every move to a small universal family, as in the four-block case, and it
does not go through the following kernel, which has a number of clauses polynomial in $k$ for every
fixed number of rounds.

\begin{theorem}[kernel for bounded rounds]\label{thm:kernel}
Let $d,k\in\N$, let $F$ be a CNF formula of width at most $d$, let $P$ be a prefix of $t$ rounds, let
$L=\Ker_{k,d,t}(F)$ be the clause set of \cref{def:kernel} and $W=\vars(L)$. Then
\begin{enumerate}
\item $\abs{L}\le B_{t+1}(k,d)$;
\item $\abs{W}\le d\,B_{t+1}(k,d)$;
\item if $\vars(F)\subseteq\scope(P)$ and $\abs{\exb(P)}\le k$, then for every assignment $\alpha$,
$\alpha\in\Fal_P(\Cl(F))$ if and only if $\alpha\in\Fal_{P|_W}(L)$;
\item $\plays(P|_W)\le 2^{2t\,d\,B_{t+1}(k,d)}$.
\end{enumerate}
\end{theorem}

Here $B_0(k,d)=1$ and $B_{t+1}(k,d)=(2(k+dB_t(k,d))+1)^d$, a polynomial in $k$ of degree $d^{t+1}$.
The prefix $P|_W$ is $P$ with every block intersected with $W$, and $\plays(P|_W)$ is the number of
complete plays on $P|_W$. The kernel depends on the prefix only through its number $t$ of rounds,
and its construction needs $k$, $d$ and $t$ before the first clause is processed. The theorem bounds
the number of clauses and of active variables. The bit size of an encoding of the kernel and the
time needed to compute it are discussed in \cref{rem:kernel-bits}, which is not part of the
formalised theorem.

The reduction rule behind $\Ker_{k,d,t}$ is the kernel rule for $d$-Hitting Set of Fafianie and
Kratsch. Their streaming kernel stores an incoming set unless one of its subsets already lies in
$(d-\abs C)!\,(k+1)^{d-\abs C}$ stored sets \cite[Section~3 and Observation~1 of the arXiv
version]{fafianie2014streaming}. The factorial-free threshold $(k+1)^{d-\abs C}$ used here appears
in their linear-time kernel \cite[Section~8, Algorithm~4, Observation~4 and Theorem~6 of the arXiv
version]{fafianie2015shortcut}, and Bannach, Skambath and Tantau report the resulting bound
$(k+1)^d$ \cite[Section~3.1, after Theorem~3.11]{bannach2020kernelizing}. We apply the rule with
the hitting-set parameter $H=2(k+dB_t(k,d))$. The new part is the step from small false cores (\cref{thm:cores}) to
the equivalence of the QBF under every prefix of $t$ rounds. Plain $d$-SAT is the case without
universal variables, where $k$ is the number of variables, and for $d\ge3$ Dell and van Melkebeek
\cite{dell2014satisfiability} showed that it has no compression to $O(k^{d-\eps})$ bits for any
$\eps>0$ unless $\mathrm{coNP}\subseteq\mathrm{NP/poly}$. For $t\ge1$ rounds with unboundedly many
universal variables, \cref{thm:kernel} gives $O(k^{d^{t+1}})$ clauses, and the gap to this lower
bound is open (\cref{sec:open}). Without a bound on the width, Molter and Zehavi
\cite[Theorem~8]{molter2025kernelization} show that $\exists\forall$-DNF parameterised by the number
of all variables has no polynomial kernel computable in polynomial time with an NP oracle unless
$\Pi_2^{\mathrm P}\subseteq\Sigma_2^{\mathrm P}/\mathrm{poly}$. Negation turns such a formula into a
$\forall\exists$ formula with a CNF matrix of unbounded width, and the number of all variables bounds
the number $k$ of existential variables, so the same holds for $\forall\exists$-QBF parameterised
by $k$. For kernels whose output may have more rounds, the stronger conclusion obtained in the proof
of their Theorem~4, which excludes such compressions into any problem, gives the same
consequence. Eriksson et al.\ use a sunflower kernel for an intermediate problem, Clause-Graph
Independent Set, inside their algorithm \cite[Theorem~6]{eriksson2024solving}.

The proofs rest on certificates of false positions. For the prefix $\forall\exists$ they have the
following form, where an assignment $\alpha$ has a \emph{$V$-completion} in $F$ if changing it on
$V$ can satisfy $F$, and $\Cube(\alpha,I)$ is the set of assignments that agree with $\alpha$ on $I$.

\begin{theorem}[two blocks, certificates]\label{thm:twoblock}
Let $d\in\N$, let $F$ be a CNF formula of width at most $d$, let $V\subseteq\N$ be finite with
$k=\abs{V}$, and let $\alpha$ be an assignment with no $V$-completion in $F$. Then there is a set
$I\subseteq\vars(F)\setminus V$ with $\abs{I}\le R_d(k)=\sum_{j=0}^{d-1}(d-j)\binom kj$ such that no
assignment in $\Cube(\alpha,I)$ has a $V$-completion in $F$.
\end{theorem}

The certificates give an algorithm for two blocks, stated in the encoding of \cref{thm:algorithm}.

\begin{theorem}[two blocks, upper bound]\label{thm:twoblock-time}
For every $d\ge2$ there are a deterministic single-tape Turing machine, a constant $c\in\N$ and a
polynomial $P$ such that on every input $w\in\Bo^*$ the machine halts within
$2^{c(\kappa(w)+1)^{d-1}}P(\abs w)$ steps and accepts if and only if $w$ is the code of a tagged
instance that is legal for width $d$, has only the tags $\mathtt Y$ and $\mathtt X$, and whose formula
$\forall Y\exists X\colon F$ is true.
\end{theorem}

For every fixed $d\ge3$ and every $\eps>0$, under SH no algorithm decides this problem in time
$2^{O(k^{d-1-\eps})}$ times a polynomial, by the exponent transfer theorem
\cite[Theorem~3.1]{mit2026eth} applied to the reduction of Calabro, Impagliazzo and Paturi
\cite[Corollary~1]{calabro2013exact} or to the one in the proof of Theorem~2 of Grigorjew and Lampis
\cite[pp.~18:7--18:8]{grigorjew2026dqbf}, who state their lower bound under ETH. The theorem
removes the factor $\log k$ from the exponent of
their upper bound $k^{O_d(k^{d-1})}$ \cite[Theorem~3, p.~18:8]{grigorjew2026dqbf}, which concerns the
prefix $\forall\exists$ and is stated in their introduction for $d\ge3$.

The count behind \cref{thm:twoblock} (\cref{lem:private-rows}) is the bound of Aharoni and Holzman
on irredundant families of subcubes, in the form with a polynomial proof presented by Ellis
\cite[Proposition~2]{ellis2011irredundant}. The assignments of $V$ that falsify a clause of length
at most $r$ form a subcube of codimension at most $r$, and the private assignment of the clause is a
vertex of this subcube that lies in no other subcube of the family. Meshulam's sharper bound
\cite[Theorem~4]{ellis2011irredundant} applies in the same setting. We give the proof by the
linear-algebra method \cite[Lemma~13.11 and Section~13.4]{jukna2011extremal}. Bubeck and Kleine
B\"uning \cite[Lemma~4]{bubeck2010auxiliary} already express a quantified CNF formula through the
minimal false subformulas of its bound parts and the associated free literals. Our obstructions and
false cores add quantitative bounds in terms of the width and the number of rounds. The same count
applies to the minimally unsatisfiable pairs of Calabro, Impagliazzo and Paturi
\cite[Lemma~3]{calabro2013exact}, whose construction follows Chen
\cite[Proposition~3.2]{chen2009existentially} and was obtained independently in almost identical
form by Lee \cite{lee2009size}. This proves that the variable count in the construction of Calabro,
Impagliazzo and Paturi has optimal order for every fixed width (\cref{cor:minimal-pair}). The optimal
leading constant remains a separate question, so their question whether other constructions use
fewer variables \cite[p.~821]{calabro2013exact} is not settled as literally phrased. For four blocks
the certificate size grows to the order $k^{e}$, and this is tight. We write $\Budget_d(k,s)$ for
the statement that in every closed game $\forall Y\exists X\forall U\exists V\colon F$ of width at
most $d$ with disjoint blocks and $\abs X+\abs V\le k$, every first move on $Y$ that wins for the
universal player keeps winning on the subcube fixed by at most $s$ of its positions
(\cref{def:budget}).

\begin{theorem}[four blocks, certificates]\label{thm:fourblock}
Let $d\ge3$ and $k\ge\psi(d-2)$. Then
\begin{enumerate}
\item $\Budget_d\bigl(k,C_d\,(k+1)^{e}\bigr)$ holds, and
\item for every $s\in\N$ with $A_d\,s<k^{e}$, $\Budget_d(k,s)$ fails.
\end{enumerate}
\end{theorem}

The certificates bound how many inputs a CNF formula can combine into a disjunction with the help of
auxiliary variables, in the sense of the study of CNF encodings with auxiliary variables by Emdin et
al.\ \cite{emdin2024cnf}. Below, the formula $\exists X\forall U\exists V\colon F$ is false at
$\alpha$ if every move on $X$ loses (\cref{def:fails}).

\begin{theorem}[OR encodings]\label{thm:or}
\leavevmode
\begin{enumerate}
\item Let $d\in\N$, let $F$ be a CNF formula of width at most $d$ and let $V,Y\subseteq\N$ be finite.
If every assignment $\alpha$ has a $V$-completion in $F$ exactly when $\alpha(i)=1$ for some $i\in Y$,
then $\abs{Y}\le R_d(\abs{V})$.
\item For all $h\ge1$ and $m\in\N$ there are a CNF formula $F$ of width at most $h+2$ and finite sets
$Y,X,U,V$ in block order with $\vars(F)\subseteq Y\cup X\cup U\cup V$,
$\abs Y=m^{1+h(h+1)}$ and $\abs X+\abs V=(4h^2+4h+3)\,m+3h^2+4h+2$, such that for every
assignment $\alpha$, $\exists X\forall U\exists V\colon F$ is true at $\alpha$ if and only if
$\alpha(i)=1$ for some $i\in Y$.
\end{enumerate}
\end{theorem}

Hence one existential block of $k$ variables combines at most $R_d(k)\le d(k+1)^{d\monus1}$ inputs
(\cref{cor:or-order}). For $d\ge3$ the construction of Calabro, Impagliazzo and Paturi
\cite[Lemmas~2 and~3]{calabro2013exact} combines $n$ inputs with $O(n^{1/(d-1)})$ auxiliary
variables, so the bound is tight up to a factor depending on $d$. With the blocks
$\exists\forall\exists$ and $d=h+2$ the number of inputs rises to the order $k^{e}$, and by
\cref{cor:or-upper} it cannot rise further.

\paragraph{Two blocks.}
If $\alpha$ has no $V$-completion, the clauses whose literals outside $V$ are all false under $\alpha$
have inner parts that cannot be satisfied together. A minimal such family is a minimally
unsatisfiable clause set over $V$, and every member has a private assignment that falsifies it and
satisfies the others. The outer variables of the family form the certificate. A clause with $j$ inner
literals has at most $d-j$ outer ones, and the private assignments make the indicator vectors of the
clauses of length at most $r$ independent inside the space spanned by the monomials of degree at most
$r$, which bounds their number by $\sum_{i\le r}\binom ki$ (\cref{sec:obstructions}).

\paragraph{Small false cores and the kernel.}
A false QBF under a prefix of $t$ rounds with at most $k$ existential variables stays false on at most
$B_t(k,d)$ of its clauses (\cref{thm:cores}). The proof adds one round at a time to a minimal false
clause set. For each clause $c$ some reply of the existential player defeats the set without $c$, a
small core for the remaining rounds exists by induction, and a masking argument on the game shows that
every other clause meets a set of few literals that is disjoint from $c$. \Cref{lem:bunch} counts these
crossing pairs. The kernel keeps, for every set of at most $H$ forbidden literals, a clause that
avoids them whenever $F$ has a tautology-free one, which lets a small false core be exchanged clause by clause into the
kernel (\cref{sec:kernel}). The same cores bound the positions of $U_1$ on which a winning first move of the universal player
keeps winning, which drives the algorithm of \cref{thm:rounds}.

\paragraph{Four blocks.}
For a winning first move of the universal player on $Y$, a minimal failing clause set is critical, so each clause $c$ has a move on
$X$ that defeats the set without $c$. After that move, the last-round obstruction lemma
(\cref{lem:last-obstruction}) supplies a losing subfamily involving at most $R_d(\abs V)$ variables
outside $V$, and these variables together with $X\cup V$ yield a barrier of $O(k^{d-1})$ literals
for $c$. Grouping the clauses with outer variables by one of their literals on
$X\cup V$ and counting crossing pairs inside each group gives $O(k\cdot k^{(d-1)(d-2)})$ outer
positions. The lower bound comes from a pointer gadget. The existential player names a key in a
table of $m^{e}$ keys through pointers on $1+h(h+1)$ ladders of length $O(m)$, the universal player
marks cells of $h$ tables, and the second existential move either exhibits a marked cell that
differs from the named one or reads the input of the key. Universal address variables that the
universal player should set according to the address named by the existential player, and an
existential escape when it sets them incorrectly, already occur in the recursive reduction behind
Theorem~1 of Grigorjew and Lampis \cite[pp.~18:5--18:7]{grigorjew2026dqbf}. The pointer gadget
implements this mechanism with a fixed number of blocks and $O(m)$ existential variables, and the
upper bound shows that its exponent cannot be improved.

\paragraph{The algorithms.}
By the certificates, the first universal move can be restricted to any family of assignments that
realises all patterns on $O(k^{e})$ positions, and the second one to a family that realises all
patterns on $R_d(\abs V)$ positions (\cref{prop:two-radii}). Streams of linear feedback shift
registers with $s=O(k^{e}+\log N)$ cells form such a family with $4^s$ members, and the algorithm
evaluates the four quantifiers over this family by nested loops. The same scheme with one round
gives \cref{thm:twoblock-time}, and with $t$ rounds and families of strength $dB_t(k,d)+k$ it gives
\cref{thm:rounds}. The running time is analysed for a multi-tape Turing machine and transferred to
one tape by the classical simulation of Hartmanis and Stearns
\cite[Theorem~6]{hartmanis1965computational}.

\paragraph{The reduction.}
A 3-CNF formula $\Phi$ with $M$ clauses is unsatisfiable if and only if the DNF of the negated clauses
holds everywhere. With $m^{e}\ge M$ keys, each pointing to a clause, the pointer gadget turns this DNF
into a four-block formula with $O(m)$ existential variables, so that $k^{e}=O(M)$.

\paragraph{Formal verification.}
The main structural results and the single-tape machine bounds are formalised in Lean~4. The
four-block lower bound is formalised conditional on the sparse form of SH stated as Hypothesis
(S'). The derivation of (S') from SH and the comparison with multi-tape machines are given in the
text. The theorems on certificates, cores, the kernel, encodings, the four-block algorithm and the
reduction, with the lemmas behind them, form three batches of the repository
\cite{clarelab2026math}, and \cref{thm:twoblock-time,thm:rounds} with their proofs form a fourth.
\Cref{cor:sh} and the other statements that this paper adds are proved in the repository of this
paper \cite{li2026math}, which imports these batches. Three lemmas of the written running-time
analysis are replaced in the formal proofs by another route, and the remarks are not formalised.
\Cref{sec:formal} describes both parts and records the differences in generality, representation
and numerical bounds between the written statements and their formal counterparts, and
\cref{app:lean} lists the Lean declarations that support each written statement.

\section{Preliminaries}\label{sec:prelim}

Throughout, $\N=\{0,1,2,\dots\}$, $\Bo=\{0,1\}$ with $1$ meaning true, and $[n]=\{0,1,\dots,n-1\}$.
For $a,b\in\N$ we write $a\monus b=\max(a-b,0)$ for truncated subtraction, and $[\varphi]\in\Bo$
is the truth value of a statement $\varphi$. A polynomial is an element of $\N[X]$, and such
polynomials are monotone on $\N$.

\begin{definition}[assignments, literals, clauses, formulas]\label{def:basic}
Variables are natural numbers. An \emph{assignment} is a total map $\alpha\colon\N\to\Bo$. A
\emph{literal} is a pair $\ell=(i,s)\in\N\times\Bo$ with \emph{variable} $\vr(\ell)=i$, and the
assignment $\alpha$ \emph{satisfies} $\ell$ if $\alpha(i)=s$. Thus $(i,1)$ is the positive literal
$x_i$ and $(i,0)$ the negative literal $\neg x_i$, and the \emph{complement} of $(i,s)$ is
$(i,1-s)$. A \emph{clause} is a finite sequence $C=(\ell_1,\dots,\ell_r)$ of literals. Its
\emph{length} is $\abs C=r$, repetitions counted, $\lit(C)=\{\ell_1,\dots,\ell_r\}$ is its set of
literals and $\vars(C)=\{\vr(\ell):\ell\in\lit(C)\}$. An assignment satisfies $C$ if it satisfies
some literal of $C$, and otherwise \emph{falsifies} $C$. The empty clause is falsified by every
assignment. A clause is \emph{tautology-free} if $\lit(C)$ contains no literal together with its
complement. A \emph{CNF formula} is a finite sequence $F=(C_1,\dots,C_m)$ of clauses, with set of
clauses $\Cl(F)=\{C_1,\dots,C_m\}$ and $\vars(F)=\bigcup_j\vars(C_j)$. An assignment satisfies $F$,
written $\alpha\models F$, if it satisfies every $C_j$. A \emph{clause set} is a finite set $K$ of
clauses, with $\vars(K)=\bigcup_{C\in K}\vars(C)$. A formula or clause set has \emph{width at most
$d$} if every clause in it has length at most $d$, and a formula has \emph{indices below $N$} if
$\vars(F)\subseteq[N]$.
\end{definition}

Satisfaction of $F$ depends only on $\Cl(F)$. The order of the clauses matters only for the kernel
of \cref{def:kernel} and for the codes of \cref{sec:algorithm}.

\begin{definition}[overriding, subcubes]\label{def:override}
For assignments $\alpha,\beta$ and a finite set $S\subseteq\N$, the assignment $\ov{\alpha}{S}{\beta}$ takes
the value $\beta(i)$ for $i\in S$ and $\alpha(i)$ for $i\notin S$. Repeated overrides are read from
left to right. For an arbitrary set $S\subseteq\N$, two assignments \emph{agree on} $S$ if they coincide at every $i\in S$, and
\emph{agree off} $S$ if they coincide at every $i\notin S$. For a finite set $I\subseteq\N$, the
\emph{subcube of $\alpha$ fixed by $I$} is $\Cube(\alpha,I)=\{\beta:\beta\text{ agrees with }\alpha
\text{ on }I\}$.
\end{definition}

\begin{definition}[inner completions]\label{def:completion}
Let $F$ be a CNF formula and $V\subseteq\N$ finite, the \emph{inner block}. The variables outside
$V$ are \emph{outer}. An assignment $\alpha$ has a \emph{$V$-completion in $F$} if some assignment
agrees with $\alpha$ off $V$ and satisfies $F$.
\end{definition}

The formula $\forall(\text{outer variables})\,\exists V\colon F$ is true exactly when every
assignment has a $V$-completion in $F$.

\begin{definition}[the radius]\label{def:radius}
For $k,d\in\N$ let $R_d(k)=\sum_{j=0}^{d-1}(d-j)\binom{k}{j}$.
\end{definition}

\begin{definition}[prefixes and their evaluation game]\label{def:prefix}
A \emph{round} is a pair $(U,E)$ of finite subsets of $\N$, the \emph{universal block} $U$ and the
\emph{existential block} $E$. A \emph{prefix} is a finite sequence
$P=(U_1,E_1)(U_2,E_2)\cdots(U_t,E_t)$ of rounds. Its length is $\abs P=t$, $\eps$ is the empty prefix,
and $(U,E)P$ is the prefix obtained by putting the round $(U,E)$ in front of $P$. We set
\[
\scope(P)=\bigcup_{i=1}^{t}(U_i\cup E_i),\qquad \exb(P)=\bigcup_{i=1}^{t}E_i .
\]
For a clause set $K$ define the set $\Fal_P(K)$ of assignments recursively by
\begin{align*}
\Fal_\eps(K)&=\{\alpha:\alpha\text{ falsifies some }C\in K\},\\
\Fal_{(U,E)P}(K)&=\{\alpha:\exists\beta\ \forall\gamma\ \
  \ov{\ov{\alpha}{U}{\beta}}{E}{\gamma}\in\Fal_P(K)\},
\end{align*}
where $\beta,\gamma$ range over all assignments. For $\alpha\in\Fal_P(K)$ we say that \emph{the QBF
$P\colon K$ is false at $\alpha$}. An assignment that agrees with $\alpha$ off $\scope(P)$ is an
\emph{$\alpha$-leaf of $P$}.
\end{definition}

Read as a game, the universal player moves first on $U_1$ (the values of $\beta$ on $U_1$), the
existential player replies on $E_1$, and so on. The universal player wins if the final assignment
falsifies a clause of $K$. Variables outside $\scope(P)$ are free and keep their values under
$\alpha$, and every final assignment of a play from $\alpha$ is an $\alpha$-leaf of $P$.

\begin{remark}\label{rem:semantics}
Blocks need not be disjoint, and a later move overrides an earlier one on common variables. When
the $2t$ blocks of $P$ are pairwise disjoint, $\alpha\in\Fal_P(K)$ says exactly that the closed
formula $\forall U_1\exists E_1\cdots\forall U_t\exists E_t\bigwedge K$, with the variables outside
$\scope(P)$ fixed by $\alpha$, is false. A QBF in prenex form with a CNF matrix of width at most $d$
is a \emph{$d$-QBF}. A prefix that starts with an existential block or ends with a universal block
is covered by empty blocks. No result below assumes disjoint blocks unless this is stated.
\end{remark}

\begin{definition}[failed first moves]\label{def:fails}
For finite sets $X,U,V\subseteq\N$ and a clause set $K$ let
\[
\Fails_{X,U,V}(K)=\{\alpha:\forall\xi\ \ \ov{\alpha}{X}{\xi}\in\Fal_{(U,V)}(K)\}.
\]
Thus $\alpha\in\Fails_{X,U,V}(K)$ says that every move $\xi$ on $X$ loses, that is, for each $\xi$ some
$\beta$ makes $\ov{\ov{\ov{\alpha}{X}{\xi}}{U}{\beta}}{V}{\gamma}$ falsify a clause of $K$ for every
$\gamma$. We then say that \emph{$\exists X\,\forall U\,\exists V\colon K$ is false at $\alpha$}.
\end{definition}

\begin{definition}[certificate budgets]\label{def:budget}
Finite sets $Y,X,U,V$ are \emph{in block order} if $Y\cap(X\cup U\cup V)=\emptyset$,
$X\cap(U\cup V)=\emptyset$ and $U\cap V=\emptyset$. For $d,k,s\in\N$ let $\Budget_d(k,s)$ be the
statement: for every CNF formula $F$ of width at most $d$, all $Y,X,U,V$ in block order with
$\vars(F)\subseteq Y\cup X\cup U\cup V$ and $\abs X+\abs V\le k$, and every
$\alpha\in\Fails_{X,U,V}(\Cl(F))$, there is $I\subseteq Y$ with $\abs I\le s$ and
$\Cube(\alpha,I)\subseteq\Fails_{X,U,V}(\Cl(F))$.
\end{definition}

So $\Budget_d(k,s)$ says that in closed width-$d$ games $\forall Y\exists X\forall U\exists V\colon F$
with at most $k$ existential variables, every winning first move of the universal player keeps
winning on a subcube fixed by at most $s$ positions of $Y$, whatever $\abs Y$, $\abs U$ and the number
of clauses. In block order $\abs{X\cup V}=\abs X+\abs V$.

\section{Two blocks}\label{sec:two}

\subsection{Counting identities}

\begin{lemma}[layer form of the radius]\label{lem:layers}
For all $k,d\in\N$, $\sum_{r=0}^{d-1}\sum_{j=0}^{r}\binom{k}{j}=R_d(k)$.
\end{lemma}
\begin{proof}
The left-hand side is the sum of $\binom kj$ over all pairs $(r,j)$ with $0\le j\le r\le d-1$. For
fixed $j\le d-1$ the admissible values of $r$ are $j,j+1,\dots,d-1$, which are $d-j$ values.
\end{proof}

\begin{lemma}[layer count]\label{lem:layer-count}
Let $S$ be a finite set, $\lambda\colon S\to\N$ and $d\in\N$. Then
$\sum_{c\in S}(d\monus\lambda(c))=\sum_{r=0}^{d-1}\abs{\{c\in S:\lambda(c)\le r\}}$.
\end{lemma}
\begin{proof}
For every $\ell\in\N$ the number of $r\in[d]$ with $\ell\le r$ is $d\monus\ell$. Both sides count the
pairs $(c,r)\in S\times[d]$ with $\lambda(c)\le r$, the left-hand side by first fixing $c$ and the
right-hand side by first fixing $r$.
\end{proof}

\begin{lemma}\label{lem:layer-bound}
For all $k,r\in\N$, $\sum_{j=0}^{r}\binom kj\le(k+1)^r$.
\end{lemma}
\begin{proof}
Induction on $r$, the case $r=0$ being an equality. Since $\binom{k}{r+1}$ is at most the number of
sequences of length $r+1$ over a $k$-element set, $\binom{k}{r+1}\le k\cdot k^r\le k(k+1)^r$, and
$\sum_{j=0}^{r+1}\binom kj\le(k+1)^r+k(k+1)^r=(k+1)^{r+1}$.
\end{proof}

\begin{corollary}\label{cor:radius-order}
For all $k,d\in\N$, $R_d(k)\le d\,(k+1)^{d\monus 1}$.
\end{corollary}
\begin{proof}
By \cref{lem:layers}, $R_d(k)$ is a sum of $d$ terms $\sum_{j\le r}\binom kj$ with $r\le d-1$, and by
\cref{lem:layer-bound} each is at most $(k+1)^{r}\le(k+1)^{d\monus1}$.
\end{proof}

\subsection{Isolated clause families}

The next lemma is the counting core of the certificates. The assignments of $V$ that falsify a
clause $C$ form a subcube of codimension at most $\abs C$, and $y_C$ is a vertex of this subcube
that lies in no subcube of another clause of $S$. In this reading the lemma is the bound of Aharoni
and Holzman on irredundant families of subcubes, as presented with a polynomial proof by Ellis
\cite[Proposition~2]{ellis2011irredundant}, and Meshulam's bound \cite[Theorem~4]{ellis2011irredundant}
sharpens it. Our proof is the independence criterion of the linear-algebra method
\cite[Lemma~13.11]{jukna2011extremal}, applied in the space of multilinear polynomials of degree at
most $r$ \cite[Section~13.4]{jukna2011extremal}. Read for a minimally unsatisfiable clause set over
$V$, the lemma bounds the number of its clauses of length at most $r$ by the number of multilinear
monomials of degree at most $r$ in $\abs V$ variables.

\begin{lemma}[isolated clause families]\label{lem:private-rows}
Let $V\subseteq\N$ be finite, $r\in\N$, and let $S$ be a finite set of clauses such that every $C\in S$
has $\abs{C}\le r$ and $\vars(C)\subseteq V$. Suppose that for every $C\in S$ there is an assignment
$y_C$ that falsifies $C$ and satisfies every clause of $S\setminus\{C\}$. Then
$\abs{S}\le\sum_{j=0}^{r}\binom{\abs V}{j}$.
\end{lemma}
\begin{proof}
Work in the $\Q$-vector space $\Q^S$. For a finite set $s\subseteq\N$ and a clause $C$ define
$\mathbf r(s,C)\in\Q^S$ by
\[
\mathbf r(s,C)_D=\bigl[\,y_D(t)=1\text{ for all }t\in s,\text{ and }y_D\text{ falsifies }C\,\bigr]
\qquad(D\in S).
\]
Let $\mathcal M$ be the subspace spanned by the vectors $\mathbf r(s,\emptyset)$, where $\emptyset$ is the empty
clause and $s\subseteq V$ has $\abs{s}\le r$. There are at most $\sum_{j=0}^r\binom{\abs V}{j}$ such
sets, so $\dim \mathcal M\le\sum_{j=0}^r\binom{\abs V}{j}$.

\emph{Claim: if $\vars(C)\subseteq V$, $s\subseteq V$ and $\abs{s}+\abs{C}\le r$, then
$\mathbf r(s,C)\in \mathcal M$.} We argue by induction on $\abs C$. If $C$ is empty, $\mathbf r(s,C)$ is a spanning
vector. Otherwise write $C=(\ell,C')$ with $\ell=(t,b)$ and $t\in V$. An assignment falsifies $C$ if
and only if it falsifies $\ell$ and $C'$. If $b=0$, then $y_D$ falsifies $\ell$ exactly when
$y_D(t)=1$, so $\mathbf r(s,C)=\mathbf r(s\cup\{t\},C')$ with $\abs{s\cup\{t\}}+\abs{C'}\le r$, and the
induction hypothesis applies. If $b=1$, then $y_D$ falsifies $\ell$ exactly when $y_D(t)=0$, and
$\mathbf r(s,C)=\mathbf r(s,C')-\mathbf r(s\cup\{t\},C')$, where both terms lie in $\mathcal M$ by the induction
hypothesis.

Now let $C\in S$. For $D\in S$, $\mathbf r(\emptyset,C)_D=1$ if and only if $y_D$ falsifies $C$, which
holds for $D=C$ by the choice of $y_C$ and fails for $D\neq C$ because $y_D$ satisfies
$C\in S\setminus\{D\}$. So $\mathbf r(\emptyset,C)$ is the unit vector $\mathbf 1_C$, and $\mathbf 1_C\in \mathcal M$ by the
claim. Thus $\mathcal M=\Q^S$ and $\abs S=\dim \mathcal M\le\sum_{j=0}^r\binom{\abs V}{j}$.
\end{proof}

Calabro, Impagliazzo and Paturi call a pair $(F,G)$ of CNF formulas minimally unsatisfiable if
$F\cup G$ is unsatisfiable and $F'\cup G$ is satisfiable for every proper subset $F'$ of $F$. They
construct such pairs in which $F$ is a $(q-1)$-CNF formula with at least $m$ clauses on
$O(m^{1/(q-1)})$ variables \cite[Lemma~3]{calabro2013exact}. They describe their construction as
similar to one of Chen \cite[Proposition~3.2]{chen2009existentially}, acknowledge that Lee
\cite{lee2009size} obtained an almost identical construction independently, and state as an open
question whether other constructions use fewer variables \cite[p.~821]{calabro2013exact}.

\begin{corollary}[minimally unsatisfiable pairs]\label{cor:minimal-pair}
Let $V\subseteq\N$ be finite, $r\in\N$, and let $F$ and $G$ be finite sets of clauses such that
every $C\in F$ has $\abs{C}\le r$ and $\vars(C)\subseteq V$. Suppose that no assignment satisfies
all clauses of $F\cup G$ and that for every proper subset $F'$ of $F$ some assignment satisfies all
clauses of $F'\cup G$. Then $\abs{F}\le\sum_{j=0}^{r}\binom{\abs V}{j}$.
\end{corollary}
\begin{proof}
Let $C\in F$. Some assignment satisfies all clauses of $(F\setminus\{C\})\cup G$. It falsifies
$C$, since no assignment satisfies all clauses of $F\cup G$, and it satisfies every clause of
$F\setminus\{C\}$. \Cref{lem:private-rows} applies to $F$.
\end{proof}

With $r=q-1$, a minimally unsatisfiable pair with $m$ clauses in $F$ needs
$\Omega_q(m^{1/(q-1)})$ variables in $F$ alone. This proves that the variable count in the
construction of Calabro, Impagliazzo and Paturi has optimal order for every fixed width. The optimal
leading constant remains a separate question, and their question as literally phrased, whether other
constructions use fewer variables, stays open.

\subsection{Obstructions and certificates}\label{sec:obstructions}

For a clause $C$ and a finite set $V$ let $\inn CV$ be the subsequence of the literals of $C$ whose
variable lies in $V$, the \emph{inner part}, and $\out CV$ the subsequence of the remaining
literals, so $\abs C=\abs{\inn CV}+\abs{\out CV}$. For a clause set $O$ put
$\pins_V(O)=\vars(O)\setminus V$.

\begin{definition}[obstruction]\label{def:obstruction}
Let $F$ be a CNF formula, let $V$ be finite and let $\alpha$ be an assignment. A clause set $O$ is a
\emph{$(V,\alpha)$-obstruction for $F$} if
\begin{enumerate}[leftmargin=3em]
\item[(O1)] $O\subseteq\Cl(F)$;
\item[(O2)] every $C\in O$ is \emph{$\alpha$-dead outside $V$}: $\alpha$ falsifies every literal of
$C$ whose variable is not in $V$;
\item[(O3)] for every assignment $\beta$ there is $C\in O$ such that $\beta$ falsifies $\inn CV$;
\item[(O4)] for every $C\in O$ there is an assignment satisfying $\inn DV$ for every
$D\in O\setminus\{C\}$.
\end{enumerate}
\end{definition}

Conditions (O3) and (O4) say that the inner parts form a minimally unsatisfiable clause set
over $V$. Bubeck and Kleine B\"uning \cite[Lemma~4]{bubeck2010auxiliary} describe a quantified CNF
formula in the same way, through the minimal false subformulas of the parts of its clauses on bound
variables and the associated literals on free variables. The new ingredient here is the bound of
\cref{lem:sharp} on the number of free variables involved.

\begin{lemma}[existence of obstructions]\label{lem:obstruction}
If $\alpha$ has no $V$-completion in $F$, then a $(V,\alpha)$-obstruction for $F$ exists.
\end{lemma}
\begin{proof}
Let $A$ be the set of clauses of $F$ that are $\alpha$-dead outside $V$. We show that $A$ satisfies
(O3). Suppose some $\beta$ satisfies $\inn CV$ for every $C\in A$, and let
$\delta=\ov\alpha V\beta$. Let $C\in\Cl(F)$. If $C\in A$, then $\beta$ satisfies a literal $\ell$ of
$\inn CV$, and so does $\delta$ because $\vr(\ell)\in V$. If $C\notin A$, then $\alpha$ satisfies a
literal $\ell$ of $C$ with $\vr(\ell)\notin V$, and so does $\delta$. So $\delta\models F$ is a
$V$-completion of $\alpha$, which is impossible. Now let $O\subseteq A$ be a subset of minimum
cardinality satisfying (O3). Properties (O1) and (O2) hold because $O\subseteq A$. If (O4) failed for
some $C\in O$, then $O\setminus\{C\}$ would satisfy (O3), contradicting minimality.
\end{proof}

\begin{lemma}[unique tests]\label{lem:unique-test}
Let $O$ be a $(V,\alpha)$-obstruction for $F$.
\begin{enumerate}[leftmargin=3em]
\item[(a)] For every $C\in O$ there is an assignment $\beta_C$ that falsifies $\inn CV$ and satisfies
$\inn DV$ for all $D\in O\setminus\{C\}$.
\item[(b)] The map $C\mapsto\inn CV$ is injective on $O$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) Take $\beta$ from (O4). By (O3) some $D\in O$ has $\inn DV$ falsified by $\beta$, and this $D$ is
$C$. (b) If $C\neq D$ had $\inn CV=\inn DV$, then $\beta_C$ would satisfy $\inn DV=\inn CV$.
\end{proof}

\begin{lemma}[blocking]\label{lem:blocks}
Let $O$ be a $(V,\alpha)$-obstruction for $F$. Then $\pins_V(O)\subseteq\vars(F)\setminus V$, and no
assignment agreeing with $\alpha$ on $\pins_V(O)$ has a $V$-completion in $F$.
\end{lemma}
\begin{proof}
The inclusion follows from (O1). Let $\beta$ agree with $\alpha$ on $\pins_V(O)$, and suppose that
$\delta$ agrees with $\beta$ off $V$ and satisfies $F$. By (O3) some $C\in O$ has $\inn CV$ falsified
by $\delta$. As $\delta$ satisfies $C$, it satisfies a literal $\ell$ of $C$ with $\vr(\ell)\notin V$.
Then $\vr(\ell)\in\pins_V(O)$, so $\delta(\vr\ell)=\beta(\vr\ell)=\alpha(\vr\ell)$, and $\alpha$
satisfies $\ell$, contrary to (O2).
\end{proof}

\begin{lemma}[pin count]\label{lem:sharp}
Let $F$ have width at most $d$ and let $O$ be a $(V,\alpha)$-obstruction for $F$. Then
$\abs{\pins_V(O)}\le R_d(\abs V)$.
\end{lemma}
\begin{proof}
Each $C\in O$ contributes at most $\abs{\out CV}\le d\monus\abs{\inn CV}$ outer variables, so by
\cref{lem:layer-count} with $\lambda(C)=\abs{\inn CV}$,
\[
\abs{\pins_V(O)}\le\sum_{C\in O}\bigl(d\monus\abs{\inn CV}\bigr)=\sum_{r=0}^{d-1}\abs{O_r},\qquad
O_r=\{C\in O:\abs{\inn CV}\le r\}.
\]
Fix $r<d$ and let $S_r=\{\inn CV:C\in O_r\}$. By \cref{lem:unique-test}(b), $\abs{S_r}=\abs{O_r}$.
Every element of $S_r$ has length at most $r$ and variables in $V$, and the assignment $\beta_C$ of
\cref{lem:unique-test}(a) falsifies $\inn CV$ and satisfies every other element of $S_r$. By
\cref{lem:private-rows}, $\abs{O_r}\le\sum_{j=0}^r\binom{\abs V}j$. Summing over $r<d$ and applying
\cref{lem:layers} gives the claim.
\end{proof}

\begin{proof}[Proof of \cref{thm:twoblock}]
By \cref{lem:obstruction} there is a $(V,\alpha)$-obstruction $O$ for $F$. The set $I=\pins_V(O)$ lies
in $\vars(F)\setminus V$, no assignment of $\Cube(\alpha,I)$ has a $V$-completion by
\cref{lem:blocks}, and $\abs I\le R_d(k)$ by \cref{lem:sharp}.
\end{proof}

\begin{corollary}[elimination]\label{cor:projection}
Let $F$ be a CNF formula of width at most $d$ and $V\subseteq\N$ finite. There is a CNF formula $G$
of width at most $R_d(\abs V)$ whose variables lie in $\vars(F)\setminus V$ such that an assignment
satisfies $G$ if and only if it has a $V$-completion in $F$.
\end{corollary}
\begin{proof}
For every set $I\subseteq\vars(F)\setminus V$ with $\abs I\le R_d(\abs V)$ and every assignment
$\sigma$ of $I$ such that no assignment agreeing with $\sigma$ on $I$ has a $V$-completion, let $G$
contain the clause falsified exactly by the assignments that agree with $\sigma$ on $I$. An
assignment with a $V$-completion satisfies every such clause. An assignment $\alpha$ without one
falsifies the clause of the set $I$ given by \cref{thm:twoblock} and of $\sigma=\alpha|_I$.
\end{proof}

So eliminating $\abs V$ existential variables from a CNF formula of width $d$ leaves a CNF formula of
width at most $R_d(\abs V)$, and the function $\alpha\mapsto[\alpha\text{ has a }V\text{-completion}]$
has $0$-certificate complexity at most $R_d(\abs V)$.

\subsection{OR encodings with one existential block}

\begin{proof}[Proof of \cref{thm:or}(1)]
The all-zero assignment $\mathbf0$ has no $V$-completion, so \cref{thm:twoblock} gives $I$ with
$\abs I\le R_d(\abs V)$ such that no assignment vanishing on $I$ has a $V$-completion. If some
$i\in Y$ were not in $I$, the assignment $\chi_i$ with $\chi_i(j)=[j=i]$ would vanish on $I$ and have
no $V$-completion, although $\chi_i(i)=1$ with $i\in Y$. Hence $Y\subseteq I$.
\end{proof}

\begin{corollary}\label{cor:or-order}
Under the hypotheses of \cref{thm:or}(1), $\abs Y\le d\,(\abs V+1)^{d\monus1}$.
\end{corollary}
\begin{proof}
Combine \cref{thm:or}(1) with \cref{cor:radius-order}.
\end{proof}

So for $d\ge2$ a width-$d$ encoding of the OR of $n$ inputs with one existential block needs
$\Omega_d(n^{1/(d-1)})$ auxiliary variables. For $d\ge3$ the construction of Calabro, Impagliazzo and
Paturi \cite[Lemmas~2 and~3]{calabro2013exact} encodes the OR of $n$ inputs in this sense with
$O(n^{1/(d-1)})$ auxiliary variables, so the bound is tight up to a factor depending on $d$.

\begin{remark}\label{rem:radius-strict}
For $d\ge2$ and $\abs V\ge1$ the bound of \cref{thm:or}(1) is never attained, and
$\abs Y\le R_d(\abs V)-1$. The proofs of \cref{thm:twoblock} and \cref{thm:or}(1) give $Y\subseteq\pins_V(O)$ for a $(V,\mathbf0)$-obstruction $O$. If
some $C\in O$ has an empty inner part, then $\{C\}$ already satisfies (O3), so $O=\{C\}$ by (O4) and
$\abs{\pins_V(O)}\le d$. Otherwise the layer $O_0$ in the proof of \cref{lem:sharp} is empty, which
removes the term $\binom{\abs V}0=1$ from the bound, so $\abs{\pins_V(O)}\le R_d(\abs V)-1$. Both
cases give the claim because $R_d(\abs V)\ge d+(d-1)\abs V>d$.
\end{remark}

\section{Bounded rounds: false cores and the kernel}\label{sec:rounds}

\subsection{The evaluation game}

Two facts are used repeatedly. If $\alpha'=\ov{\ov\alpha U\beta}E\gamma$, then $\alpha'$ agrees with
$\ov\alpha U\beta$ off $E$ and with $\alpha$ off $U\cup E$, so every $\alpha'$-leaf of $P$ is an
$\alpha$-leaf of $(U,E)P$. Whether an assignment falsifies a clause $C$ depends only on its values on
$\vars(C)$.

\begin{lemma}[masking]\label{lem:mask}
Let $P$ be a prefix, $K,L$ clause sets, $D\subseteq\N$ finite with $D\cap\exb(P)=\emptyset$, and
$z,\alpha,\alpha'$ assignments such that
\begin{enumerate}[leftmargin=3em]
\item[(M1)] $\alpha$ and $\alpha'$ agree off $D$;
\item[(M2)] $\alpha'(i)=z(i)$ for every $i\in D\setminus\scope(P)$;
\item[(M3)] for every $\alpha$-leaf $f$ of $P$ that falsifies a clause of $K$, the assignment
$\ov fDz$ falsifies a clause of $L$.
\end{enumerate}
If $\alpha\in\Fal_P(K)$, then $\alpha'\in\Fal_P(L)$.
\end{lemma}
\begin{proof}
Induction on $\abs P$, for all $\alpha,\alpha'$ simultaneously. If $P=\eps$, then $\ov\alpha Dz=\alpha'$
by (M1) and (M2), and (M3) applied to the leaf $\alpha$ shows that $\alpha'$ falsifies a clause of $L$.

Let $P=(U,E)P'$ and let $\beta$ witness $\alpha\in\Fal_P(K)$. In the second game the universal player
plays $\beta'=\ov\beta Dz$. Fix $\gamma$ and put $\alpha_1=\ov{\ov\alpha U\beta}E\gamma$ and
$\alpha_1'=\ov{\ov{\alpha'}U{\beta'}}E\gamma$, so that $\alpha_1\in\Fal_{P'}(K)$. We check the
hypotheses for $P',\alpha_1,\alpha_1'$. First, $D\cap\exb(P')=\emptyset$. For (M1) let $i\notin D$. If
$i\in E$ both values are $\gamma(i)$, if $i\in U\setminus E$ they are $\beta(i)=\beta'(i)$, and
otherwise they are $\alpha(i)=\alpha'(i)$. For (M2) let $i\in D\setminus\scope(P')$. Then $i\notin E$
because $E\subseteq\exb(P)$. If $i\in U$ then $\alpha_1'(i)=\beta'(i)=z(i)$. Otherwise
$i\notin\scope(P)$ and $\alpha_1'(i)=\alpha'(i)=z(i)$ by (M2) for $P$. Condition (M3) holds because
every $\alpha_1$-leaf of $P'$ is an $\alpha$-leaf of $P$. By the induction hypothesis
$\alpha_1'\in\Fal_{P'}(L)$, and as $\gamma$ was arbitrary, $\beta'$ witnesses $\alpha'\in\Fal_P(L)$.
\end{proof}

\begin{corollary}[leaf transfer]\label{cor:lift}
If every $\alpha$-leaf of $P$ that falsifies a clause of $K$ also falsifies a clause of $L$, then
$\alpha\in\Fal_P(K)$ implies $\alpha\in\Fal_P(L)$. In particular $\Fal_P(K)\subseteq\Fal_P(L)$
whenever $K\subseteq L$.
\end{corollary}
\begin{proof}
Apply \cref{lem:mask} with $D=\emptyset$ and $\alpha'=\alpha$.
\end{proof}

\begin{lemma}[witness of a needed clause]\label{lem:witness}
If $\alpha\in\Fal_P(K)$ and $\alpha\notin\Fal_P(K\setminus\{c\})$, then some $\alpha$-leaf of $P$
falsifies $c$.
\end{lemma}
\begin{proof}
Otherwise every $\alpha$-leaf of $P$ that falsifies a clause of $K$ falsifies a clause of
$K\setminus\{c\}$, and \cref{cor:lift} gives $\alpha\in\Fal_P(K\setminus\{c\})$.
\end{proof}

\begin{lemma}[copying]\label{lem:copy}
If $K\subseteq L$ and $\alpha,\alpha'$ agree on $\vars(K)$, then $\alpha\in\Fal_P(K)$ implies
$\alpha'\in\Fal_P(L)$.
\end{lemma}
\begin{proof}
Induction on $\abs P$. For $P=\eps$, a clause of $K$ falsified by $\alpha$ is falsified by $\alpha'$
and lies in $L$. For $P=(U,E)P'$ the witness $\beta$ for $\alpha$ also works for $\alpha'$, since
$\ov{\ov\alpha U\beta}E\gamma$ and $\ov{\ov{\alpha'}U\beta}E\gamma$ agree on $\vars(K)$ for every
$\gamma$.
\end{proof}

\begin{lemma}[only outer values on the formula matter]\label{lem:outside}
If $\alpha,\alpha'$ agree on $\vars(K)\setminus\scope(P)$, then $\alpha\in\Fal_P(K)$ if and only if
$\alpha'\in\Fal_P(K)$.
\end{lemma}
\begin{proof}
Induction on $\abs P$. For $P=\eps$ apply \cref{lem:copy} with $L=K$ in both directions. For
$P=(U,E)P'$ and all $\beta,\gamma$, the assignments $\ov{\ov\alpha U\beta}E\gamma$ and
$\ov{\ov{\alpha'}U\beta}E\gamma$ coincide on $U\cup E$ and agree on
$\vars(K)\setminus\scope(P)$, hence on $\vars(K)\setminus\scope(P')$, and the induction hypothesis
applies for each $\beta$ and $\gamma$.
\end{proof}

For $W\subseteq\N$ and $P=(U_1,E_1)\cdots(U_t,E_t)$ let
$P|_W=(U_1\cap W,E_1\cap W)\cdots(U_t\cap W,E_t\cap W)$, and let
$\plays(P)=\prod_{i=1}^{t}2^{\abs{U_i}}2^{\abs{E_i}}$ be the number of complete plays when each move
is a choice of values on its block.

\begin{lemma}[restricting the prefix]\label{lem:trim}
Let $W=\vars(K)$. If $\alpha,\alpha'$ agree on $W$, then $\alpha\in\Fal_P(K)$ if and only if
$\alpha'\in\Fal_{P|_W}(K)$.
\end{lemma}
\begin{proof}
Induction on $\abs P$. For $P=\eps$ falsification of a clause of $K$ depends only on the values on
$W$. For $P=(U,E)P'$ and all $\beta,\gamma$, the assignments $\ov{\ov\alpha U\beta}E\gamma$ and
$\ov{\ov{\alpha'}{U\cap W}\beta}{E\cap W}\gamma$ agree on $W$: at $i\in W\cap E$ both are $\gamma(i)$,
at $i\in W\cap U\setminus E$ both are $\beta(i)$, and at the other $i\in W$ they are
$\alpha(i)=\alpha'(i)$. The induction hypothesis gives the equivalence for each $(\beta,\gamma)$.
\end{proof}

\subsection{Crossing pairs}

\begin{lemma}[crossing pairs]\label{lem:bunch}
Let $J$ be a finite set and $(S_j,T_j)_{j\in J}$ pairs of finite sets with $\abs{S_j}\le p$,
$\abs{T_j}\le h$ and $S_j\cap T_j=\emptyset$ for all $j$, and $T_i\cap S_j\neq\emptyset$ for all
$i\neq j$ in $J$. Then $\abs J\le(h+1)^p$.
\end{lemma}
\begin{proof}
Induction on $p$. If $p=0$, all $S_j$ are empty and $J$ has at most one element. Assume the claim for
$p$ and consider a family with $\abs{S_j}\le p+1$ and $J\neq\emptyset$. Fix $i\in J$, and for
$\ell\in T_i$ let $J_\ell=\{j\in J:\ell\in S_j\}$. The family $(S_j\setminus\{\ell\},T_j)_{j\in J_\ell}$
satisfies the hypotheses with $p$: the sets $S_j\setminus\{\ell\}$ have at most $p$ elements, and for
$j\neq j'$ in $J_\ell$ an element $\tau\in T_j\cap S_{j'}$ differs from $\ell$ because $\ell\in S_j$ is
not in $T_j$. Hence $\abs{J_\ell}\le(h+1)^p$. Every $j\in J\setminus\{i\}$ has $S_j$ meeting $T_i$, so
$\abs J\le1+h(h+1)^p\le(h+1)^{p+1}$.
\end{proof}

The hypotheses of \cref{lem:bunch} are those of Bollob\'as's set-pair inequality
\cite{bollobas1965generalized}, which bounds $\abs J$ by $\binom{h+p}{p}$. The weaker bound suffices
for the exponents in this paper and is the one we formalised.

\subsection{Small false cores}

For a single round, minimal false clause sets are the minimal false subformulas through which
Bubeck and Kleine B\"uning \cite[Lemma~4]{bubeck2010auxiliary} describe quantified CNF formulas.
This subsection bounds their size for every fixed number of rounds.

For a clause $C$ and a set $W$ let $\litW CW=\{\ell\in\lit(C):\vr(\ell)\in W\}$.

\begin{lemma}\label{lem:vars-bound}
If $K$ has width at most $d$, then $\abs{\vars(K)}\le d\abs K$.
\end{lemma}
\begin{proof}
Each $C\in K$ has $\abs{\vars(C)}\le\abs C\le d$.
\end{proof}

\begin{lemma}[barrier]\label{lem:barrier}
Let $(U,E)$ be a round, $P$ a prefix and $W=E\cup\scope(P)$. Let $\alpha,\beta,\gamma$ be assignments
and $\alpha'=\ov{\ov\alpha U\beta}E\gamma$, let $R\subseteq K$ be clause sets and $c$ a clause, and
assume
\begin{enumerate}[leftmargin=3em]
\item[(B1)] $\alpha'\in\Fal_P(R)$ and $\alpha'\notin\Fal_P(K\setminus\{c\})$;
\item[(B2)] for every $c'\in K$ there is an assignment $z_{c'}$ that falsifies $c'$ and agrees with
$\ov\alpha U\beta$ off $W$.
\end{enumerate}
Let $\Gamma=E\cup\exb(P)\cup\vars(R)$ and $\Theta=(\Gamma\times\Bo)\setminus\litW cW$. Then
$\Theta\cap\litW{c'}W\neq\emptyset$ for every $c'\in K\setminus\{c\}$.
\end{lemma}
\begin{proof}
Suppose $c'\in K\setminus\{c\}$ has $\Theta\cap\litW{c'}W=\emptyset$, and let $z=z_{c'}$ and
$D=\scope(P)\setminus\Gamma$, so that $D\cap\exb(P)=\emptyset$. We apply \cref{lem:mask} to $P$, the
clause sets $R$ and $K\setminus\{c\}$, the set $D$, $z$, and $\alpha'$ in both roles. (M1) is trivial
and (M2) is vacuous because $D\subseteq\scope(P)$. For (M3) let $f$ be an $\alpha'$-leaf of $P$
falsifying some $q\in R$, and $g=\ov fDz$.

If $q\neq c$, then $q\in K\setminus\{c\}$ and $\vars(q)\subseteq\Gamma$ is disjoint from $D$, so $g$
falsifies $q$. If $q=c$, we show that $g$ falsifies $c'$. Let $\ell=(i,s)\in\lit(c')$ and suppose that
$g$ satisfies $\ell$. Since $z$ falsifies $c'$, $z(i)\neq s$. If $i\in D$, then $g(i)=z(i)$, a
contradiction. If $i\notin D$ and $i\in W$, then $i\in\Gamma$, so $\ell\in\litW{c'}W$ and
$\ell\in\Gamma\times\Bo$. As $\ell\notin\Theta$, we get $\ell\in\litW cW$, and $f$ satisfies $\ell$
because $f(i)=g(i)$, so $f$ satisfies $c=q$, a contradiction. If $i\notin W$, then $f(i)=\alpha'(i)$
because $i\notin\scope(P)$, and $\alpha'(i)=(\ov\alpha U\beta)(i)=z(i)$ by (B2) because $i\notin E$.
Also $g(i)=f(i)$, so $g(i)=z(i)\neq s$, a contradiction.

So (M3) holds, and \cref{lem:mask} turns $\alpha'\in\Fal_P(R)$ into
$\alpha'\in\Fal_P(K\setminus\{c\})$, contradicting (B1).
\end{proof}

\begin{lemma}\label{lem:barrier-bound}
In \cref{lem:barrier}, if $R$ has width at most $d$ and $\abs R\le n$, then
$\abs\Theta\le2(\abs{\exb((U,E)P)}+dn)$.
\end{lemma}
\begin{proof}
By \cref{lem:vars-bound}, $\abs\Theta\le2\abs\Gamma\le2(\abs{E\cup\exb(P)}+\abs{\vars(R)})\le2(\abs{\exb((U,E)P)}+dn)$.
\end{proof}

\begin{definition}[the core bound]\label{def:bound}
For $k,d\in\N$ let $B_0(k,d)=1$ and $B_{t+1}(k,d)=\bigl(2(k+d\,B_t(k,d))+1\bigr)^d$.
\end{definition}

For fixed $d\ge1$ and $t\ge1$, $B_t(k,d)$ is a polynomial in $k$ of degree $d^t$. A prefix $P$ has
\emph{core bound $n$ at width $d$} if for every clause set $K$ of width at most $d$ and every
$\alpha\in\Fal_P(K)$ there is $R\subseteq K$ with $\abs R\le n$ and $\alpha\in\Fal_P(R)$.

\begin{proposition}[adding a round]\label{prop:extend-core}
If $P$ has core bound $n$ at width $d$, then $(U,E)P$ has core bound
$\bigl(2(\abs{\exb((U,E)P)}+dn)+1\bigr)^d$ at width $d$.
\end{proposition}
\begin{proof}
Let $K_0$ have width at most $d$ and $\alpha\in\Fal_{(U,E)P}(K_0)$. Choose $K\subseteq K_0$ of minimum
cardinality with $\alpha\in\Fal_{(U,E)P}(K)$. It suffices to bound $\abs K$. Fix $\beta$ witnessing
$\alpha\in\Fal_{(U,E)P}(K)$ and write $\alpha_\gamma=\ov{\ov\alpha U\beta}E\gamma$.

For $c\in K$, minimality gives $\alpha\notin\Fal_{(U,E)P}(K\setminus\{c\})$, so there is $\gamma_c$
with $\alpha_{\gamma_c}\notin\Fal_P(K\setminus\{c\})$, while $\alpha_{\gamma_c}\in\Fal_P(K)$. By
\cref{lem:witness} some $\alpha_{\gamma_c}$-leaf $z_c$ of $P$ falsifies $c$, and it agrees with
$\ov\alpha U\beta$ off $E\cup\scope(P)$. By the hypothesis on $P$ there is $R_c\subseteq K$ with
$\abs{R_c}\le n$ and $\alpha_{\gamma_c}\in\Fal_P(R_c)$.

Let $W=E\cup\scope(P)$, $S_c=\litW cW$, and let $T_c$ be the set $\Theta$ of \cref{lem:barrier} for
$c$, $\gamma=\gamma_c$ and $R=R_c$. Then $\abs{S_c}\le d$,
$\abs{T_c}\le2(\abs{\exb((U,E)P)}+dn)$ by \cref{lem:barrier-bound}, $S_c\cap T_c=\emptyset$ by
definition, and $T_c\cap S_{c'}\neq\emptyset$ for $c\neq c'$ in $K$ by \cref{lem:barrier}, whose
hypotheses were verified above. \Cref{lem:bunch} bounds $\abs K$.
\end{proof}

\begin{proposition}[small cores]\label{prop:small-core}
If $\abs{\exb(P)}\le k$, then $P$ has core bound $B_{\abs P}(k,d)$ at width $d$.
\end{proposition}
\begin{proof}
Induction on $\abs P$. If $P=\eps$ and $\alpha$ falsifies $C\in K$, take $R=\{C\}$. If $P=(U,E)P'$, then
$P'$ has core bound $B_{\abs{P'}}(k,d)$ by induction, and \cref{prop:extend-core} gives the core bound
$(2(\abs{\exb(P)}+dB_{\abs{P'}}(k,d))+1)^d\le B_{\abs P}(k,d)$.
\end{proof}

\begin{theorem}[small false cores]\label{thm:cores}
Let $d,k\in\N$.
\begin{enumerate}[leftmargin=3em]
\item[(a)] Let $K$ be a clause set of width at most $d$, $P$ a prefix with $\abs{\exb(P)}\le k$, and
$\alpha\in\Fal_P(K)$. Then there is $R\subseteq K$ with $\abs{R}\le B_{\abs{P}}(k,d)$ and
$\alpha\in\Fal_P(R)$.
\item[(b)] Let $K$ be a clause set of width at most $d$, $(U,E)$ a round, $P$ a prefix with
$\abs{\exb((U,E)P)}\le k$, and $\alpha,\beta$ assignments such that
$\ov{\ov{\alpha}{U}{\beta}}{E}{\gamma}\in\Fal_P(K)$ for every $\gamma$. Then there is $I\subseteq U$
with $\abs{I}\le d\,B_{\abs{P}+1}(k,d)$ such that $\ov{\ov{\alpha}{U}{\beta'}}{E}{\gamma}\in\Fal_P(K)$
for every $\beta'\in\Cube(\beta,I)$ and every $\gamma$.
\end{enumerate}
\end{theorem}

In (b) the prefix $(U,E)P$ has $t=\abs P+1$ rounds, and a first move $\beta$ of the universal player
that wins against every reply on $E$ keeps winning on the subcube of $\beta$ fixed by at most $d\,B_t(k,d)$ positions of $U$.

\begin{proof}
Part (a) is \cref{prop:small-core}. For (b) let $P_0=(\emptyset,E)P$ and $\alpha_0=\ov\alpha U\beta$.
For all $\beta_0,\gamma$ we have $\ov{\ov{\alpha_0}{\emptyset}{\beta_0}}E\gamma
=\ov{\ov\alpha U\beta}E\gamma\in\Fal_P(K)$, so $\alpha_0\in\Fal_{P_0}(K)$. Since
$\exb(P_0)=\exb((U,E)P)$ and $\abs{P_0}=\abs P+1$, \cref{prop:small-core} yields $R\subseteq K$ with
$\abs R\le B_{\abs P+1}(k,d)$ and $\ov{\ov\alpha U\beta}E\gamma\in\Fal_P(R)$ for every $\gamma$. Let
$I=\vars(R)\cap U$, so $\abs I\le d\abs R$ by \cref{lem:vars-bound}. For $\beta'\in\Cube(\beta,I)$ and
every $\gamma$, the assignments $\ov{\ov\alpha U\beta}E\gamma$ and $\ov{\ov\alpha U{\beta'}}E\gamma$
agree on $\vars(R)$, and \cref{lem:copy} with $R\subseteq K$ gives the claim.
\end{proof}

\subsection{The kernel}\label{sec:kernel}

\begin{definition}[capped packing and the kernel]\label{def:kernel}
Let $d,H\in\N$. For a clause set $L$ and a finite set $A$ of literals put
$\Sp_L(A)=\{D\in L: A\subseteq\lit(D)\}$. A clause $C$ is \emph{$(d,H)$-acceptable for $L$} if
$\abs{\Sp_L(A)}<(H+1)^{d\monus\abs{A}}$ for every $A\subseteq\lit(C)$. For a CNF formula
$F=(C_1,\dots,C_m)$ let $L_{m+1}=\emptyset$ and, for $j=m,m-1,\dots,1$, let $L_j=L_{j+1}\cup\{C_j\}$ if
$C_j$ is tautology-free and $(d,H)$-acceptable for $L_{j+1}$, and $L_j=L_{j+1}$ otherwise. Set
$\pack_{d,H}(F)=L_1$. For $k,t\in\N$ the \emph{kernel} is $\Ker_{k,d,t}(F)=\pack_{d,H}(F)$ with $H=2(k+d\,B_t(k,d))$.
\end{definition}

Thus $F$ is scanned once, from its last clause to its first, and $H$ is determined by $k$, $d$
and $t$, which must be known before the scan begins. A forward streaming implementation applies the
same rule to the reversed list $(C_m,\dots,C_1)$, which has the same clause set. As
\cref{lem:represents} and \cref{thm:kernel} hold for every order of the clauses, they hold for this
variant as well. This is the one-pass rule of Fafianie and Kratsch for $d$-Hitting Set
\cite[Section~3]{fafianie2014streaming}, which stores an incoming set unless one of its
subsets $C$ already lies in $(d-\abs C)!\,(k+1)^{d-\abs C}$ stored sets, used with the
factorial-free threshold $(k+1)^{d-\abs C}$ of their linear-time kernel \cite[Section~8,
Algorithm~4, Observation~4 and Theorem~6 of the arXiv version]{fafianie2015shortcut}, whose bound
$(k+1)^d$ Bannach, Skambath and Tantau also report \cite[Section~3.1, after
Theorem~3.11]{bannach2020kernelizing}, and with $H$ in place of $k$. A clause set $L$ is \emph{$(d,H)$-capped} if $\abs{\Sp_L(A)}\le(H+1)^{d\monus\abs A}$ for
every finite set $A$ of literals.

\begin{lemma}[insertion]\label{lem:cap-insert}
If $L$ is $(d,H)$-capped and $C$ is $(d,H)$-acceptable for $L$, then $L\cup\{C\}$ is $(d,H)$-capped.
\end{lemma}
\begin{proof}
If $A\subseteq\lit(C)$, then $\abs{\Sp_{L\cup\{C\}}(A)}\le\abs{\Sp_L(A)}+1\le(H+1)^{d\monus\abs A}$ by
acceptability. Otherwise $\Sp_{L\cup\{C\}}(A)=\Sp_L(A)$.
\end{proof}

\begin{lemma}\label{lem:cap-size}
A $(d,H)$-capped clause set $L$ has at most $(H+1)^d$ clauses.
\end{lemma}
\begin{proof}
By definition, $\Sp_L(\emptyset)=L$.
\end{proof}

\begin{lemma}[a clause avoiding few literals]\label{lem:cap-free}
Let $L$ be $(d,H)$-capped of width at most $d$, and let $A,Z$ be finite sets of literals with
$A\cap Z=\emptyset$, $\abs Z\le H$ and $\abs{\Sp_L(A)}\ge(H+1)^{d\monus\abs A}$. Then some $D\in L$
has $\lit(D)\cap Z=\emptyset$.
\end{lemma}
\begin{proof}
Suppose that every $D\in L$ meets $Z$. There is $D\in\Sp_L(A)$. It contains some $\eta\in Z$, and
$\eta\notin A$, so $\abs A<\abs{\lit(D)}\le d$ and $d\monus\abs A=d-\abs A\ge1$. Every
$D\in\Sp_L(A)$ lies in $\Sp_L(A\cup\{\eta\})$ for some $\eta\in Z$, so by the cap
\[
(H+1)^{d-\abs A}\le\abs{\Sp_L(A)}\le\sum_{\eta\in Z}\abs{\Sp_L(A\cup\{\eta\})}
\le H\,(H+1)^{d-\abs A-1}<(H+1)^{d-\abs A},
\]
a contradiction.
\end{proof}

\begin{lemma}[rejected clauses are replaceable]\label{lem:discarded}
Let $L$ be $(d,H)$-capped of width at most $d$ and $C$ a clause that is not $(d,H)$-acceptable for $L$.
If $Z$ is a set of literals with $\abs Z\le H$ and $\lit(C)\cap Z=\emptyset$, then some $D\in L$ has
$\lit(D)\cap Z=\emptyset$.
\end{lemma}
\begin{proof}
Non-acceptability gives $A\subseteq\lit(C)$ with $\abs{\Sp_L(A)}\ge(H+1)^{d\monus\abs A}$, and
$A\cap Z=\emptyset$. Apply \cref{lem:cap-free}.
\end{proof}

\begin{lemma}\label{lem:plain}
A clause is tautology-free if and only if some assignment falsifies it.
\end{lemma}
\begin{proof}
If $C$ is tautology-free, the assignment $z(i)=[(i,0)\in\lit(C)]$ falsifies every literal of $C$. If
$z$ falsifies $C$, then $C$ cannot contain both $(i,0)$ and $(i,1)$.
\end{proof}

A clause set $L$ \emph{$(d,H)$-represents} the formula $F$ if
\begin{enumerate}[leftmargin=3em]
\item[(R1)] $L\subseteq\Cl(F)$;
\item[(R2)] every clause of $L$ is falsified by some assignment;
\item[(R3)] $L$ is $(d,H)$-capped;
\item[(R4)] for every tautology-free $C\in\Cl(F)$ and every set $Z$ of literals with
$\abs Z\le H$ and $\lit(C)\cap Z=\emptyset$, some $D\in L$ has $\lit(D)\cap Z=\emptyset$.
\end{enumerate}

\begin{lemma}[packing represents]\label{lem:represents}
If $F$ has width at most $d$, then $\pack_{d,H}(F)$ $(d,H)$-represents $F$.
\end{lemma}
\begin{proof}
With the notation of \cref{def:kernel} let $F_j=(C_j,\dots,C_m)$. We show by downward induction on $j$
that $L_j$ represents $F_j$. For $j=m+1$ all conditions hold trivially. Let $j\le m$ and assume that
$L_{j+1}$ represents $F_{j+1}$. By (R1) it has width at most $d$. If $C_j$ is tautology-free and
acceptable, then $L_j=L_{j+1}\cup\{C_j\}$. Here (R1) is clear, (R2) holds for $C_j$ by \cref{lem:plain},
(R3) holds by \cref{lem:cap-insert}, and for (R4) the clause $C_j$ serves for $C=C_j$, while for the
other clauses the hypothesis applies. Otherwise $L_j=L_{j+1}$ and (R1)--(R3) are inherited. For (R4)
with $C=C_j$ tautology-free, $C_j$ is not acceptable for $L_{j+1}$, and \cref{lem:discarded} applies.
\end{proof}

For a prefix $P$, a clause set $K$ and a clause $c$ let
$\forb_P(K,c)=\bigl((\exb(P)\cup\vars(K))\times\Bo\bigr)\setminus\lit(c)$.

\begin{lemma}[swapping a clause]\label{lem:swap}
Let $\alpha\in\Fal_P(K)$, let $c$ be a clause, and let $c'$ be a clause with
$\vars(c')\subseteq\scope(P)$ that is falsified by some assignment and satisfies
$\lit(c')\cap\forb_P(K,c)=\emptyset$. Then $\alpha\in\Fal_P\bigl((K\setminus\{c\})\cup\{c'\}\bigr)$.
\end{lemma}
\begin{proof}
Let $z$ falsify $c'$ and $D=\scope(P)\setminus(\exb(P)\cup\vars(K))$, so $D\cap\exb(P)=\emptyset$.
Apply \cref{lem:mask} with the clause sets $K$ and $K'=(K\setminus\{c\})\cup\{c'\}$, the set $D$, $z$,
and $\alpha$ in both roles. Condition (M1) is trivial and (M2) is vacuous. For (M3) let $f$ falsify $q\in K$ and
$g=\ov fDz$. If $q\neq c$, then $q\in K'$ and $g$ agrees with $f$ on $\vars(q)$, so $g$ falsifies
$q$. If $q=c$, let $\ell=(i,s)\in\lit(c')$ with $g(i)=s$. If $i\in D$ then $z(i)=s$, contradicting
the choice of $z$. Otherwise $i\in\exb(P)\cup\vars(K)$, and $\ell\notin\forb_P(K,c)$ gives
$\ell\in\lit(c)$. As $f(i)=g(i)=s$, $f$ satisfies $c=q$, a contradiction. So $g$ falsifies $c'\in K'$.
\end{proof}

\begin{lemma}[shrinking into the kernel]\label{lem:shrink}
Let $F$ have width at most $d$ and $\vars(F)\subseteq\scope(P)$, let $L$ $(d,H)$-represent $F$, and
let $n\in\N$ with $2(\abs{\exb(P)}+dn)\le H$. If $K\subseteq\Cl(F)$, $\abs K\le n$ and
$\alpha\in\Fal_P(K)$, then $\alpha\in\Fal_P(L)$.
\end{lemma}
\begin{proof}
Strong induction on $\abs{K\setminus L}$. If $K\subseteq L$, apply \cref{cor:lift}. Otherwise pick
$c\in K\setminus L$. If $\alpha\in\Fal_P(K\setminus\{c\})$, apply the induction hypothesis to
$K\setminus\{c\}$. Otherwise \cref{lem:witness} gives an assignment falsifying $c$, so $c$ is
tautology-free by \cref{lem:plain}. By \cref{lem:vars-bound},
$\abs{\forb_P(K,c)}\le2(\abs{\exb(P)}+dn)\le H$, and $\lit(c)\cap\forb_P(K,c)=\emptyset$. By (R4) there
is $c'\in L$ with $\lit(c')\cap\forb_P(K,c)=\emptyset$. By (R1) $\vars(c')\subseteq\scope(P)$, and by
(R2) $c'$ is falsifiable. \Cref{lem:swap} gives $\alpha\in\Fal_P(K')$ for
$K'=(K\setminus\{c\})\cup\{c'\}$. Now $K'\subseteq\Cl(F)$, $\abs{K'}\le n$ and
$K'\setminus L\subsetneq K\setminus L$, so the induction hypothesis applies to $K'$.
\end{proof}

\begin{proof}[Proof of \cref{thm:kernel}]
Let $H=2(k+dB_t(k,d))$, so that $L=\pack_{d,H}(F)$ and $(H+1)^d=B_{t+1}(k,d)$. By
\cref{lem:represents}, $L$ $(d,H)$-represents $F$. (1) By (R3) and \cref{lem:cap-size},
$\abs L\le B_{t+1}(k,d)$. (2) By \cref{lem:vars-bound} and (1), $\abs W\le d\abs L\le dB_{t+1}(k,d)$.
(3) If $\alpha\in\Fal_P(L)$ then $\alpha\in\Fal_P(\Cl(F))$ by \cref{cor:lift}. Conversely,
\cref{prop:small-core} gives $R\subseteq\Cl(F)$ with $\abs R\le B_t(k,d)$ and $\alpha\in\Fal_P(R)$,
and since $2(\abs{\exb(P)}+dB_t(k,d))\le H$, \cref{lem:shrink} gives $\alpha\in\Fal_P(L)$. Finally
\cref{lem:trim} with $K=L$ gives $\alpha\in\Fal_P(L)$ if and only if $\alpha\in\Fal_{P|_W}(L)$.
(4) The number of plays is $\plays(P|_W)=\prod_{i=1}^t2^{\abs{U_i\cap W}+\abs{E_i\cap W}}\le2^{2t\abs W}$, and (2) applies.
\end{proof}

\begin{remark}\label{rem:kernel-bits}
\Cref{thm:kernel} bounds the number of clauses and of active variables of the kernel. It says
nothing about bit size or construction time, and the following complements are not formalised. Let
$d$ and $t$ be fixed and let $P$ cover $\vars(F)$. Renumber the variables of $W$ densely as
$0,\dots,\abs W-1$ and encode $L$ together with the tags in $[2t]$ that the restricted prefix $P|_W$
gives to these variables. By (1) and (2) this takes $O_{d,t}(B_{t+1}(k,d)\log(k+2))$ bits, the
renamed instance has at most $k$ existential variables, and by (3) it is true if and only if the
QBF $P\colon\Cl(F)$ is true. The kernel is computed in time polynomial in the input length, since
each incoming clause has at most $2^d$ subsets $A$ of its literals, and the scan keeps the counts
$\abs{\Sp_L(A)}$ of these subsets and updates them when it inserts a clause.
\end{remark}

\section{Four blocks: certificates and encodings}\label{sec:four}

\subsection{Certificates for failed first moves}

Throughout this subsection $X,U,V$ are finite sets, $W=X\cup U\cup V$, and $\Fails=\Fails_{X,U,V}$.
Since $\ov{\ov\alpha\emptyset\beta}X\xi=\ov\alpha X\xi$, we have $\alpha\in\Fails(K)$ if and only if
$\alpha\in\Fal_{(\emptyset,X)(U,V)}(K)$, a two-round prefix with $\exb=X\cup V$ and $\scope=W$.

\begin{lemma}[obstruction for the last round]\label{lem:last-obstruction}
Let $K$ have width at most $d$ and $\alpha\in\Fal_{(U,V)}(K)$. Then there is $R\subseteq K$ with
$\alpha\in\Fal_{(U,V)}(R)$ and $\abs{\vars(R)\setminus V}\le R_d(\abs V)$.
\end{lemma}
\begin{proof}
Let $\beta$ witness $\alpha\in\Fal_{(U,V)}(K)$ and $\alpha_0=\ov\alpha U\beta$, and regard $K$ as a CNF
formula. Then $\alpha_0$ has no $V$-completion in $K$, since a completion $\delta$ would satisfy
$\delta=\ov{\alpha_0}V\delta$. \Cref{lem:obstruction} gives a $(V,\alpha_0)$-obstruction $R$ for $K$,
and \cref{lem:sharp} gives $\abs{\vars(R)\setminus V}\le R_d(\abs V)$. For every $\gamma$ the
assignment $\delta=\ov{\alpha_0}V\gamma$ falsifies $\inn CV$ for some $C\in R$ by (O3), and its
literals outside $V$ are falsified by $\alpha_0$ by (O2), hence by $\delta$. So $\beta$ witnesses
$\alpha\in\Fal_{(U,V)}(R)$.
\end{proof}

\begin{definition}[critical sets]\label{def:critical}
A clause set $K$ is \emph{critical} for $\alpha$ if $\alpha\in\Fails(K)$ and for every $c\in K$ there
is $\xi_c$ with $\ov\alpha X{\xi_c}\notin\Fal_{(U,V)}(K\setminus\{c\})$.
\end{definition}

\begin{lemma}\label{lem:dead}
If $K$ is critical for $\alpha$ and $c\in K$, some assignment $z_c$ falsifies $c$ and agrees with
$\alpha$ off $W$.
\end{lemma}
\begin{proof}
Apply \cref{lem:witness} to $\ov\alpha X{\xi_c}\in\Fal_{(U,V)}(K)$. The leaf it provides agrees with
$\ov\alpha X{\xi_c}$ off $U\cup V$, hence with $\alpha$ off $W$.
\end{proof}

\begin{lemma}\label{lem:touches}
If $K$ is critical for $\alpha$ and $\abs K\ge2$, every $c\in K$ has a literal whose variable lies in
$X\cup V$.
\end{lemma}
\begin{proof}
Suppose $c\in K$ has no such literal, let $z=z_c$ and pick $c'\in K\setminus\{c\}$. We show
$\ov\alpha X{\xi_{c'}}\in\Fal_{(U,V)}(K\setminus\{c'\})$ with the universal move $z$, contradicting
criticality. Let $\gamma$ be arbitrary, $\delta=\ov{\ov{\ov\alpha X{\xi_{c'}}}Uz}V\gamma$ and
$(i,s)\in\lit(c)$. Then $i\notin X\cup V$. If $i\in U$ then $\delta(i)=z(i)$, and otherwise
$\delta(i)=\alpha(i)=z(i)$. So $\delta$ falsifies $c\in K\setminus\{c'\}$.
\end{proof}

For $k,b,d\in\N$ put
\[
\theta_d(k,b)=\bigl(1+2k\,(2(k+R_d(b))+1)^{d\monus2}\bigr)\,d.
\]

\begin{lemma}[barriers for critical sets]\label{lem:critical-barriers}
Let $K$ be critical for $\alpha$, of width at most $d$, with $\abs{X\cup V}\le k$. There are sets
$T_c$ of literals, for $c\in K$, with $\abs{T_c}\le2(k+R_d(\abs V))$, $T_c\cap\litW cW=\emptyset$, and
$T_c\cap\litW{c'}W\neq\emptyset$ for all $c\neq c'$ in $K$.
\end{lemma}
\begin{proof}
For $c\in K$, \cref{lem:last-obstruction} gives $R_c\subseteq K$ with
$\ov\alpha X{\xi_c}\in\Fal_{(U,V)}(R_c)$ and $\abs{\vars(R_c)\setminus V}\le R_d(\abs V)$. Apply
\cref{lem:barrier} to the round $(\emptyset,X)$, the prefix $(U,V)$, the assignments
$\alpha,\beta=\alpha,\gamma=\xi_c$, the sets $R_c\subseteq K$ and the clause $c$. Here
$\alpha'=\ov\alpha X{\xi_c}$ and the set $W$ of that lemma is $X\cup U\cup V$. Condition (B1) holds by the
choice of $R_c$ and $\xi_c$, and (B2) by \cref{lem:dead}. Let $T_c=\Theta$, built from
$\Gamma_c=X\cup V\cup\vars(R_c)\subseteq(X\cup V)\cup(\vars(R_c)\setminus V)$. Then
$\abs{T_c}\le2(k+R_d(\abs V))$, and the other two properties are the definition of $\Theta$ and the
conclusion of \cref{lem:barrier}.
\end{proof}

Call $c\in K$ \emph{mixed} if $\vars(c)\not\subseteq W$, and let $\mathrm{Mix}(K)$ be the set of mixed clauses
of $K$.

\begin{lemma}[groups]\label{lem:group}
Under the hypotheses of \cref{lem:critical-barriers}, for every literal $\ell$,
\[
\abs{\{c\in \mathrm{Mix}(K):\ell\in\litW cW\}}\le\bigl(2(k+R_d(\abs V))+1\bigr)^{d\monus2}.
\]
\end{lemma}
\begin{proof}
Let $J$ be the set on the left, and for $c\in J$ put $S_c=\litW cW\setminus\{\ell\}$ with $T_c$ from
\cref{lem:critical-barriers}. As $c$ is mixed, $\abs{\litW cW}<\abs{\lit(c)}\le d$, and with
$\ell\in\litW cW$ this gives $\abs{S_c}\le d-2$. Also $S_c\cap T_c=\emptyset$, and for $c\neq c'$ in
$J$ an element $\tau\in T_c\cap\litW{c'}W$ differs from $\ell$, because $\ell\in\litW cW$ is not in
$T_c$, so $\tau\in T_c\cap S_{c'}$. \Cref{lem:bunch} gives the bound.
\end{proof}

\begin{lemma}[outer pin count]\label{lem:pin-count}
Under the hypotheses of \cref{lem:critical-barriers}, $\abs{\vars(K)\setminus W}\le\theta_d(k,\abs V)$.
\end{lemma}
\begin{proof}
Let $G=(2(k+R_d(\abs V))+1)^{d\monus2}$. We first show $\abs{\mathrm{Mix}(K)}\le1+2kG$, which is clear if
$\abs K\le1$. If $\abs K\ge2$, by \cref{lem:touches} each $c\in \mathrm{Mix}(K)$ has a literal in
$\litW cW\cap((X\cup V)\times\Bo)$. This set of literals has at most $2k$ elements, and by
\cref{lem:group} each of them lies in $\litW cW$ for at most $G$ mixed clauses $c$. Only mixed clauses
have variables outside $W$, at most $d$ each, so $\abs{\vars(K)\setminus W}\le d\abs{\mathrm{Mix}(K)}\le
\theta_d(k,\abs V)$.
\end{proof}

\begin{proposition}[outer certificates]\label{prop:outer-pins}
Let $F$ have width at most $d$, $\abs{X\cup V}\le k$ and $\alpha\in\Fails(\Cl(F))$. Then there is
$I\subseteq\vars(F)\setminus W$ with $\abs I\le\theta_d(k,\abs V)$ and
$\Cube(\alpha,I)\subseteq\Fails(\Cl(F))$.
\end{proposition}
\begin{proof}
Choose $K\subseteq\Cl(F)$ of minimum cardinality with $\alpha\in\Fails(K)$. Then $K$ is critical for
$\alpha$, for if some $c\in K$ had $\ov\alpha X\xi\in\Fal_{(U,V)}(K\setminus\{c\})$ for all $\xi$, then
$\alpha\in\Fails(K\setminus\{c\})$. Let $I=\vars(K)\setminus W$, so $\abs I\le\theta_d(k,\abs V)$ by
\cref{lem:pin-count}. For $\beta\in\Cube(\alpha,I)$ and every $\xi$, the assignments $\ov\alpha X\xi$
and $\ov\beta X\xi$ agree on $\vars(K)\setminus(U\cup V)$, so $\ov\beta X\xi\in\Fal_{(U,V)}(K)$ by
\cref{lem:outside} and $\ov\beta X\xi\in\Fal_{(U,V)}(\Cl(F))$ by \cref{cor:lift}.
\end{proof}

For $d\ge2$ let $e_d=1+(d-1)(d-2)$ and $C_d=\bigl(1+2(2d+3)^{d-2}\bigr)\,d$.

\begin{lemma}[order estimate]\label{lem:outer-order}
If $d\ge2$ and $b\le k$, then $\theta_d(k,b)\le C_d\,(k+1)^{e_d}$.
\end{lemma}
\begin{proof}
Let $\Lambda=(k+1)^{d-1}\ge k+1$. By \cref{cor:radius-order}, $R_d(b)\le d(b+1)^{d-1}\le d\Lambda$, and
as $2k+1<3\Lambda$ we get $2(k+R_d(b))+1\le(2d+3)\Lambda$. Using $1\le\Lambda^{d-2}(k+1)$ and $k\le k+1$,
\[
\theta_d(k,b)\le\bigl(\Lambda^{d-2}(k+1)+2(k+1)(2d+3)^{d-2}\Lambda^{d-2}\bigr)d
=C_d\,(k+1)\Lambda^{d-2}=C_d\,(k+1)^{e_d}. \qedhere
\]
\end{proof}

\begin{proposition}[certificates without block order]\label{prop:outer-cert}
Let $d\ge2$, let $F$ be a CNF formula of width at most $d$, let $X,U,V\subseteq\N$ be finite with
$\abs{X\cup V}\le k$, and let $\alpha\in\Fails_{X,U,V}(\Cl(F))$. Then there is
$I\subseteq\vars(F)\setminus(X\cup U\cup V)$ with $\abs{I}\le C_d\,(k+1)^{e_d}$ and
$\Cube(\alpha,I)\subseteq\Fails_{X,U,V}(\Cl(F))$.
\end{proposition}
\begin{proof}
Combine \cref{prop:outer-pins} with \cref{lem:outer-order} for $b=\abs V\le k$.
\end{proof}

\begin{lemma}[ceiling]\label{lem:ceiling}
For all $d\ge3$ and $k\in\N$, $\Budget_d\bigl(k,C_d(k+1)^{e_d}\bigr)$ holds.
\end{lemma}
\begin{proof}
Let $F,Y,X,U,V,\alpha$ be as in \cref{def:budget}. As $\abs{X\cup V}\le\abs X+\abs V\le k$,
\cref{prop:outer-cert} gives $I\subseteq\vars(F)\setminus(X\cup U\cup V)$ with the required
properties, and $I\subseteq Y$ because $\vars(F)\subseteq Y\cup X\cup U\cup V$.
\end{proof}

\subsection{Ladders}

Ladders are the OR chains of Calabro, Impagliazzo and Paturi \cite[Lemma~3]{calabro2013exact}. The
pointer gadget extends the block addressing of \cite{calabro2013exact} and
\cite[Theorem~2]{grigorjew2026dqbf} by a universal table move. Universal address variables with an
existential escape for incorrect universal settings already occur in the recursive reduction behind
Theorem~1 of Grigorjew and Lampis \cite[pp.~18:5--18:7]{grigorjew2026dqbf}, which uses a number of
alternations that grows with the input. The gadget below realises the escape with four blocks.

For $m\in\N$ let $\mathcal T_m=\{p_0,\dots,p_{m-1}\}\sqcup\{c_0,\dots,c_m\}$, the \emph{track}, whose
elements are \emph{items} and \emph{rungs}. For $z\colon\mathcal T_m\to\Bo$ let $\lad(z)$ mean that
$z(c_m)=0$ and, for all $a<m$, $z(c_a)=0$ or $z(p_a)=1$ or $z(c_{a+1})=1$. Let $\sel(z)$ mean
$z(c_0)=1$ and $\lad(z)$. For $g<m$ the \emph{pointer} $\pi_g\colon\mathcal T_m\to\Bo$ is given by
$\pi_g(p_a)=[a=g]$ and $\pi_g(c_a)=[a\le g]$.

\begin{lemma}[ladders and pointers]\label{lem:ladder}
\leavevmode
\begin{enumerate}
\item If $\sel(z)$, then $z(p_a)=1$ for some $a<m$.
\item For $g<m$, $\sel(\pi_g)$ holds.
\end{enumerate}
\end{lemma}
\begin{proof}
(1) If no item is true, induction gives $z(c_a)=1$ for all $a\le m$, contradicting $z(c_m)=0$.
(2) $\pi_g(c_0)=1$ and $\pi_g(c_m)=0$ since $g<m$. Let $a<m$. If $a>g$ then $\pi_g(c_a)=0$, if $a=g$
then $\pi_g(p_a)=1$, and if $a<g$ then $\pi_g(c_{a+1})=1$.
\end{proof}

The all-zero map satisfies $\lad$, since it satisfies $z(c_m)=0$ and the first disjunct of every
condition for $a<m$.

\subsection{The pointer gadget}\label{sec:gadget}

Fix $h\ge1$ and $m,n\in\N$, and let $e=(h+1)h+1$, so that $e=e_{h+2}$. Put
\[
\Cell=[m]^{[h+1]},\qquad \Keys=[m]\times\Cell^{[h]},\qquad \abs{\Keys}=m\cdot m^{(h+1)h}=m^{e}.
\]
A key $(g,\zeta)$ consists of a \emph{group} $g\in[m]$ and a \emph{pick} $\zeta$, which selects for
each \emph{table} $t\in[h]$ a cell $\zeta(t)\in\Cell$. The set of \emph{digits} is
$\Delta=\{\star\}\sqcup([h]\times[h+1])$, and we write $\slot(t,j)$ for the digit $(t,j)$. The
variables of the gadget form four disjoint sets:
\begin{itemize}
\item inputs $\Inp=\{y_i:i\in[n]\}$;
\item choice variables $\Ch=\{x_{\delta,\tau}:\delta\in\Delta,\ \tau\in\mathcal T_m\}$, with
$\abs{\Ch}=(1+h(h+1))(2m+1)$;
\item table variables $\Tb=\{u_{t,z}:t\in[h],\ z\in\Cell\}$, with $\abs{\Tb}=h\,m^{h+1}$;
\item proof variables $\Pf=\{\dis_g:g\in[m]\}\cup\{\esc\}\cup\{\usev_t,\ \axv_{t,j},\ \dig_{t,j,\tau}:
t\in[h],\,j\in[h+1],\,\tau\in\mathcal T_m\}$, with $\abs{\Pf}=(m+1)+h\bigl(1+(h+1)(2m+2)\bigr)$.
\end{itemize}
A \emph{payload} is a map $\omega\colon\Keys\times[3]\to[n]\times\Bo$. It describes the 3-DNF
$\DNF_\omega(y)$, which holds if some key $\lambda$ has $y(\omega(\lambda,\ell)_1)=\omega(\lambda,\ell)_2$
for all $\ell\in[3]$. For $(i,b)\in[n]\times\Bo$ let $\mathbf y_{(i,b)}$ be the literal $y_i$ if $b=1$
and $\neg y_i$ if $b=0$.

\begin{definition}[pointer gadget]\label{def:gadget}
The CNF formula $G_\omega$ over $\Inp\cup\Ch\cup\Tb\cup\Pf$ consists of the following clauses, in this
order.
\begin{enumerate}[leftmargin=3em]
\item[(S)] For each $\delta\in\Delta$: $(x_{\delta,c_0})$, $(\neg x_{\delta,c_m})$, and for $a<m$
the clause $(\neg x_{\delta,c_a}\vee x_{\delta,p_a}\vee x_{\delta,c_{a+1}})$.
\item[(G)] $(\neg\esc\vee\usev_0\vee\dots\vee\usev_{h-1})$, and for each $t\in[h]$ the following.
 \begin{enumerate}[leftmargin=3em]
 \item[(T1)] $(\neg\usev_t\vee\axv_{t,0}\vee\dots\vee\axv_{t,h})$.
 \item[(W)] For each $j\in[h+1]$: $(\neg\usev_t\vee\dig_{t,j,c_0})$, $(\neg\dig_{t,j,c_m})$, for
 $a<m$ the clause $(\neg\dig_{t,j,c_a}\vee\dig_{t,j,p_a}\vee\dig_{t,j,c_{a+1}})$, and for $a<m$ the
 clause $(\neg\axv_{t,j}\vee\neg\dig_{t,j,p_a}\vee\neg x_{\slot(t,j),p_a})$.
 \item[(T2)] For each $z\in\Cell$:
 $(u_{t,z}\vee\neg\dig_{t,0,p_{z(0)}}\vee\dots\vee\neg\dig_{t,h,p_{z(h)}})$.
 \end{enumerate}
\item[(R)] For each $g\in[m]$: $(\neg x_{\star,p_g}\vee\neg\dis_g\vee\esc)$.
\item[(D)] For each key $\lambda=(g,\zeta)$ and $\ell\in[3]$:
$(\mathbf y_{\omega(\lambda,\ell)}\vee\dis_g\vee\neg u_{0,\zeta(0)}\vee\dots\vee\neg u_{h-1,\zeta(h-1)})$.
\end{enumerate}
\end{definition}

Write an assignment of the gadget variables as $(y,x,u,v)$ with $y\colon\Inp\to\Bo$ and so on, and
write $x_\delta$ for the map $\tau\mapsto x_{\delta,\tau}$ on $\mathcal T_m$ and $v_{t,j}$ for
$\tau\mapsto\dig_{t,j,\tau}$. Reading off the clauses, $(y,x,u,v)\models G_\omega$ holds if and only if
\begin{enumerate}[leftmargin=3em]
\item[(S)] $\sel(x_\delta)$ for every $\delta\in\Delta$;
\item[(E0)] $\esc=0$ or $\usev_t=1$ for some $t$;
\item[(E1)] for each $t$, $\usev_t=0$ or $\axv_{t,j}=1$ for some $j$;
\item[(E2)] for each $t,j$, $\usev_t=0$ or $\dig_{t,j,c_0}=1$, and $\lad(v_{t,j})$;
\item[(E3)] for each $t,j$ and $a<m$, $\axv_{t,j}=0$ or $\dig_{t,j,p_a}=0$ or $x_{\slot(t,j),p_a}=0$;
\item[(E4)] for each $t$ and $z\in\Cell$, $u_{t,z}=1$ or $\dig_{t,j,p_{z(j)}}=0$ for some $j$;
\item[(R)] for each $g$, $x_{\star,p_g}=0$ or $\dis_g=0$ or $\esc=1$;
\item[(D)] for each $\lambda=(g,\zeta)$ and $\ell$, $y$ satisfies $\mathbf y_{\omega(\lambda,\ell)}$, or
$\dis_g=1$, or $u_{t,\zeta(t)}=0$ for some $t$.
\end{enumerate}

In the intended play the existential player names a key $(g,\zeta)$ in pointer code, and the
universal player marks cells of the tables. If some marked cell differs from the named cell
$\zeta(t)$ in a coordinate $j$, the second existential move escapes by exhibiting this cell and
coordinate. Otherwise, if every named cell $\zeta(t)$ is marked, it disables all groups other than
$g$, and the clauses (D) force the term of the key $(g,\zeta)$ to be true. If some named cell is
unmarked, the clauses (D) can all be satisfied without any condition on the input, so the universal
player marks the named cells.

\begin{lemma}[pointer game]\label{lem:pointer-game}
For every payload $\omega$ and every $y\colon\Inp\to\Bo$,
\[
\exists x\ \forall u\ \exists v\colon\ (y,x,u,v)\models G_\omega \iff \DNF_\omega(y).
\]
\end{lemma}
\begin{proof}
($\Leftarrow$) Let $\lambda^*=(g^*,\zeta^*)$ be a key with $y\models\mathbf y_{\omega(\lambda^*,\ell)}$ for
all $\ell$. Put $x_\star=\pi_{g^*}$ and $x_{\slot(t,j)}=\pi_{\zeta^*(t)(j)}$. Then (S) holds by
\cref{lem:ladder}(2). Let $u$ be arbitrary.

\emph{Case 1: there are $t^*\in[h]$, $z^*\in\Cell$ and $j^*\in[h+1]$ with $u_{t^*,z^*}=1$ and
$z^*(j^*)\ne\zeta^*(t^*)(j^*)$.} Let $v$ set $\dis_g=1$ for all $g$, $\esc=1$, $\usev_{t^*}=1$,
$\axv_{t^*,j}=[j=j^*]$, $v_{t^*,j}=\pi_{z^*(j)}$ for every $j$, and every variable
$\usev_t,\axv_{t,j},\dig_{t,j,\tau}$ with $t\ne t^*$ to $0$. Then (E0) holds via $\usev_{t^*}$. For
$t=t^*$, (E1) holds via $\axv_{t^*,j^*}$, and (E2) holds since $\pi_{z^*(j)}(c_0)=1$ and pointers satisfy
$\lad$. For (E3), if $j\ne j^*$ then $\axv_{t^*,j}=0$. If $j=j^*$ and $a\ne z^*(j^*)$ then
$\dig_{t^*,j^*,p_a}=0$, and if $a=z^*(j^*)$ then $x_{\slot(t^*,j^*),p_a}=\pi_{\zeta^*(t^*)(j^*)}(p_a)=0$.
For (E4), $u_{t^*,z^*}=1$, and for $z\ne z^*$ there is $j$ with $z(j)\ne z^*(j)$, whence
$\dig_{t^*,j,p_{z(j)}}=0$. For $t\ne t^*$, (E1) to (E4) hold because $\usev_t$, $\axv_{t,j}$ and all
$\dig_{t,j,\tau}$ are $0$ and the zero map satisfies $\lad$. (R) holds as $\esc=1$, and (D) as all
$\dis_g=1$.

\emph{Case 2: otherwise}, so $u_{t,z}=1$ implies $z=\zeta^*(t)$. Let $v$ set $\dis_g=[g\ne g^*]$ and
every other proof variable to $0$. Then (E0) to (E4) hold as in Case~1 for $t\neq t^*$. For (R), if
$g=g^*$ then $\dis_{g}=0$, and if $g\ne g^*$ then $x_{\star,p_g}=\pi_{g^*}(p_g)=0$. For (D), let
$\lambda=(g,\zeta)$. If $g\ne g^*$ then $\dis_g=1$. If $g=g^*$ and $u_{t,\zeta(t)}=1$ for all $t$, then
$\zeta=\zeta^*$, so $\lambda=\lambda^*$ and $y$ satisfies $\mathbf y_{\omega(\lambda^*,\ell)}$.

($\Rightarrow$) Let $x$ be such that for every $u$ some $v$ gives $(y,x,u,v)\models G_\omega$.
Taking $u\equiv0$ shows (S), which concerns $x$ only. By \cref{lem:ladder}(1) there are $g^*\in[m]$
with $x_{\star,p_{g^*}}=1$ and, for all $t,j$, values $\zeta^*(t)(j)\in[m]$ with
$x_{\slot(t,j),p_{\zeta^*(t)(j)}}=1$. Let $u^*_{t,z}=[z=\zeta^*(t)]$ and choose $v$ with
$(y,x,u^*,v)\models G_\omega$. Suppose $\esc=1$. Then (E0) gives $t$ with $\usev_t=1$ and (E1) gives
$j_0$ with $\axv_{t,j_0}=1$. For every $j$, (E2) gives $\sel(v_{t,j})$, so \cref{lem:ladder}(1) gives
$z(j)\in[m]$ with $\dig_{t,j,p_{z(j)}}=1$. By (E4) for this $z\in\Cell$, $u^*_{t,z}=1$, that is,
$z=\zeta^*(t)$. Now (E3) for $(t,j_0,a=z(j_0))$ gives $x_{\slot(t,j_0),p_{\zeta^*(t)(j_0)}}=0$, a
contradiction. So $\esc=0$, and (R) at $g^*$ gives $\dis_{g^*}=0$. Finally (D) at
$\lambda^*=(g^*,\zeta^*)$, where $u^*_{t,\zeta^*(t)}=1$ for all $t$, shows that $y$ satisfies
$\mathbf y_{\omega(\lambda^*,\ell)}$ for all $\ell$, so $\DNF_\omega(y)$.
\end{proof}

For $h\in\N$ let $\psi(h)=7h^2+8h+5$.

\begin{lemma}[gadget counts]\label{lem:gadget-count}
Let $\cost(h,m)=\abs{\Ch}+\abs{\Pf}$, $\nv(h,m,n)=\abs{\Inp}+\abs{\Ch}+\abs{\Tb}+\abs{\Pf}$ and
$\price(h,m)=(3h^2+3h+2)\,m+(4h^2+5h+3)+h\,m^{h+1}+3\,m^{e}$. Then $G_\omega$ has width at most
$h+2$ and at most $\price(h,m)$ clauses, and
\[
\cost(h,m)=(4h^2+4h+3)\,m+3h^2+4h+2,\qquad \nv(h,m,n)=n+\cost(h,m)+h\,m^{h+1}.
\]
If $m\ge1$, then $\cost(h,m)\le\psi(h)\,m$ and $\price(h,m)\le(\psi(h)+h+3)\,m^{e}$.
\end{lemma}
\begin{proof}
Clauses of (S) and (W) have at most $3\le h+2$ literals, the first clause of (G) has $h+1$, and
clauses of (T1), (T2), (R), (D) have $h+2$, $h+2$, $3$ and $h+2$. Next,
$\cost=(h^2+h+1)(2m+1)+(m+1)+h+h(h+1)(2m+2)$, with coefficient of $m$ equal to
$2(h^2+h+1)+1+2h(h+1)=4h^2+4h+3$ and constant term $3h^2+4h+2$. The number of clauses is
$\abs\Delta(m+2)$ for (S), $1+h\bigl(1+(h+1)(2m+2)+m^{h+1}\bigr)$ for (G), $m$ for (R) and $3m^e$ for (D). Since
$\abs\Delta=h^2+h+1$, the coefficient of $m$ is $3h^2+3h+2$ and the constant is $4h^2+5h+3$. For
$m\ge1$, the bound on $\cost$ is immediate, and the bound on $\price$ follows from $m\le m^e$,
$1\le m^e$ and $m^{h+1}\le m^e$.
\end{proof}

\paragraph{Numbering.}
Fix a bijection $\nu$ from $\Inp\sqcup\Ch\sqcup\Tb\sqcup\Pf$ onto $[\nv(h,m,n)]$ in which the inputs
receive $[n]$ with $\nu(y_i)=i$ and the choice, table and proof variables receive consecutive
intervals. Any numbering of this shape that is computable in time polynomial in $n+m^{e}$ will do,
for instance the lexicographic order of the index tuples within each kind, and the formalisation
fixes one (\texttt{Wide.Wire}). Let $f_\omega$ be the CNF formula obtained
from $G_\omega$ by renaming each variable $w$ to $\nu(w)$, keeping signs and order, and let
$Y=\nu(\Inp)$, $X=\nu(\Ch)$, $U=\nu(\Tb)$ and $V=\nu(\Pf)$.

\begin{lemma}[indexing the gadget]\label{lem:bridge}
The sets $Y,X,U,V$ are in block order and partition $[\nv(h,m,n)]$, $\abs Y=n$ and
$\abs X+\abs V=\cost(h,m)$, and $f_\omega$ has width at most $h+2$ and indices below $\nv(h,m,n)$. For
every assignment $\alpha$,
\[
\alpha\notin\Fails_{X,U,V}(\Cl(f_\omega))\iff\DNF_\omega\bigl(i\mapsto\alpha(i)\bigr),
\]
and $\ov\alpha Y\eta\notin\Fails_{X,U,V}(\Cl(f_\omega))$ for every assignment $\eta$ if and only if
$\DNF_\omega(y)$ for every $y\colon[n]\to\Bo$.
\end{lemma}
\begin{proof}
The first assertions hold because $\nu$ is a bijection and renaming preserves clause lengths. For
assignments $\beta_1,\dots,\beta_4$, the assignment $\ov{\ov{\ov{\beta_1}X{\beta_2}}U{\beta_3}}V{\beta_4}$
takes at $\nu(w)$ the value $\beta_1(\nu(w))$ for $w\in\Inp$ and $\beta_2(\nu(w))$, $\beta_3(\nu(w))$,
$\beta_4(\nu(w))$ for $w$ in $\Ch,\Tb,\Pf$ respectively. Hence it satisfies $f_\omega$ if and only if
the restrictions of $\beta_1\circ\nu,\dots,\beta_4\circ\nu$ to the four sets satisfy $G_\omega$. As
$\nu$ is injective, every map on one of the four sets has the form $\beta\circ\nu$ for some
assignment $\beta$. So quantifying over assignments on $X$, $U$, $V$ is the same as quantifying over
maps on $\Ch$, $\Tb$, $\Pf$, and the first equivalence follows from \cref{lem:pointer-game}, because
$\alpha\notin\Fails_{X,U,V}(\Cl(f_\omega))$ says that some $\xi$ has a reply $\gamma$ to every $\beta$
with $\ov{\ov{\ov\alpha X\xi}U\beta}V\gamma\models f_\omega$. The second equivalence follows from the
first, as every $y\colon[n]\to\Bo$ is the restriction of some $\eta$ to $[n]=Y$.
\end{proof}

\begin{proof}[Proof of \cref{thm:or}(2)]
Let $h\ge1$ and $m\in\N$, let $n=m^e$, fix a bijection $\mathrm{ix}\colon\Keys\to[m^e]$ and let
$\omega_\vee(\lambda,\ell)=(\mathrm{ix}(\lambda),1)$ for all $\ell$. Take $F=f_{\omega_\vee}$ and $Y,X,U,V$ as
above. By \cref{lem:bridge,lem:gadget-count}, $F$ has width at most $h+2$, the sets are in block
order, $\vars(F)\subseteq Y\cup X\cup U\cup V$, $\abs Y=m^{1+h(h+1)}$ and
$\abs X+\abs V=(4h^2+4h+3)m+3h^2+4h+2$. Finally $\DNF_{\omega_\vee}(i\mapsto\alpha(i))$ holds if and
only if $\alpha(i)=1$ for some $i\in[n]=Y$, and \cref{lem:bridge} gives the claim.
\end{proof}

\begin{lemma}[floor]\label{lem:floor}
Let $h\ge1$, $m\ge1$ and $k\ge\psi(h)\,m$, and suppose $\Budget_{h+2}(k,s)$. Then $m^{(h+1)h+1}\le s$.
\end{lemma}
\begin{proof}
Let $F,Y,X,U,V$ be the instance from the proof of \cref{thm:or}(2). It has width at most $h+2$, is in
block order, $\vars(F)\subseteq Y\cup X\cup U\cup V$, and $\abs X+\abs V=\cost(h,m)\le\psi(h)m\le k$
by \cref{lem:gadget-count}. The zero assignment lies in $\Fails_{X,U,V}(\Cl(F))$, since no input is
true, so $\Budget_{h+2}(k,s)$ provides $I\subseteq Y$ with $\abs I\le s$ and
$\Cube(\mathbf 0,I)\subseteq\Fails_{X,U,V}(\Cl(F))$. If some $i\in Y$ were not in $I$, the indicator
$\chi_i$ of $\{i\}$ would lie in $\Cube(\mathbf 0,I)$ and have $\chi_i(i)=1$, contradicting
\cref{thm:or}(2). Hence $Y\subseteq I$ and $m^{e}=\abs Y\le s$.
\end{proof}

\begin{proof}[Proof of \cref{thm:fourblock}]
Part (1) is \cref{lem:ceiling}. For (2) we show that $\Budget_d(k,s)$ implies $k^{e_d}\le A_d\,s$. Let
$h=d-2\ge1$, so that $h+2=d$ and $(h+1)h+1=e_d$, and let $m=\lfloor k/\psi(h)\rfloor$, which is at
least $1$ because $k\ge\psi(h)$. Then $\psi(h)m\le k$, so \cref{lem:floor} gives $m^{e_d}\le s$.
Moreover $k<(m+1)\psi(h)\le2m\psi(h)$, hence $k^{e_d}\le(2\psi(h))^{e_d}m^{e_d}\le A_d\,s$.
\end{proof}

\Cref{lem:ceiling} shows that part (1) of \cref{thm:fourblock} holds for every $k$. The hypothesis
$k\ge\psi(d-2)$ is used only in part (2). The argument of \cref{lem:floor}, run with
\cref{prop:outer-cert} in place of a budget, bounds the inputs of an encoding with three blocks.

\begin{corollary}\label{cor:or-upper}
Let $d\ge2$, let $F$ be a CNF formula of width at most $d$ and let $Y,X,U,V\subseteq\N$ be finite with
$\abs{X\cup V}\le k$. If for every assignment $\alpha$, $\alpha\notin\Fails_{X,U,V}(\Cl(F))$ holds
exactly when $\alpha(i)=1$ for some $i\in Y$, then $\abs Y\le C_d(k+1)^{e_d}$.
\end{corollary}
\begin{proof}
The zero assignment lies in $\Fails_{X,U,V}(\Cl(F))$, and \cref{prop:outer-cert} gives $I$ with
$\abs I\le C_d(k+1)^{e_d}$ and $\Cube(\mathbf0,I)\subseteq\Fails_{X,U,V}(\Cl(F))$. As in the proof of
\cref{lem:floor}, the indicator of any $i\in Y\setminus I$ would lie in this subcube, so
$Y\subseteq I$.
\end{proof}

\subsection{Width three}\label{sec:width-three}

At width $3$ the statements above take the following explicit form, with a separate construction for
the lower bound. In block order $\abs{X\cup V}=\abs X+\abs V$, so $\Budget_3(k,s)$ says that $s$
positions suffice in every closed width-$3$ game $\forall Y\exists X\forall U\exists V$ with
$\abs{X\cup V}\le k$.

\begin{corollary}\label{cor:width-three-upper}
For every $k\in\N$, $\Budget_3\bigl(k,57(k+1)^3\bigr)$ holds.
\end{corollary}
\begin{proof}
This is \cref{lem:ceiling} at $d=3$, where $e_3=3$ and $C_3=57$.
\end{proof}

\begin{lemma}\label{lem:radius-three}
For every $k\in\N$, $R_3(k)=3+2k+\binom k2=\lfloor(k^2+3k+6)/2\rfloor$.
\end{lemma}
\begin{proof}
By definition, $R_3(k)=3+2k+k(k-1)/2$, and $k^2+3k+6=k(k-1)+2(2k+3)$.
\end{proof}

As $k(k-1)$ is even, so is $k^2+3k+6$, and the division in \cref{lem:radius-three} is exact.

\begin{definition}[the address formula]\label{def:address}
Fix $m\in\N$ and the track $\mathcal T_m$. The variable symbols are inputs $y_{g,i,j}$ for
$(g,i,j)\in[m]^3$, selectors $x_{l,\tau}$ for $l\in\{0,1,2\}$ and $\tau\in\mathcal T_m$, table
symbols $u_{i,j}$ for $(i,j)\in[m]^2$, and answer symbols $\mathit{mk}_g$ for $g\in[m]$, $r_{b,\tau}$
for $b\in\Bo$ and $\tau\in\mathcal T_m$, $\esc$ and $\axv$. Fix an injection $\nu_{\mathrm A}$ of
these symbols into $\N$ and let $Y,X,U,V$ be the images of the input, selector, table and answer
symbols. They are pairwise disjoint and $\abs Y=m^3$. There are $6m+3$ selector symbols and $5m+4$
answer symbols, so $\abs X+\abs V\le11m+7$. Any injection will do, and the formalisation fixes one
(\texttt{Address.tag}). We write a symbol $w$ also for the literal $(\nu_{\mathrm A}(w),1)$ and $\neg w$ for
$(\nu_{\mathrm A}(w),0)$. The \emph{address formula} $\mathrm{Adr}_m$ has the following clauses, in any order.
\begin{enumerate}[leftmargin=3em]
\item[(A1)] For $l\in\{0,1,2\}$: $(x_{l,c_0})$, $(\neg x_{l,c_m})$, and
$(\neg x_{l,c_a}\vee x_{l,p_a}\vee x_{l,c_{a+1}})$ for $a\in[m]$.
\item[(A2)] For $b\in\Bo$: $(\neg\esc\vee r_{b,c_0})$, $(\neg r_{b,c_m})$, and
$(\neg r_{b,c_a}\vee r_{b,p_a}\vee r_{b,c_{a+1}})$ for $a\in[m]$.
\item[(A3)] $(\neg r_{0,p_i}\vee\neg r_{1,p_j}\vee u_{i,j})$ for $i,j\in[m]$.
\item[(A4)] $(\neg r_{0,p_i}\vee\neg x_{1,p_i}\vee\axv)$ for $i\in[m]$.
\item[(A5)] $(\neg r_{1,p_j}\vee\neg x_{2,p_j}\vee\neg\axv)$ for $j\in[m]$.
\item[(A6)] $(\neg x_{0,p_g}\vee\esc\vee\neg\mathit{mk}_g)$ for $g\in[m]$.
\item[(A7)] $(y_{g,i,j}\vee\neg u_{i,j}\vee\mathit{mk}_g)$ for $g,i,j\in[m]$.
\end{enumerate}
\end{definition}

So $\mathrm{Adr}_m$ has width at most $3$ and $\vars(\mathrm{Adr}_m)\subseteq Y\cup X\cup U\cup V$.
We write maps on the symbols as $(y,x,u,v)$ by kind and $\Chk(y,x,u,v)$ for the statement that they
satisfy all clauses. The existential player names an address $(g,i,j)$ on three tracks and the
universal player writes a table $u$. The existential player then either points to a $1$ of $u$
outside the cell $(i,j)$, setting $\esc=1$ with the two answer tracks naming that cell and
$\axv$ recording which coordinate differs, or reads the input $y_{g,i,j}$ through (A7).

\begin{lemma}[the address game]\label{lem:address-game}
For every $y$, some $x$ has, for every $u$, some $v$ with $\Chk(y,x,u,v)$ if and only if
$y(g,i,j)=1$ for some $(g,i,j)$.
\end{lemma}
\begin{proof}
($\Leftarrow$) Let $y(g,i,j)=1$ and put $x_0=\pi_g$, $x_1=\pi_i$, $x_2=\pi_j$, writing $x_l$ for
$\tau\mapsto x_{l,\tau}$. Then (A1) holds by \cref{lem:ladder}(2). Let $u$ be given.

\emph{Case 1: $u(a,b)=1$ for some $(a,b)\neq(i,j)$.} Let $v$ set all $\mathit{mk}_{g'}$ to $1$,
$r_{0,\cdot}=\pi_a$, $r_{1,\cdot}=\pi_b$, $\esc=1$ and $\axv=[a=i]$. Then (A2) holds by
\cref{lem:ladder}(2). In (A3) at $(i',j')$, if $i'\neq a$ then $r_{0,p_{i'}}$ is false, if $i'=a$ and
$j'\neq b$ then $r_{1,p_{j'}}$ is false, and $u_{a,b}$ is true. In (A4) at $i'$, if $r_{0,p_{i'}}$
and $x_{1,p_{i'}}$ are true, then $i'=a=i$ and $\axv$ is true. In (A5) at $j'$, if
$r_{1,p_{j'}}$, $x_{2,p_{j'}}$ and $\axv$ were all true, then $j'=b=j$ and $a=i$, which is
excluded. (A6) and (A7) hold because $\esc$ and all $\mathit{mk}_{g'}$ are true.

\emph{Case 2: $u(a,b)=1$ implies $(a,b)=(i,j)$.} Let $v$ set $\mathit{mk}_{g'}=[g'\neq g]$ and all other
answer symbols to $0$. The clauses (A2) to (A5) contain a negated $r$ or $\neg\esc$, which is
true. For (A6) at $g'$, $x_{0,p_{g'}}=[g'=g]$ and $\mathit{mk}_{g'}=[g'\neq g]$. In (A7) at
$(g',a,b)$, if $g'\neq g$ then $\mathit{mk}_{g'}$ is true, if $u(a,b)=0$ then $\neg u_{a,b}$ is true,
and otherwise $(g',a,b)=(g,i,j)$ and $y(g,i,j)=1$.

($\Rightarrow$) Taking $u\equiv0$ shows (A1), and \cref{lem:ladder}(1) gives $g,i,j$ with
$x_{0,p_g}=x_{1,p_i}=x_{2,p_j}=1$. Let $u(a,b)=[(a,b)=(i,j)]$ and take $v$ with $\Chk(y,x,u,v)$.
Suppose $\esc=1$. By (A2) and \cref{lem:ladder}(1) there are $a,b$ with
$r_{0,p_a}=r_{1,p_b}=1$, and (A3) gives $u(a,b)=1$, so $(a,b)=(i,j)$. Then (A4) at $i$ gives
$\axv=1$ and (A5) at $j$ gives $\axv=0$, a contradiction. Hence $\esc=0$, (A6) at
$g$ gives $\mathit{mk}_g=0$, and (A7) at $(g,i,j)$ gives $y(g,i,j)=1$.
\end{proof}

\begin{lemma}[evaluation of the address formula]\label{lem:build}
There is a CNF formula $F$ of width at most $3$ with $\vars(F)\subseteq Y\cup X\cup U\cup V$ such that
for every assignment $\alpha$, $\alpha\in\Fails_{X,U,V}(\Cl(F))$ if and only if $\alpha(i)=0$ for all
$i\in Y$.
\end{lemma}
\begin{proof}
We show that $F=\mathrm{Adr}_m$ has this property. As in the proof of \cref{lem:bridge}, the sets
$Y,X,U,V$ are pairwise disjoint and $\nu_{\mathrm A}$ is
injective, so $\ov{\ov{\ov\alpha X\xi}U\beta}V\gamma\models\mathrm{Adr}_m$ holds if and only if
$\Chk(\alpha\circ\nu_{\mathrm A},\xi\circ\nu_{\mathrm A},\beta\circ\nu_{\mathrm A},\gamma\circ\nu_{\mathrm A})$, each map restricted to its kind of
symbols, and every map on one kind of symbols has the form $\beta\circ\nu_{\mathrm A}$. Hence
$\alpha\notin\Fails_{X,U,V}(\Cl(\mathrm{Adr}_m))$ if and only if the left-hand side of
\cref{lem:address-game} holds for $y=\alpha\circ\nu_{\mathrm A}$, and the claim follows from that lemma.
\end{proof}

\begin{lemma}\label{lem:necessary}
There is a CNF formula $F$ of width at most $3$ with $\vars(F)\subseteq Y\cup X\cup U\cup V$ such that
the all-zero assignment lies in $\Fails_{X,U,V}(\Cl(F))$ and every $I$ with
$\Cube(\mathbf0,I)\subseteq\Fails_{X,U,V}(\Cl(F))$ satisfies $\abs I\ge m^3$. Consequently, if
$11m+7\le k$ and $\Budget_3(k,s)$ holds, then $m^3\le s$.
\end{lemma}
\begin{proof}
Let $F$ be given by \cref{lem:build}. Then the all-zero assignment lies in $\Fails_{X,U,V}(\Cl(F))$.
If $i\in Y\setminus I$, the indicator $\chi_i$ lies in $\Cube(\mathbf0,I)$, hence vanishes on $Y$ by
\cref{lem:build}, which is false. So $Y\subseteq I$. The formula $F$ with $Y,X,U,V$ satisfies the
hypotheses of \cref{def:budget} with $\abs X+\abs V\le11m+7\le k$, so the budget provides such an
$I$ with $\abs I\le s$.
\end{proof}

\begin{proposition}\label{prop:width-three-lower}
For all $k,s\in\N$ with $k\ge36$ and $22^3 s<k^3$, $\Budget_3(k,s)$ fails.
\end{proposition}
\begin{proof}
Let $k\ge36$, suppose $\Budget_3(k,s)$, and let $m=\lfloor k/22\rfloor+1$. Write $k=22q+r$ with
$0\le r<22$, so $11m+7=11q+18$ and $q\ge1$. If $q=1$ then $r\ge14$ and $k-(11m+7)=11q+r-18\ge7$, and if
$q\ge2$ then $k-(11m+7)\ge4$. So $11m+7\le k$, and \cref{lem:necessary} gives $m^3\le s$. As $k<22m$,
$k^3<22^3m^3\le22^3s$.
\end{proof}

\begin{proposition}\label{prop:width-three-or}
\leavevmode
\begin{enumerate}[leftmargin=3em]
\item[(a)] For every $m\in\N$ there are a CNF formula $F$ of width at most $3$ and finite sets
$Y,X,U,V$ in block order with $\vars(F)\subseteq Y\cup X\cup U\cup V$, $\abs{Y}=m^3$ and
$\abs{X}+\abs{V}\le 11m+7$, such that for every assignment $\alpha$,
$\alpha\notin\Fails_{X,U,V}(\Cl(F))$ holds if and only if $\alpha(i)=1$ for some $i\in Y$.
\item[(b)] If $F$ has width at most $3$, $V,Y\subseteq\N$ are finite, $k=\abs V$, and every assignment
has a $V$-completion in $F$ exactly when it is $1$ somewhere on $Y$, then
$\abs{Y}\le\lfloor(k^2+3k+6)/2\rfloor$.
\end{enumerate}
\end{proposition}
\begin{proof}
(a) Take $F$ from \cref{lem:build}, with $\abs X+\abs V\le11m+7$ by \cref{def:address}. (b) Apply \cref{thm:or}(1) with $d=3$ and
\cref{lem:radius-three}.
\end{proof}

\begin{corollary}\label{cor:width-three-general}
\leavevmode
\begin{enumerate}[leftmargin=3em]
\item[(a)] For all $k,s\in\N$ with $k\ge20$ and $40^3s<k^3$, $\Budget_3(k,s)$ fails.
\item[(b)] For every $m\in\N$ there are a CNF formula $F$ of width at most $3$ and finite sets
$Y,X,U,V$ in block order with $\vars(F)\subseteq Y\cup X\cup U\cup V$, $\abs Y=m^3$ and
$\abs X+\abs V=11m+9$, such that for every assignment $\alpha$,
$\alpha\notin\Fails_{X,U,V}(\Cl(F))$ holds if and only if $\alpha(i)=1$ for some $i\in Y$.
\end{enumerate}
\end{corollary}
\begin{proof}
Part (a) is \cref{thm:fourblock}(2) at $d=3$, where $\psi(1)=20$ and $A_3=40^3$, and part (b) is
\cref{thm:or}(2) at $h=1$.
\end{proof}

\Cref{prop:width-three-lower} and \cref{prop:width-three-or}(a) rest on the address formula, which
is a different construction from the pointer gadget at $h=1$, with different constants.

\section{The algorithm}\label{sec:algorithm}

\subsection{Tagged instances, codes and machines}\label{sec:codes}

A \emph{tag} is one of $\mathtt Y,\mathtt X,\mathtt U,\mathtt V$, identified with the bit pairs
$00,01,10,11$. A \emph{tagged instance} is a pair $p=(\tau,F)$ of a list $\tau=(\tau_0,\dots,\tau_{N-1})$
of tags and a CNF formula $F$. Its blocks $Y_\tau=\{i<N:\tau_i=\mathtt Y\}$, $X_\tau$, $U_\tau$ and
$V_\tau$ partition $[N]$. The instance is \emph{legal for width $d$}, written $\Legal_d(p)$, if $F$
has width at most $d$ and indices below $N$. It is \emph{true}, written $\GT(p)$, if for every
$\eta$ there is $\xi$ such that for every $\beta$ there is $\gamma$ with
$\ov{\ov{\ov{\ov{\mathbf 0}{Y_\tau}{\eta}}{X_\tau}{\xi}}{U_\tau}{\beta}}{V_\tau}{\gamma}\models F$, where
$\mathbf0$ is the all-zero assignment and $\eta,\xi,\beta,\gamma$ range over assignments. Its number
of existential variables is $k(p)=\abs{X_\tau}+\abs{V_\tau}$, which counts tags whether or not the
corresponding variables occur in $F$. If $p$ is legal, $\GT(p)$ is the truth value of the closed QBF
$\forall Y_\tau\exists X_\tau\forall U_\tau\exists V_\tau\colon F$.

\paragraph{Codes.}
For a map $\mathrm{put}\colon A\to\Bo^*$ and a list $(a_1,\dots,a_r)$ over $A$ let
\[
\frm_{\mathrm{put}}(a_1,\dots,a_r)=1\,\mathrm{put}(a_1)\,1\,\mathrm{put}(a_2)\cdots1\,\mathrm{put}(a_r)\,0 .
\]
For $n\in\N$ let $\bin(n)$ be the binary expansion of $n$ with the least significant bit first and no
trailing zeros, so $\bin(0)$ is empty, and let $\blen(n)=\abs{\bin(n)}$. Then $\blen(0)=0$ and
$2^{\blen(n)-1}\le n<2^{\blen(n)}$ for $n\ge1$. Define
\begin{align*}
\enc n&=\frm_{b\mapsto b}(\bin n), & \enc{(i,b)}&=\enc i\,b,
& \enc C&=\frm_{\enc\cdot}(C), & \enc F&=\frm_{\enc\cdot}(F),\\
\enc\tau&=\frm_{t\mapsto t}(\tau), & \enc p&=\enc\tau\,\enc F,
\end{align*}
for a number $n$, a literal $(i,b)$, a clause $C$, a CNF formula $F$, a list of tags $\tau$, in which
each tag takes two bits, and an instance $p=(\tau,F)$. Thus $\abs{\enc n}=2\blen(n)+1$ and
$\abs{\enc\tau}=3N+1$. Let $L_d=\{\enc p:\Legal_d(p)\text{ and }\GT(p)\}$. For $w\in\Bo^*$ let
$\kappa(w)=k(p)$ if $w=\enc p$, which determines $p$ by \cref{lem:codes}, and $\kappa(w)=0$ if $w$ is
the code of no instance.

\begin{definition}[round instances]\label{def:round-instance}
A \emph{round instance} is a pair $p=(\tau,F)$ of a list $\tau=(\tau_0,\dots,\tau_{N-1})$ of natural
numbers and a CNF formula $F$, with code $\enc p=\frm_{\enc\cdot}(\tau)\,\enc F$. For $t\in\N$ its
prefix is $(U_1,E_1)\cdots(U_t,E_t)$ with $U_{j+1}=\{i<N:\tau_i=2j\}$ and
$E_{j+1}=\{i<N:\tau_i=2j+1\}$; blocks may be empty. It is \emph{legal for $d$ and $t$} if every tag is
below $2t$, $F$ has width at most $d$, and every variable of $F$ is below $N$. It is \emph{true for
$t$} if $\mathbf 0\notin\Fal_{(U_1,E_1)\cdots(U_t,E_t)}(\Cl(F))$. For $w\in\Bo^*$ let
$\kappa_\circ(w)$ be the number of odd entries of $\tau$ if $w$ is the code of a round instance
$(\tau,F)$, and $0$ otherwise.
\end{definition}

\paragraph{3-CNF sources.}
A \emph{3-CNF source} with $n$ variables and $M$ clauses is a map $\Phi\colon[M]\times[3]\to[n]\times\Bo$,
and clause $i$ consists of the literals $\Phi(i,0),\Phi(i,1),\Phi(i,2)$, repetitions allowed. It is
\emph{satisfiable}, $\Sat(\Phi)$, if some $y\colon[n]\to\Bo$ satisfies every clause. Its CNF formula
is the list $\mathrm{src}(\Phi)$ of its $M$ clauses in order, and its \emph{word} is
$\enc\Phi=\frm_{b\mapsto b}(0^n)\,\enc{\mathrm{src}(\Phi)}=(10)^n0\,\enc{\mathrm{src}(\Phi)}$, so $n$ is
written in unary and indices in binary.

\begin{lemma}[codes are uniquely decodable]\label{lem:codes}
Every code above is prefix-free: if $\enc x\,w=\enc{x'}\,w'$ for objects $x,x'$ of the same kind,
then $x=x'$ and $w=w'$. In particular $p\mapsto\enc p$ is injective. An algorithm decides in time
polynomial in $\abs w$ whether $w=\enc p$ for some instance $p$ and, if so, outputs $p$.
\end{lemma}
\begin{proof}
By induction on the kind of object. A framed list is read item by item: a leading $0$ ends the list,
and a leading $1$ is followed by the code of an item, which by induction is determined together with
the rest of the word. For $\enc n$ the items are bits, and a word of bits has the form $\bin n$ if
and only if it is empty or ends with $1$. Pairs are decoded component by component. The procedure is
a single left-to-right pass, and $w$ is a code if and only if the pass succeeds and consumes all of
$w$.
\end{proof}

Words of 3-CNF sources are recognised in the same way. This is used only in the multi-tape analysis
of \cref{lem:red-time}, which is not formalised. A word $w$ equals $\enc\Phi$ for some 3-CNF source
$\Phi$ if and only if it splits as $\frm_{b\mapsto b}(u)\,\enc G$ for a bit word $u$ and a CNF formula
$G$ such that $u$ consists of zero bits only, every clause of $G$ has exactly three literals, and
every literal index in $G$ is below $\abs u$. Framing alone does not ensure the last three
properties, so the decoder tests them explicitly. Then $n=\abs u$, $M$ is the number of clauses of
$G$ and $\Phi$ is determined by $G$, and all tests take time polynomial in $\abs w$.

\paragraph{Machines.}
We use deterministic single-tape Turing machines in the form of the type \texttt{TM0} of Mathlib
\cite{mathlib2020lean}. Such a machine $\mathsf m$ consists of a finite tape alphabet $\Gamma$ with a
blank, a finite set of states with an initial state, a partial transition function that in each step
either moves the head or writes a symbol, an injective \emph{input map} $\iota\colon\Bo\to\Gamma$ whose
values are not blank, and an \emph{answer map} from states to $\Bo$. On input $w\in\Bo^*$ the machine
starts in the initial state with $\iota(w)$ on the tape, the head on its first symbol and all other
cells blank. A configuration \emph{halts} if the transition function is undefined on its state and
scanned symbol. We write $\Halts(\mathsf m,w,b,T)$ if, started on $w$, the machine reaches after at
most $T$ steps a halting configuration whose state has answer $b$, and $\Outputs(\mathsf m,x,y,T)$
if, started on $x$, it reaches after at most $T$ steps a halting configuration whose tape is the
initial tape for $y$, that is, $\iota(y)$ with the head on its first symbol and every other cell
blank.

\subsection{Universal sets}\label{sec:universal}

\begin{definition}[universal sets]\label{def:universal}
A finite set $\mathcal S$ of assignments is \emph{$(N,R)$-universal} if for every $I\subseteq[N]$ with
$\abs I\le R$ and every assignment $\alpha$ some $\beta\in\mathcal S$ agrees with $\alpha$ on $I$.
\end{definition}

In this subsection $\mathbb F$ is a finite field of characteristic $2$, regarded as a vector space over
$\Ftwo$, linear means $\Ftwo$-linear, and $\mathbb F^*$ is the set of linear maps $\mathbb F\to\Ftwo$.

\begin{lemma}[a good evaluation point]\label{lem:good}
Let $N,R\in\N$, $I\subseteq[N]$ with $\abs I\le R$, and suppose $2^RN<\abs{\mathbb F}$. Then there is
$a\in\mathbb F$ with $\sum_{i\in S}a^i\neq0$ for every nonempty $S\subseteq I$.
\end{lemma}
\begin{proof}
For nonempty $S\subseteq I$ the polynomial $\sum_{i\in S}X^i$ is nonzero of degree at most $N-1$, so
it has fewer than $N$ roots. The at most $2^{\abs I}-1$ such polynomials have at most
$2^RN<\abs{\mathbb F}$ roots altogether, and any other $a$ works.
\end{proof}

\begin{lemma}\label{lem:independent}
If $a\in\mathbb F$ satisfies $\sum_{i\in S}a^i\neq0$ for every nonempty $S\subseteq I$, then
$(a^i)_{i\in I}$ is linearly independent.
\end{lemma}
\begin{proof}
A relation $\sum_{i\in I}g_ia^i=0$ with $g_i\in\Ftwo$ gives $\sum_{i\in S}a^i=0$ for
$S=\{i:g_i=1\}$, so $S=\emptyset$.
\end{proof}

\begin{lemma}[interpolation]\label{lem:interpolate}
If $(v_i)_{i\in I}$ is linearly independent in $\mathbb F$ and $b\in\Ftwo^I$, there is
$\mu\in\mathbb F^*$ with $\mu(v_i)=b_i$ for all $i\in I$.
\end{lemma}
\begin{proof}
Extend $(v_i)_{i\in I}$ to a basis and define $\mu$ by its values $b_i$ on the $v_i$ and $0$ on the
added basis vectors.
\end{proof}

\begin{lemma}[every functional is a scaled one]\label{lem:scaled}
Let $\varphi\in\mathbb F^*$ be nonzero. Every $\mu\in\mathbb F^*$ has the form $\mu(x)=\varphi(bx)$ for
some $b\in\mathbb F$.
\end{lemma}
\begin{proof}
The map $\Pi\colon\mathbb F\to\mathbb F^*$, $\Pi(b)=(x\mapsto\varphi(bx))$, is injective: if
$\Pi(b)=\Pi(c)$ with $b\neq c$, then $\varphi(x)=\varphi(b w)-\varphi(c w)=0$ for $w=(b-c)^{-1}x$
and every $x$, so $\varphi=0$. As $\mathbb F$ and $\mathbb F^*$ have the same finite dimension, $\Pi$
is a bijection.
\end{proof}

\begin{lemma}[a universal family of words]\label{lem:family}
If $2^RN<\abs{\mathbb F}$, there is a set $\mathcal W\subseteq\Ftwo^{N}$ with
$\abs{\mathcal W}\le\abs{\mathbb F}^2$ such that for every $I\subseteq[N]$ with $\abs I\le R$ and every
$b\in\Ftwo^I$ some $w\in\mathcal W$ has $w_i=b_i$ for all $i\in I$.
\end{lemma}
\begin{proof}
By \cref{lem:interpolate} there is $\varphi\in\mathbb F^*$ with $\varphi(1)=1$. Let
$\mathcal W=\{(\varphi(c\,a^i))_{i\in[N]}:(a,c)\in\mathbb F^2\}$. Given $I$ and $b$,
\cref{lem:good,lem:independent,lem:interpolate} give $a$ and $\mu\in\mathbb F^*$ with
$\mu(a^i)=b_i$ for $i\in I$, and by \cref{lem:scaled} $\mu=\varphi(c\,\cdot)$ for some $c$. The word
of $(a,c)$ has $i$-th entry $\mu(a^i)=b_i$ for $i\in I$.
\end{proof}

\begin{proposition}[universal sets of quadratic size]\label{prop:test-family}
For all $N,R\in\N$ there is an $(N,R)$-universal set $T$ with $\abs T\le\bigl(2(2^RN+1)\bigr)^2$.
\end{proposition}
\begin{proof}
Let $q=2^RN+1$, $s=\lfloor\log_2q\rfloor+1$ and let $\mathbb F$ be the field with $2^s$ elements, so
that $q<\abs{\mathbb F}\le2q$. With $\mathcal W$ from \cref{lem:family}, let $T$ consist of the
assignments $\alpha_w$ with $\alpha_w(i)=w_i$ for $i<N$ and $\alpha_w(i)=0$ for $i\ge N$.
\end{proof}

\begin{theorem}[test sets for two blocks]\label{thm:testsets}
For every finite $V\subseteq\N$ and all $d,N\in\N$ there is a set $T$ of assignments with
$\abs{T}\le\bigl(2\,(2^{R_d(\abs{V})}N+1)\bigr)^2$ such that for every CNF formula $F$ of width at
most $d$ with indices below $N$, every assignment has a $V$-completion in $F$ if and only if every
$\alpha\in T$ has one.
\end{theorem}
\begin{proof}
Let $T$ be the $(N,R_d(\abs V))$-universal set of \cref{prop:test-family}. Suppose every member of
$T$ has a $V$-completion but some $\alpha$ has none. \Cref{thm:twoblock} gives
$I\subseteq\vars(F)\setminus V\subseteq[N]$ with $\abs I\le R_d(\abs V)$ such that no assignment of
$\Cube(\alpha,I)$ has a $V$-completion, and some member of $T$ lies in $\Cube(\alpha,I)$.
\end{proof}

The set $T$ depends only on $R_d(\abs V)$ and $N$. The universal sets of Naor, Schulman and
Srinivasan \cite[Theorem~6]{naor1995splitters} have size $2^RR^{O(\log R)}\log N$ and are smaller,
so with them the test set of \cref{thm:testsets} has $2^{R}R^{O(\log R)}\log N$ members for
$R=R_d(\abs V)$. We keep the explicit family because it is simple to verify formally. The family of
\cref{lem:family} is a variant of the powering construction of Alon, Goldreich, H\aa stad and
Peralta \cite[Construction~3]{alon1992simple} for almost $k$-wise independent random variables.
Their construction from linear feedback shift registers \cite[Construction~1]{alon1992simple} uses
only irreducible feedback polynomials, and the streams of \cref{def:lfsr} enumerate every feedback
vector, so they form a superset of that construction. We prove universality directly. The algorithm
of \cref{sec:solve} uses the streams, whose members can be computed bit by bit.

\begin{definition}[shift-register streams]\label{def:lfsr}
Let $s\ge1$ and $c,v\in\Bo^s$. The \emph{stream} $\varsigma_{c,v}\colon\N\to\Bo$ is given by
$\varsigma_{c,v}(t)=v_t$ for $t<s$ and $\varsigma_{c,v}(t+s)=\bigoplus_{i<s}c_i\,\varsigma_{c,v}(t+i)$.
Equivalently, it is read off the first entry of a window $\mathbf w\in\Bo^s$ that starts at $v$
and is shifted left with the new entry $\bigoplus_ic_i\mathbf w(i)$. Let
$\mathcal L_s=\{\varsigma_{c,v}:c,v\in\Bo^s\}$, a set of at most $4^s$ assignments.
\end{definition}

\begin{lemma}[shift registers follow their recurrence]\label{lem:lfsr}
Let $s\ge1$, $c\in\Ftwo^s$ and $\varpi\colon\N\to\Ftwo$ with $\varpi(t+s)=\sum_{i<s}c_i\varpi(t+i)$ for
all $t$. Then $\varsigma_{c,v}=\varpi$ for $v=(\varpi(0),\dots,\varpi(s-1))$.
\end{lemma}
\begin{proof}
By induction on $t$ the window at time $t$ is $(\varpi(t),\dots,\varpi(t+s-1))$, since its new last
entry is $\sum_ic_i\varpi(t+i)=\varpi(t+s)$.
\end{proof}

\begin{lemma}[linear recurrence of powers]\label{lem:recurrence}
Let $\mathbb F$ have $2^s$ elements and $a\in\mathbb F$. Then $a^s=\sum_{i<s}c_ia^i$ for some
$c\in\Ftwo^s$.
\end{lemma}
\begin{proof}
As $\dim\mathbb F=s$, the elements $1,a,\dots,a^s$ are dependent, so there is a least $j\le s$ with
$a^j\in\mathrm{span}(a^0,\dots,a^{j-1})$. Multiplying by $a^{s-j}$ gives
$a^s\in\mathrm{span}(a^{s-j},\dots,a^{s-1})\subseteq\mathrm{span}(a^0,\dots,a^{s-1})$.
\end{proof}

\begin{lemma}[shift-register streams are universal]\label{lem:realize}
If $s\ge1$ and $2^RN<2^s$, then $\mathcal L_s$ is $(N,R)$-universal.
\end{lemma}
\begin{proof}
Let $I\subseteq[N]$ with $\abs I\le R$, let $\alpha$ be an assignment and let $\mathbb F$ have $2^s$
elements. \Cref{lem:good,lem:independent,lem:interpolate} give $a\in\mathbb F$ and
$\mu\in\mathbb F^*$ with $\mu(a^i)=\alpha(i)$ for $i\in I$. Put $\varpi(t)=\mu(a^t)$. With $c$ from
\cref{lem:recurrence}, $\varpi(t+s)=\mu(a^ta^s)=\sum_ic_i\varpi(t+i)$, so $\varpi=\varsigma_{c,v}$ for
some $v$ by \cref{lem:lfsr}, and $\varpi$ agrees with $\alpha$ on $I$.
\end{proof}

\subsection{A finite test}

\begin{lemma}[outer rows]\label{lem:outer-rows}
Let $F$ be a CNF formula of width at most $d$ with indices below $N$, let $Y,X,U,V$ be finite with
$\abs{X\cup V}\le k$, and let $\mathcal Y$ be $(N,\theta_d(k,\abs V))$-universal. For every assignment
$\alpha$, some $\eta$ has $\ov\alpha Y\eta\in\Fails_{X,U,V}(\Cl(F))$ if and only if some
$\eta\in\mathcal Y$ has this property.
\end{lemma}
\begin{proof}
Let $\ov\alpha Y\eta\in\Fails_{X,U,V}(\Cl(F))$. \Cref{prop:outer-pins} gives
$I\subseteq\vars(F)\subseteq[N]$ with $\abs I\le\theta_d(k,\abs V)$ and
$\Cube(\ov\alpha Y\eta,I)\subseteq\Fails_{X,U,V}(\Cl(F))$. Universality gives $\eta'\in\mathcal Y$
agreeing with $\eta$ on $I$, and then $\ov\alpha Y{\eta'}$ agrees with $\ov\alpha Y\eta$ on $I$.
\end{proof}

\begin{lemma}[inner rows]\label{lem:inner-rows}
Let $F$ have width at most $d$ and indices below $N$, let $U,V$ be finite, and let $\mathcal U$ be
$(N,R_d(\abs V))$-universal. For every assignment $\alpha$, some $\beta$ has
$\ov{\ov\alpha U\beta}V\gamma\not\models F$ for all $\gamma$ if and only if some $\beta\in\mathcal U$
has this property.
\end{lemma}
\begin{proof}
If $\beta$ has the property, then $\ov\alpha U\beta$ has no $V$-completion in $F$, and
\cref{thm:twoblock} gives $I\subseteq\vars(F)\subseteq[N]$ with $\abs I\le R_d(\abs V)$ such that no
assignment agreeing with $\ov\alpha U\beta$ on $I$ has one. Take $\beta'\in\mathcal U$ agreeing with
$\beta$ on $I$.
\end{proof}

\begin{proposition}[two radii]\label{prop:two-radii}
Let $F$ have width at most $d$ and indices below $N$, let $Y,X,U,V$ be finite with $\abs{X\cup V}\le
k$, let $\mathcal Y$ be $(N,\theta_d(k,\abs V))$-universal and $\mathcal U$ be
$(N,R_d(\abs V))$-universal. For every $\alpha$, some $\eta$ has
$\ov\alpha Y\eta\in\Fails_{X,U,V}(\Cl(F))$ if and only if
\[
\exists\eta\in\mathcal Y\ \forall\xi\ \exists\beta\in\mathcal U\ \forall\gamma\colon\
\ov{\ov{\ov{\ov\alpha Y\eta}X\xi}U\beta}V\gamma\not\models F .
\]
\end{proposition}
\begin{proof}
Apply \cref{lem:outer-rows}, and then, for fixed $\eta$ and $\xi$, \cref{lem:inner-rows} with base
assignment $\ov{\ov\alpha Y\eta}X\xi$.
\end{proof}

\begin{lemma}[replies]\label{lem:reply}
If $\mathcal S$ is $(N,r)$-universal, $A\subseteq[N]$ and $\abs A\le r$, then for every assignment
$\xi$ there is $\xi'\in\mathcal S$ with $\ov\alpha A{\xi'}=\ov\alpha A\xi$ for every $\alpha$. Hence a
statement $\forall\xi\,\Xi(\ov\alpha A\xi)$ is equivalent to $\forall\xi\in\mathcal S\,\Xi(\ov\alpha
A\xi)$.
\end{lemma}
\begin{proof}
Universality with $I=A$ gives $\xi'\in\mathcal S$ agreeing with $\xi$ on $A$.
\end{proof}

For $d\ge3$ and $k\in\N$ define the \emph{strength} $\sigma_d(k)=(C_d+d+1)\,(k+1)^{e_d}$ and, for an
instance $p=(\tau,F)$ with $N=\abs\tau$, the \emph{depth} $s_d(p)=\sigma_d(k(p))+2\blen(N)+1$.

\begin{lemma}[sufficient strength]\label{lem:sufficient}
Let $d\ge3$ and $b\le k$. Then $\theta_d(k,b)$, $R_d(b)$ and $k$ are at most $\sigma_d(k)$. Moreover
$s_d(p)\ge1$ and $2^{\sigma_d(k(p))}N<2^{s_d(p)}$.
\end{lemma}
\begin{proof}
By \cref{lem:outer-order}, $\theta_d(k,b)\le C_d(k+1)^{e_d}$. Since $d-1\le e_d$,
\cref{cor:radius-order} gives $R_d(b)\le d(k+1)^{e_d}$, and $k<(k+1)^{e_d}$. Finally
$N<2^{\blen(N)}\le2^{2\blen(N)+1}$.
\end{proof}

\begin{definition}\label{def:miss}
For an instance $p=(\tau,F)$ and a set $\mathcal S$ of assignments let $\Misses(\mathcal S,p)$ be the
statement
\[
\exists\eta\in\mathcal S\ \forall\xi\in\mathcal S\ \exists\beta\in\mathcal S\ \forall\gamma\in\mathcal S\colon\
\ov{\ov{\ov{\ov{\mathbf 0}{Y_\tau}\eta}{X_\tau}\xi}{U_\tau}\beta}{V_\tau}\gamma\not\models F .
\]
\end{definition}

\begin{proposition}[finite test]\label{prop:complete}
Let $d\ge3$ and let $p$ be an instance with $\Legal_d(p)$. Then $\GT(p)$ holds if and only if
$\Misses(\mathcal L_{s_d(p)},p)$ fails.
\end{proposition}
\begin{proof}
Write $p=(\tau,F)$, $N=\abs\tau$, $k=k(p)$ and $s=s_d(p)$. By
\cref{lem:sufficient,lem:realize}, $\mathcal L_s$ is $(N,\sigma_d(k))$-universal, hence
$(N,r)$-universal for $r$ equal to $\theta_d(k,\abs{V_\tau})$, $R_d(\abs{V_\tau})$, $\abs{X_\tau}$ and
$\abs{V_\tau}$. As $p$ is legal, $F$ has width at most $d$ and indices below $N$.
\Cref{prop:two-radii} with $\mathcal Y=\mathcal U=\mathcal L_s$ shows that $\GT(p)$ fails if and only
if the displayed statement there holds for $\alpha=\mathbf 0$, and \cref{lem:reply} restricts
$\forall\xi$ and $\forall\gamma$ to $\mathcal L_s$, since $X_\tau,V_\tau\subseteq[N]$.
\end{proof}

\subsection{The algorithm}\label{sec:solve}

\begin{definition}[algorithm $\mathrm{SOLVE}_d$]\label{def:solve}
On input $w\in\Bo^*$:
\begin{enumerate}
\item Decode $w$ (\cref{lem:codes}). If $w$ is not the code of an instance, reject. Otherwise let
$p=(\tau,F)$ with $w=\enc p$.
\item If $\Legal_d(p)$ fails, reject.
\item Compute $N=\abs\tau$, $k=k(p)$, $\sigma=\sigma_d(k)$ and $s=\sigma+2\blen(N)+1$.
\item Write down the list $\mathcal Z$ of all seeds $(c,v)\in\Bo^s\times\Bo^s$.
\item For seeds $z_{\mathtt Y},z_{\mathtt X},z_{\mathtt U},z_{\mathtt V}\in\mathcal Z$ let the leaf
value be $1$ if $F$ is satisfied by the assignment $i\mapsto\varsigma_{z_{\tau_i}}(i)$ for $i<N$.
Evaluate $\exists z_{\mathtt Y}\,\forall z_{\mathtt X}\,\exists z_{\mathtt U}\,\forall
z_{\mathtt V}$ over $\mathcal Z$ of the statement that the leaf value is $0$, by nested loops, and
accept if and only if it is false.
\end{enumerate}
\end{definition}

\begin{lemma}[correctness]\label{lem:solve-correct}
For $d\ge3$, $\mathrm{SOLVE}_d$ halts on every input and accepts $w$ if and only if $w\in L_d$.
\end{lemma}
\begin{proof}
All loops are finite. If $w$ is not a code or encodes an illegal instance, then $w\notin L_d$ and the
algorithm rejects. Let $p$ be legal. Each $i<N$ lies in exactly the block named by $\tau_i$, so the
assignment of step~5 agrees on $[N]\supseteq\vars(F)$ with
$\ov{\ov{\ov{\ov{\mathbf 0}{Y_\tau}{\varsigma_{z_{\mathtt Y}}}}{X_\tau}{\varsigma_{z_{\mathtt X}}}}{U_\tau}{\varsigma_{z_{\mathtt U}}}}{V_\tau}{\varsigma_{z_{\mathtt V}}}$.
As $z$ ranges over $\mathcal Z$, $\varsigma_z$ ranges over $\mathcal L_s$. Hence the algorithm accepts
if and only if $\Misses(\mathcal L_s,p)$ fails, which is $\GT(p)$ by \cref{prop:complete}.
\end{proof}

\begin{lemma}[running time]\label{lem:solve-time}
For each $d\ge3$ there is a polynomial $P_0$ such that $\mathrm{SOLVE}_d$, implemented on a
multi-tape Turing machine, runs on input $w$ in at most $P_0(\abs w+2^{s(w)})$ steps, where
$s(w)=s_d(p)$ if $w=\enc p$ and $s(w)=\sigma_d(0)+1$ otherwise.
\end{lemma}
\begin{proof}
Let $n=\abs w$. Step~1 takes time polynomial in $n$ by \cref{lem:codes}. If $w=\enc p$, then
$3N+1\le n$ and every literal index is written with at most $n$ bits, so step~2 takes time polynomial
in $n$. In step~3, $k\le N$, and $\sigma=(C_d+d+1)(k+1)^{e_d}$ is computed in binary in time
polynomial in $n$, because $\log_2\sigma=O(\log n)$ with a constant depending on $d$. Step~4 writes
$4^s$ words of length $2s$ in time $O(s\,4^s)$. In step~5 the nested loops visit $2^{8s}$ quadruples,
and keeping the four current seeds on separate tapes, the bookkeeping costs time polynomial in $2^s$
per quadruple, which is all that the lemma needs. More precisely, each of the four levels keeps its
current seed as a binary counter of $2s$ bits and a one-bit accumulator on its own tape and
enumerates its seeds by incrementing the counter, in the order of the list $\mathcal Z$. Incrementing
a counter and returning its head cost $O(s)$ steps, so a leaf is followed by $O(s)$ steps at each of
the four levels. A leaf scans the at most $n$ literals $(i,b)$ of $F$, and for each of them the tag $\tau_i$ is
found in time $O(n^2)$ by counting along $\enc\tau$ with a binary counter, and the bit $\varsigma_{z_{\tau_i}}(i)$ is obtained by running the shift register
for $i<N\le n$ steps of time $O(s)$ each. So a leaf costs time polynomial in $n+s$, and the total is
polynomial in $n+2^s$ with coefficients depending only on $d$.
\end{proof}

\begin{lemma}[polynomial scaling]\label{lem:scale}
For every polynomial $P$ there is $a\in\N$ with $P(bx)\le b^{a}P(x)$ for all $b\ge1$ and $x\in\N$.
\end{lemma}
\begin{proof}
If $P=\sum_ia_iX^i$ with $a_i\in\N$, then $P(bx)=\sum_ia_ib^ix^i\le b^{\deg P}P(x)$.
\end{proof}

\begin{lemma}[absorbing the logarithmic part]\label{lem:scale-word}
For $d\ge3$ and every $w$, $\abs w+2^{s(w)}\le2^{\sigma_d(\kappa(w))}\bigl(\abs w+8(\abs w+3)^2\bigr)$.
\end{lemma}
\begin{proof}
In both cases $s(w)=\sigma_d(\kappa(w))+2\blen(N)+1$ with $N\le\abs w$, where $N=0$ for words that are
no code. As $2^{\blen(N)}\le2(N+1)$, we get $2^{2\blen(N)+1}\le8(N+1)^2\le8(\abs w+3)^2$.
\end{proof}

\begin{lemma}[single-tape simulation]\label{lem:simulation}
For every multi-tape Turing machine that halts on every input $w$ within $T(w)$ steps and decides a
language $L$, or computes a function $\Upsilon\colon\Bo^*\to\Bo^*$, there are a \texttt{TM0} machine
$\mathsf m$ and a polynomial $q$ such that for every $w$ there is $b$ with
$\Halts(\mathsf m,w,b,q(\abs w+T(w)))$ and $b=1$ if and only if $w\in L$, or
$\Outputs(\mathsf m,w,\Upsilon(w),q(\abs w+T(w)))$.
\end{lemma}
\begin{proof}
Hartmanis and Stearns \cite[Theorem~6]{hartmanis1965computational} state the simulation for the
computation of infinite sequences, and its argument gives the following version for a finite
input $w$. Let the multi-tape machine have $r$ tapes and put $T=T(w)$. The single-tape machine keeps
the $r$ tapes on $r$ tracks of one tape, with a marker for each head. It first rewrites $w$ into
this track form in $O(\abs w^2)$ steps. During the simulation every track has at most $\abs w+T+1$
visited cells, and one simulated step is carried out by a sweep over this region that reads the
marked symbols and a second sweep that performs the writes and head moves, in $O(\abs w+T)$ steps.
A step that writes and moves is split into two \texttt{TM0} steps. So the simulation of $T$ steps
takes $O((\abs w+T)^2)$ steps. For a language, the decision is recorded in the halting state. For a
function, the output has length at most $\abs w+T$, and the simulation ends by erasing the work
tracks, copying the output to the beginning of the tape in the input alphabet and returning the
head to its first symbol, again in $O((\abs w+T)^2)$ steps. Hence $q(x)=c_0(x+1)^2$ works for a
constant $c_0$ that depends on the multi-tape machine.
\end{proof}

\begin{proof}[Proof of \cref{thm:algorithm}]
Let $P_0$ be as in \cref{lem:solve-time}, $a$ as in \cref{lem:scale} for $P_0$, and
$P_1(x)=P_0(x+8(x+3)^2)$. For every $w$, with $n=\abs w$ and $\sigma=\sigma_d(\kappa(w))$,
\cref{lem:solve-time,lem:scale-word,lem:scale} bound the running time of $\mathrm{SOLVE}_d$ by
$T(w)\le P_0\bigl(2^{\sigma}(n+8(n+3)^2)\bigr)\le2^{a\sigma}P_1(n)$. Let $\mathsf m$ and $q$ be given by
\cref{lem:simulation} for $\mathrm{SOLVE}_d$, which decides $L_d$ by \cref{lem:solve-correct}, and let
$a'$ be as in \cref{lem:scale} for $q$. Then $\mathsf m$ halts on $w$ with the correct answer within
\[
q\bigl(n+2^{a\sigma}P_1(n)\bigr)\le q\bigl(2^{a\sigma}(n+P_1(n))\bigr)\le2^{aa'\sigma}\,q\bigl(n+P_1(n)\bigr)
\]
steps. Since $\sigma=(C_d+d+1)(\kappa(w)+1)^{e_d}$, the theorem holds with $c=aa'(C_d+d+1)$ and
$P(x)=q(x+P_1(x))$.
\end{proof}

\subsection{Two blocks}\label{sec:two-time}

For $d\ge2$ and $k\in\N$ let $\sigma'_d(k)=(d+1)(k+1)^{d-1}$, and for an instance $p=(\tau,F)$ with
$N=\abs\tau$ let $s'_d(p)=\sigma'_d(k(p))+2\blen(N)+1$.

\begin{lemma}\label{lem:sufficient-two}
Let $d\ge2$ and $b\le k$. Then $R_d(b)\le\sigma'_d(k)$ and $k\le\sigma'_d(k)$. Moreover $s'_d(p)\ge1$
and $2^{\sigma'_d(k(p))}N<2^{s'_d(p)}$.
\end{lemma}
\begin{proof}
By \cref{cor:radius-order}, $R_d(b)\le d(b+1)^{d-1}\le\sigma'_d(k)$, and $k<k+1\le(k+1)^{d-1}$ because
$d\ge2$. The last claim follows from $N<2^{\blen(N)}$.
\end{proof}

\begin{lemma}[one round]\label{lem:complete-two}
Let $d\ge2$ and let $p=(\tau,F)$ be an instance that is legal for width $d$ and has only the tags
$\mathtt Y$ and $\mathtt X$. Then $\Misses(\mathcal L_{s'_d(p)},p)$ holds if and only if
$\forall Y_\tau\exists X_\tau\colon F$ is false.
\end{lemma}
\begin{proof}
Write $N=\abs\tau$, $k=k(p)=\abs{X_\tau}$ and $\mathcal S=\mathcal L_{s'_d(p)}$. By
\cref{lem:sufficient-two,lem:realize}, $\mathcal S$ is $(N,\sigma'_d(k))$-universal, hence
$(N,R_d(\abs{X_\tau}))$-universal and $(N,\abs{X_\tau})$-universal. As $U_\tau$ and $V_\tau$ are empty,
the overrides on them change nothing, and since $\mathcal S$ is not empty, $\Misses(\mathcal S,p)$ says
that some $\eta\in\mathcal S$ has $\ov{\ov{\mathbf0}{Y_\tau}\eta}{X_\tau}\xi\not\models F$ for every
$\xi\in\mathcal S$. By \cref{lem:reply}, the quantifier over $\xi$ may range over all assignments.
By \cref{lem:inner-rows}, applied with the blocks $Y_\tau$ and $X_\tau$ in the roles of $U$ and $V$,
the quantifier over $\eta$ may range over all assignments. The resulting statement says that
$\forall Y_\tau\exists X_\tau\colon F$ is false.
\end{proof}

\begin{definition}[algorithm $\mathrm{SOLVE}'_d$]\label{def:solve-two}
The algorithm $\mathrm{SOLVE}'_d$ is $\mathrm{SOLVE}_d$ with two changes: step~2 also rejects instances
with a tag $\mathtt U$ or $\mathtt V$, and step~3 uses $\sigma=\sigma'_d(k)$.
\end{definition}

\begin{proof}[Proof of \cref{thm:twoblock-time}]
By \cref{lem:complete-two} and the argument of \cref{lem:solve-correct}, $\mathrm{SOLVE}'_d$ accepts
exactly the codes described in the theorem. The running time is bounded as in
\cref{lem:solve-time,lem:scale-word}, with $\sigma'_d$ in place of $\sigma_d$, and the proof of
\cref{thm:algorithm} then gives a single-tape machine with running time
$2^{aa'\sigma'_d(\kappa(w))}q(n+P_1(n))$. As $\sigma'_d(\kappa(w))=(d+1)(\kappa(w)+1)^{d-1}$, the theorem
holds with $c=aa'(d+1)$.
\end{proof}

\subsection{Bounded rounds}\label{sec:rounds-time}

For a prefix $P$ of at most $t$ rounds with $\abs{\exb(P)}\le k$, a clause set $K$ of width at most
$d$ and a finite list $\ell$ of seeds, let $\mathcal S=\{\varsigma_z:z\in\ell\}$ be the set of their
streams (\cref{def:lfsr}) and let $\Fal_P^{\mathcal S}(K)$ be defined as $\Fal_P(K)$ in
\cref{def:prefix}, but with $\beta$ and $\gamma$ ranging over $\mathcal S$.

\begin{lemma}[restricted moves]\label{lem:lose-on}
Let $\sigma\ge d\,B_t(k,d)$ and $\sigma\ge k$, let all blocks of $P$ lie in $[N]$, and let
$\mathcal S=\{\varsigma_z:z\in\ell\}$ for a finite list $\ell$ of seeds be $(N,\sigma)$-universal.
Then $\Fal_P^{\mathcal S}(K)=\Fal_P(K)$.
\end{lemma}
\begin{proof}
Induction on $\abs P$, the case $P=\eps$ being trivial. Let $P=(U,E)P'$. If
$\alpha\in\Fal^{\mathcal S}_P(K)$ with witness $\beta\in\mathcal S$, let $\gamma$ be any assignment.
Universality gives $\gamma'\in\mathcal S$ that agrees with $\gamma$ on $E$, because
$\abs E\le k\le\sigma$, and then $\ov{\ov\alpha U\beta}E{\gamma'}=\ov{\ov\alpha U\beta}E\gamma$, so the
induction hypothesis gives $\alpha\in\Fal_P(K)$. Conversely, let $\beta$ witness
$\alpha\in\Fal_P(K)$. \Cref{thm:cores}(b) gives $I\subseteq U$ with
$\abs I\le d\,B_{\abs{P'}+1}(k,d)\le d\,B_t(k,d)\le\sigma$, as $B_s(k,d)$ is nondecreasing in $s$, such that
every $\beta'\in\Cube(\beta,I)$ wins against every reply. Universality gives such a $\beta'$ in
$\mathcal S$, and the induction hypothesis turns the replies of $\mathcal S$ into all replies.
\end{proof}

\begin{lemma}\label{lem:bound-le}
Let $C(d,0)=1$ and $C(d,t+1)=(2+2d\,C(d,t))^d$. For $d\ge1$ and all $k,t$,
$B_t(k,d)\le C(d,t)\,(k+1)^{d^t}$.
\end{lemma}
\begin{proof}
Induction on $t$. With $k+1\le(k+1)^{d^t}$ and the induction hypothesis,
$2(k+dB_t(k,d))+1\le(2+2dC(d,t))(k+1)^{d^t}$, and raising to the power $d$ gives the claim.
\end{proof}

For a round instance $p$ legal for $d$ and $t$, with $k$ odd tags below $2t$ and $N$ tags, let
$\sigma^\circ(p)=d\,B_t(k,d)+k$ and $s^\circ(p)=\sigma^\circ(p)+2\blen(N)+1$.

\begin{definition}[algorithm $\mathrm{SOLVE}^\circ_{d,t}$]\label{def:solve-rounds}
On input $w$, decode $w$ as a round instance $p=(\tau,F)$ and reject if this fails or if $p$ is not
legal for $d$ and $t$. Compute $s=s^\circ(p)$ and the list $\mathcal Z$ of seeds in $\Bo^s\times\Bo^s$.
Evaluate the $2t$ quantifiers $\exists z_1\forall z'_1\cdots\exists z_t\forall z'_t$ over $\mathcal Z$ by
nested loops, where the leaf value is $1$ if $F$ is falsified by the assignment that takes at
$i<N$ the value $\varsigma_{z_{j+1}}(i)$ if $\tau_i=2j$ and $\varsigma_{z'_{j+1}}(i)$ if $\tau_i=2j+1$.
Accept if and only if the evaluated statement is false.
\end{definition}

\begin{proof}[Proof of \cref{thm:rounds}]
For a legal round instance the blocks of $P=(U_1,E_1)\cdots(U_t,E_t)$ are disjoint and lie in $[N]$,
$\abs{\exb(P)}\le k$, and the evaluated statement says that $\mathbf 0\in\Fal_P^{\mathcal L_s}(\Cl(F))$.
As in \cref{lem:sufficient}, $2^{\sigma^\circ(p)}N<2^{s}$, so $\mathcal L_s$ is
$(N,\sigma^\circ(p))$-universal by \cref{lem:realize}, and \cref{lem:lose-on} shows that
$\mathrm{SOLVE}^\circ_{d,t}$ accepts exactly the codes described in the theorem. The running time is
bounded as in \cref{lem:solve-time,lem:scale-word}, with $2t$ nested loops in place of four and
$\sigma^\circ$ in place of $\sigma_d$; here $\sigma^\circ(p)$ is computed in time polynomial in the
input length, because $B_t(k,d)$ is a fixed polynomial in $k$ for fixed $d$ and $t$. The proof of
\cref{thm:algorithm} then gives a single-tape machine with running time
$2^{aa'\sigma^\circ}q(n+P_1(n))$ for some $a,a'$ and polynomials $q,P_1$. By \cref{lem:bound-le},
$\sigma^\circ(p)\le(d\,C(d,t)+1)(\kappa_\circ(w)+1)^{d^t}$, and the theorem holds with
$c=aa'(d\,C(d,t)+1)$.
\end{proof}

\section{The reduction and the lower bound}\label{sec:reduction}

Fix $d\ge3$, and put $h=d-2\ge1$ and $e=(h+1)h+1=e_d$. Recall $\psi(h)=7h^2+8h+5$ and
$A_d=(2\psi(d-2))^{e_d}$.

\begin{lemma}[side length]\label{lem:side}
For $M\ge1$ let $m_M=1+\max\{j\le M:j^e<M\}$. Then $m_M\ge1$, $M\le m_M^{\,e}$ and
$m_M^{\,e}\le2^eM$.
\end{lemma}
\begin{proof}
The set contains $0$. Let $l=m_M-1$, so $l^e<M$. If $m_M^e<M$, then $m_M\le m_M^e<M$ and $j=m_M$ would be
admissible, so $m_M\le l$, which is false. Hence $M\le m_M^e$. If $l=0$ then $m_M^e=1\le2^eM$, and
otherwise $m_M\le2l$ and $m_M^e\le2^el^e<2^eM$.
\end{proof}

\begin{definition}[negated payload]\label{def:negate}
Let $\Phi$ be a 3-CNF source with $n$ variables and $M\ge1$ clauses, and let $m=m_M$. Let
$\mathrm{ix}\colon\Keys\to[m^e]$ be the mixed-radix bijection
\[
\mathrm{ix}(g,\zeta)=g\,m^{h(h+1)}+\sum_{t<h}\sum_{j\le h}\zeta(t)(j)\,m^{(h+1)t+j},
\]
which reads the group as the most significant digit and the entry $\zeta(t)(j)$ as the digit of
weight $m^{(h+1)t+j}$. The keys are enumerated in increasing order of $\mathrm{ix}$, and this is
the order of the clauses (D) in \cref{def:gadget}, each key contributing its three clauses for
$\ell=0,1,2$ in turn. Define the \emph{clause index}
$\chi(\lambda)=\mathrm{ix}(\lambda)\bmod M$, which maps onto $[M]$ because $M\le m^e$. The \emph{negated payload}
is $\omega_\Phi(\lambda,\ell)=\bigl(\Phi(\chi(\lambda),\ell)_1,\ 1-\Phi(\chi(\lambda),\ell)_2\bigr)$.
\end{definition}

\begin{lemma}[negation]\label{lem:negation}
$\DNF_{\omega_\Phi}(y)$ holds for every $y\colon[n]\to\Bo$ if and only if $\Phi$ is unsatisfiable.
\end{lemma}
\begin{proof}
For fixed $y$, $\DNF_{\omega_\Phi}(y)$ says that some key $\lambda$ has $y$ falsifying all three
literals of clause $\chi(\lambda)$. As $\chi$ maps onto $[M]$, this says that $y$ falsifies some clause
of $\Phi$.
\end{proof}

\begin{definition}[the instance]\label{def:instance}
Let $f_\Phi=f_{\omega_\Phi}$ be the numbered gadget of \cref{sec:gadget} with parameters $(h,m,n)$,
let $N_\Phi=\nv(h,m,n)$, and let $\tau^\Phi$ be the list of length $N_\Phi$ whose $i$-th tag is
$\mathtt Y,\mathtt X,\mathtt U$ or $\mathtt V$ according as $\nu^{-1}(i)$ lies in $\Inp,\Ch,\Tb$ or
$\Pf$. Put $p_\Phi=(\tau^\Phi,f_\Phi)$.
\end{definition}

\begin{lemma}[properties of the instance]\label{lem:instance}
$\Legal_d(p_\Phi)$ holds, $\GT(p_\Phi)$ holds if and only if $\Phi$ is unsatisfiable,
$k(p_\Phi)=\cost(h,m)$, and $k(p_\Phi)^{e}\le A_d\,M$.
\end{lemma}
\begin{proof}
The blocks of $\tau^\Phi$ are the sets $Y,X,U,V$ of \cref{lem:bridge}, which gives width at most
$h+2=d$ and indices below $N_\Phi$, and shows that $\GT(p_\Phi)$ holds if and only if
$\DNF_{\omega_\Phi}(y)$ for every $y$, which is the unsatisfiability of $\Phi$ by
\cref{lem:negation}. Next $k(p_\Phi)=\abs X+\abs V=\cost(h,m)\le\psi(h)m$ by \cref{lem:gadget-count},
so \cref{lem:side} gives $k(p_\Phi)^e\le\psi(h)^e2^eM=A_dM$.
\end{proof}

\begin{lemma}[size of the instance]\label{lem:reduction-size}
Let $S_h=(\psi(h)+h+3)2^e+1$ and $\bar N=S_h(n+M)$. Then $N_\Phi\le\bar N$, $f_\Phi$ has at most $\bar N$
clauses, and $\abs{\enc{p_\Phi}}\le Q(n+M)$ for
$Q(x)=3S_hx+2+S_hx\,(2+d(2S_hx+3))$.
\end{lemma}
\begin{proof}
By \cref{lem:gadget-count} and $m^e\le2^eM$, both $N_\Phi=n+\cost(h,m)+hm^{h+1}$ and
$\price(h,m)$ are at most $n+(\psi(h)+h+3)2^eM\le\bar N$. For a literal $(i,b)$ with $i<N$ we have
$\blen(i)\le N$, so $\abs{\enc{(i,b)}}\le2N+2$. Hence a clause with indices below $N$ has a code of
length at most $1+\abs C(2N+3)$, and a CNF formula $G$ of width at most $d$ with indices below $N$ has
$\abs{\enc G}\le1+\abs G\,(2+d(2N+3))$. With $\abs{\enc\tau}=3\abs\tau+1$ we get
$\abs{\enc{p_\Phi}}\le3\bar N+1+1+\bar N(2+d(2\bar N+3))=Q(n+M)$.
\end{proof}

\begin{definition}[algorithm $\mathrm{RED}_d$]\label{def:red}
On input $\enc\Phi$, decode $n$, $M$ and $\Phi$ with the tests described after \cref{lem:codes} and compute $m=m_M$ by testing
$j=0,1,\dots,M$. Output $\enc{\tau^\Phi}$ by listing, for $i<N_\Phi$, the tag of the interval
containing $i$. Then output the clauses of $G_{\omega_\Phi}$ in the order of \cref{def:gadget}, with
each variable replaced by its number under $\nu$. For the clauses (D), compute $\mathrm{ix}(\lambda)\bmod M$
and look up the corresponding clause of $\Phi$.
\end{definition}

\begin{lemma}[the reduction is polynomial]\label{lem:red-time}
There is a polynomial $P_2$, depending on $d$, such that $\mathrm{RED}_d$ outputs $\enc{p_\Phi}$ on
input $\enc\Phi$ within $P_2(\abs{\enc\Phi})$ steps of a multi-tape Turing machine.
\end{lemma}
\begin{proof}
We have $n+M\le\abs{\enc\Phi}$. All numbers involved, $m\le M$, $m^e\le2^eM$ and the variable numbers
below $N_\Phi\le\bar N$, are bounded by a polynomial in $n+M$, and each variable is numbered by
mixed-radix arithmetic on such numbers. The output has length at most $Q(n+M)$ by
\cref{lem:reduction-size}, and each output clause or tag is produced in time polynomial in $n+M$.
\end{proof}

\begin{lemma}[composition of machines]\label{lem:compose}
Let $\mathsf m_1,\mathsf m_2$ be \texttt{TM0} machines. There is a \texttt{TM0} machine $\mathsf m$ such
that $\Outputs(\mathsf m_1,x,y,T_1)$ and $\Halts(\mathsf m_2,y,b,T_2)$ imply $\Halts(\mathsf
m,x,b,T_1+1+T_2)$, and the machine $\bar{\mathsf m}$ obtained from $\mathsf m$ by replacing the answer
map $q\mapsto\mathrm{ans}(q)$ with $q\mapsto1-\mathrm{ans}(q)$ halts with answer $1-b$ in the same
number of steps.
\end{lemma}
\begin{proof}
Let $\mathsf m_j$ have alphabet $\Gamma_j$ with blank $\square_j$ and input map $\iota_j$. Let
$\mu_{12}\colon\Gamma_1\to\Gamma_2$ map $\iota_1(b)$ to $\iota_2(b)$ and every other symbol to
$\square_2$, and define $\mu_{21}$ symmetrically. Since input symbols are not blank, blanks go to
blanks. The machine $\mathsf m$ has alphabet $\Gamma_1\times\Gamma_2$ with blank $(\square_1,\square_2)$,
input map $b\mapsto(\iota_1b,\iota_2b)$, the disjoint union of the two state sets with the initial
state of $\mathsf m_1$, and the answer map of $\mathsf m_2$. In a state of $\mathsf m_1$ scanning
$(a_1,a_2)$, $\mathsf m$ moves as $\mathsf m_1$ does on $a_1$, writes $(a_1',\mu_{12}(a_1'))$ when
$\mathsf m_1$ writes $a_1'$, and enters the initial state of $\mathsf m_2$, rewriting $(a_1,a_2)$, when
$\mathsf m_1$ halts. In a state of $\mathsf m_2$ it follows $\mathsf m_2$ on the second components,
writing $(\mu_{21}(a_2'),a_2')$ when $\mathsf m_2$ writes $a_2'$. During the first phase every cell
holds a pair $(a,\mu_{12}(a))$, and the first components evolve as $\mathsf m_1$ on $x$. When
$\mathsf m_1$ halts with tape $\iota_1(y)$ and the head on its first symbol, the second components form
the initial tape of $\mathsf m_2$ on $y$ (by the definition of $\Outputs$ every other cell holds
$\square_1$, which $\mu_{12}$ maps to $\square_2$), and after one more step $\mathsf m_2$ is simulated step by
step. States of $\mathsf m_1$ never halt in $\mathsf m$.
\end{proof}

\begin{proof}[Proof of \cref{thm:reduction}]
(1) Let $\mathsf m$ and $q$ be given by \cref{lem:simulation} for $\mathrm{RED}_d$, made to halt on every
word by aborting on words that are not of the form $\enc\Phi$ with $M\ge1$. By \cref{lem:red-time}
it outputs $\enc{p_\Phi}$ on $\enc\Phi$ within $q(x+P_2(x))$ steps, where $x=\abs{\enc\Phi}$. Take
$P(x)=q(x+P_2(x))$, $Q$ as in \cref{lem:reduction-size} and $p=p_\Phi$. Then
\cref{lem:instance,lem:reduction-size} give the remaining properties.

(2) Let $\mathsf m_{\mathrm R},P,Q$ be as in (1), let $\mathsf m_{\mathrm S},S$ be the assumed solver,
and let $\mathsf m'$ be the negated composition $\bar{\mathsf m}$ of $\mathsf m_{\mathrm R}$ and
$\mathsf m_{\mathrm S}$ from \cref{lem:compose}. Let $1\le M\le cn$ and let $\Phi$ have $n$ variables
and $M$ clauses, with instance $p=p_\Phi$. By the bound for codes of formulas in the proof of
\cref{lem:reduction-size}, $\abs{\enc\Phi}\le2n+2+M(2+3(2n+3))\le P_{\mathrm{src}}(n)$ for
$P_{\mathrm{src}}(n)=2n+2+cn(2+3(2n+3))$. The solver halts on $\enc p$ with an answer $b$ that is $1$
if and only if $\GT(p)$, that is, if and only if $\Phi$ is unsatisfiable, within
$2^{g(k(p)^{e})}S(\abs{\enc p})$ steps. As $k(p)^e\le A_dM\le A_dcn$ and $g$ is nondecreasing,
$g(k(p)^e)\le g(A_dcn)$, and $\abs{\enc p}\le Q(n+cn)$. By \cref{lem:compose}, $\mathsf m'$ halts on
$\enc\Phi$ with answer $1-b$, which is $1$ if and only if $\Phi$ is satisfiable, within
\[
P(P_{\mathrm{src}}(n))+1+2^{g(A_dcn)}S(Q(n+cn))\le2^{g(A_dcn)}\bigl(P(P_{\mathrm{src}}(n))+1+S(Q(n+cn))\bigr)
\]
steps, and we take $P'(x)=P(P_{\mathrm{src}}(x))+1+S(Q(x+cx))$.
\end{proof}

\begin{proof}[Proof of \cref{cor:sh}]
Let $c$ be the constant of Hypothesis (S'), let $r\ge1$, let $B,K\in\N$ with
$\rho(k)^r\le B\,k^{e(r-1)}$ for all $k\ge K$, and suppose that a single-tape machine $\mathsf m$ and a
polynomial $P$ decide $L_d$ within $2^{\rho(\kappa(w))}P(\abs w)$ steps. Let
$g(x)=\max\{\rho(k):k\le x,\ k^{e}\le x\}$ be the nondecreasing envelope of $\rho$. Since $e\ge1$,
$\rho(k)\le g(k^e)$ for every $k$. Let $H=\max\{\rho(k):k<K\}$, or $H=0$ if $K=0$. For $x\ge1$ we
have $g(x)=\rho(k)$ for some $k$ with $k^e\le x$. If $k\ge K$, then
$g(x)^r\le B\,k^{e(r-1)}\le B\,x^{r-1}$, and if $k<K$, then $g(x)^r\le H^r\le H^rx^{r-1}$. Hence
$g(x)^r\le(B+H^r)\,x^{r-1}$ for all $x\ge1$.
For an instance $p$ that is legal for width $d$, $\kappa(\enc p)=k(p)$ and $\enc p\in L_d$ holds if and
only if the formula of $p$ is true, because codes are injective (\cref{lem:codes}). So $\mathsf m$
decides the truth of every such $p$ within $2^{g(k(p)^e)}P(\abs{\enc p})$ steps, and
\cref{thm:reduction}(2) yields a single-tape machine that decides the satisfiability of every 3-CNF
formula with $n$ variables and $1\le M\le cn$ clauses within $2^{G(n)}P'(n)$ steps, where
$G(n)=g(A_dcn)$. If $c\ge1$, then $A_dcn\ge1$ for $n\ge1$, and
$G(n)^r\le(B+H^r)(A_dc)^{r-1}n^{r-1}$ for all $n\ge1$. If $c=0$, then $G$ is the constant $g(0)$ and
$G(n)^r\le g(0)^rn^{r-1}$ for all $n\ge1$. In both cases $\mathrm{PB}_r(G,n\mapsto n)$ holds, which
contradicts Hypothesis (S') for this $r$.

Under SH in place of Hypothesis (S'), the consequence that for no $\eps>0$ a machine decides $L_d$
within $2^{O(\kappa(w)^{e-\eps})}\abs w^{O(1)}$ steps also follows from the exponent transfer theorem
\cite[Theorem~3.1]{mit2026eth} with $b=1/e$, applied to the reduction of \cref{thm:reduction}(1)
after the padding of short clauses described after \cref{def:sparse}, read as a reduction from 3-SAT
to the false four-block formulas with parameter $k(p)\le(A_dM)^{1/e}$.
\end{proof}

\section{Formalisation}\label{sec:formal}

All theorems, propositions, corollaries and lemmas of this paper are formalised in Lean~4 (version
4.36.0) \cite{demoura2021lean} with Mathlib \cite{mathlib2020lean}, except the three lemmas on
multi-tape machines discussed below, and so are the definitions listed in \cref{app:lean}. The
remarks are not formalised. \Cref{rem:semantics} compares the game of \cref{def:prefix} with the
usual semantics, \cref{rem:radius-strict} sharpens \cref{thm:or}(1) by one, and
\cref{rem:kernel-bits} adds bit size and construction time to \cref{thm:kernel}. The remark after \cref{lem:bunch} and the comparisons
with other papers are commentary. The development has two parts. Both were produced by AI systems
working under the author's direction, as described in the disclosure at the end of the paper, and both
are published by the author.

The first part consists of the batches \texttt{B0007}, \texttt{B0012}, \texttt{B0013} and
\texttt{B0022} of the repository \cite{clarelab2026math}, at commit
\href{https://github.com/clareLab/math/tree/\rev/batches}{\texttt{cada2849}}. Each batch is a
standalone Lake project. Its statement files (\texttt{Statements/Basic.lean}, and
\texttt{Statements/Main.lean} in \texttt{B0022}) state the results as propositions, and its file
\texttt{Verify.lean} proves them under the names of the results and prints the axioms they depend on.
The results correspond as follows.
\begin{itemize}
\item Batch \texttt{B0007}: \texttt{R0022} is \cref{thm:twoblock}, \texttt{R0023} is
\cref{thm:testsets}, and \texttt{R0024} is \cref{thm:or}(1).
\item Batch \texttt{B0012}: \texttt{R0037} is \cref{thm:cores} and \texttt{R0038} is
\cref{thm:kernel}. \texttt{R0039} is the conjunction of \cref{prop:outer-cert}, the form of
\cref{cor:width-three-upper} with $\abs{X\cup V}\le k$, and \cref{prop:width-three-lower}, and
\texttt{R0040} is \cref{prop:width-three-or}.
\item Batch \texttt{B0013}: \texttt{R0041} is \cref{thm:fourblock} and \texttt{R0042} is
\cref{thm:or}(2). \texttt{R0043} is \cref{thm:algorithm}, and \texttt{R0044} is
\cref{thm:reduction}.
\item Batch \texttt{B0022}: \texttt{R0061}, the proposition \texttt{TwoGameSolver}, is
\cref{thm:twoblock-time}, and \texttt{R0062}, the proposition \texttt{RoundGameSolver}, is
\cref{thm:rounds}. Both are theorems about Mathlib \texttt{TM0} machines, the first in the encoding
of \cref{thm:algorithm} and the second in the encoding of round instances, and their proofs are in the
modules \texttt{Game}, \texttt{Prefix}, \texttt{Sweep}, \texttt{Driver} and \texttt{Alternation} of
the batch.
\end{itemize}
Later batches contain copies of the earlier files they use, so the same lemma may be listed in
several batches in \cref{app:lean}.

The second part consists of two Lake projects of the repository of this paper \cite{li2026math}.
Two projects are needed because \texttt{B0022} carries its own copies of parts of \texttt{B0012} and
\texttt{B0013} under the same module names. The project
\href{https://github.com/yifen9/math/tree/main/papers/P0001/lean}{\texttt{papers/P0001/lean}} requires
the batches \texttt{B0007}, \texttt{B0012} and \texttt{B0013} at the commit above. Its file
\texttt{P0001/Theorems.lean} derives the theorems of these batches under the names
\texttt{thm\_algorithm}, \texttt{thm\_reduction}, \texttt{thm\_kernel}, \texttt{thm\_twoblock},
\texttt{thm\_fourblock}, \texttt{thm\_or}, \texttt{thm\_testsets} and \texttt{thm\_cores}, and the
width-three statements as \texttt{prop\_outer\_cert}, \texttt{cor\_width\_three\_upper},
\texttt{prop\_width\_three\_lower} and \texttt{prop\_width\_three\_or}. The file
\texttt{P0001/Additions.lean} proves the bridging corollaries \cref{cor:or-order},
\cref{cor:projection}, \cref{cor:or-upper}, \cref{cor:width-three-upper} and
\cref{cor:width-three-general} as \texttt{thm\_or\_order}, \texttt{rem\_projection},
\texttt{cor\_or\_upper}, \texttt{cor\_width\_three\_upper\_sum} and \texttt{rem\_width\_three}, and
\cref{cor:minimal-pair} as \texttt{cor\_minimal\_pair}. The file \texttt{P0001/Complexity.lean}
proves \cref{cor:sh} as \texttt{cor\_sh}, a theorem about Mathlib \texttt{TM0} machines in the
encoding of \cref{thm:algorithm}, with its proof \texttt{four\_block\_sh} in \texttt{P0001/SH.lean},
which also contains the envelope \texttt{envelope} and the bounds \texttt{envelope\_power} and
\texttt{power\_scale}. Its statement \texttt{FourBlockSH} is in \texttt{P0001/Statements.lean},
together with \texttt{SparseSH}, which is Hypothesis (S'), \texttt{PowerBound}, which is the power
bound $\mathrm{PB}_r$ used in \cref{def:sparse}, and \texttt{MinimalPair}. The derivation of Hypothesis
(S') from SH and the extension to multi-tape machines, explained after \cref{def:sparse} and
\cref{cor:sh}, are not formalised. The project
\href{https://github.com/yifen9/math/tree/main/papers/P0001/lean-solvers}{\texttt{papers/P0001/lean-solvers}}
requires only the batch \texttt{B0022}, and its file \texttt{P0001Solvers/Theorems.lean} derives
\cref{thm:twoblock-time,thm:rounds} from it as \texttt{thm\_twoblock\_time} and \texttt{thm\_rounds}.
The files \texttt{P0001/Verify.lean} and \texttt{P0001Solvers/Verify.lean} print the axioms on which
the theorems of the two projects depend, which are \texttt{propext}, \texttt{Classical.choice} and
\texttt{Quot.sound}.

\paragraph{Formulas and games.}
Variables are natural numbers and assignments are total maps $\N\to\texttt{Bool}$. Clauses are lists
of literals, so the width counts repeated literals, and a CNF formula is a list of clauses. Clause
sets are finite sets of lists, so two clauses that differ in the order of their literals count as
different clauses. The predicate \texttt{Lose} is $\Fal_P$, with a prefix a list of pairs of finite
sets. Blocks need not be disjoint, and later moves override earlier ones. In \texttt{B0012} the budget
for width~$3$ is stated with $\abs{X\cup V}\le k$, which equals $\abs X+\abs V$ in block order.

\paragraph{Differences of generality and representation.}
The following differences between the written statements and their formal counterparts remain. In
\cref{def:obstruction} the declaration \texttt{outer} of \texttt{B0007} is the finite set of
variables of the outer part $\out CV$, not the subsequence itself, and the subsequence enters the
formal length argument through the filter in \texttt{split\_length}. The formal proof of
\cref{lem:build} does not use the clause list of \cref{def:address}. It obtains a CNF formula from a
general translation of the conditions (A1) to (A7) into clauses of width~$3$
(\texttt{Address.encoded}, \texttt{Address.read\_matrix}), for the injection \texttt{Address.tag},
and the bound $\abs X+\abs V\le11m+7$ is \texttt{Address.cost}. The division in
\cref{lem:radius-three} and \cref{prop:width-three-or}(b) is division of natural numbers, and its
exactness is the observation after \cref{lem:radius-three}. The bijection $\mathrm{ix}$ of
\cref{def:negate} is \texttt{Wide.addr}, built from the Mathlib equivalences
\texttt{finProdFinEquiv} and \texttt{finFunctionFinEquiv}. The finite sets of assignments of
\cref{def:universal} are \texttt{Finset}s, and the set $\mathcal S$ of \cref{lem:lose-on} is given
by a list of seeds with a coverage hypothesis (\texttt{Alternation.lose\_on\_iff}). The recognition
of words of 3-CNF sources described after \cref{lem:codes} is not formalised. The formal programs for
\cref{def:solve,def:solve-two,def:solve-rounds} implement equivalent tests with combinators and
fallback decoders. In particular the program for \cref{thm:rounds} computes the number
\texttt{Alternation.oddCount}~$t$ of tags that are odd and below $2t$, whereas the parameter of the
theorem is the number \texttt{oddLabels} of odd tags, and the formal proof establishes the required
inequality between them (\texttt{Alternation.oddCount\_le}), also on illegal inputs. The answer complementation of \cref{lem:compose}
is carried out inside \texttt{SingleTape.transfer} in \texttt{TapeRate.lean}, not in the composition
theorem \texttt{SingleTape.Handoff.compose} itself.
\Cref{thm:kernel} states the bounds on clauses and active variables, the equivalence and the number
of plays, which are the conclusions of \texttt{PolyKernel}. Bit size and construction time are the
subject of \cref{rem:kernel-bits} only.

\paragraph{Machines and codes.}
The machine theorems are stated for a structure that packages a Mathlib
\texttt{Turing.TM0.Machine} over a finite alphabet $\Gamma$ and a finite set of states, with the
blank and the initial state as default elements, an embedding of \texttt{Bool} into $\Gamma$ whose
values are not blank, and an answer map from states to \texttt{Bool}. The machine starts from
\texttt{TM0.init} on the image of the input word. The predicate $\Halts(\mathsf m,w,b,T)$ says that
at most $T$ iterations of \texttt{TM0.step} reach a configuration on which \texttt{TM0.step} is
undefined and whose state has answer $b$, and $\Outputs$ asks instead that its tape be
\texttt{Tape.mk\textsubscript{1}} of the image of the output word. A step of \texttt{TM0} either
writes or moves. The codes are those of \cref{sec:codes}, built from framed lists and from numbers
written with Mathlib's \texttt{encodeNat}, least significant bit first. The number of existential
variables of an instance is the number of list entries tagged $\mathtt X$ or $\mathtt V$, or with an
odd tag, whether or not the formula uses them. On words, $\kappa$ and $\kappa_\circ$ are defined by
choosing a preimage of the code and are $0$ on words that encode no instance. The truth of an
instance is evaluated from the all-false assignment, which is irrelevant for legal instances.
Polynomials are elements of $\N[X]$, and the 3-CNF formulas of \cref{thm:reduction} are maps
$[M]\times[3]\to[n]\times\Bo$, with $n$ written in unary in their words. The Lean reduction claims
nothing about inputs that are not words of such formulas with $M\ge1$.

\paragraph{From algorithms to machines.}
The written proofs of the machine theorems analyse multi-tape algorithms
(\cref{lem:solve-time,lem:red-time}) and pass to one tape by the classical simulation
(\cref{lem:simulation}). These three lemmas are not formalised. The formal proofs take another route.
Algorithms are written in a first-order combinator language on binary-encoded data with an explicit
cost function (\texttt{Bits.Runs}), and the cost of the solver is bounded by a polynomial in
$\abs w+2^{s(w)}$ (\texttt{Register.run}), the bound of \cref{lem:solve-time}. Every such program is
compiled into a machine with four binary stacks (\texttt{Machine.Stack.lower}), and a four-stack
machine is simulated by a \texttt{TM0} machine with alphabet $(\texttt{Option Bool})^4$ whose cell
$i$ holds the $i$-th symbols of the four stacks (\texttt{SingleTape.model}). One stack step costs a
number of tape steps linear in the height of the stacks. The reduction is compiled in the same way
into a \texttt{TM0} machine that leaves its output on the tape (\texttt{SingleTape.transducer}), and
the composition of \cref{lem:compose} is \texttt{SingleTape.Handoff.join}, with the step bound
\texttt{SingleTape.Handoff.compose}. Accordingly
\cref{def:solve,def:red,def:solve-two,def:solve-rounds}, \cref{lem:solve-correct} and the complexity
claim of \cref{lem:codes} are formalised for the combinator programs named in \cref{app:lean}, not
for the multi-tape descriptions. Both routes give bounds of the form $q(\abs w+T(w))$, and the proofs
of the theorems use nothing more.

\section{Open questions}\label{sec:open}

\begin{enumerate}
\item Does the double-exponential lower bound of Grigorjew and Lampis extend to width~$3$, as they
conjecture \cite[Section~5]{grigorjew2026dqbf}?
\item What is the exact exponent of $k$ for $t\ge3$ rounds at fixed width? For one round it is
$d-1$ for $d\ge3$ under SH (\cref{thm:twoblock-time}, \cite[Corollary~1]{calabro2013exact},
\cite[proof of Theorem~2]{grigorjew2026dqbf} and \cite[Theorem~3.1]{mit2026eth}), and for two rounds it is $e=1+(d-1)(d-2)$ under SH
(\cref{thm:algorithm,cor:sh}). For $t$ rounds \cref{thm:rounds} gives the upper bound $d^t$, and
\cref{cor:sh}, applied after padding with empty rounds, excludes $2^{O(k^{e-\eps})}$ for every
$t\ge2$ and every $\eps>0$.
\item Is there a kernel for $t$ rounds with a number of clauses polynomial in $k$ of a degree that
does not grow with $t$? For $d\ge3$ the lower bound of Dell and van Melkebeek
\cite{dell2014satisfiability} excludes $O(k^{d-\eps})$ bits.
\item What is the exact maximum number of inputs of an OR encoding as in \cref{thm:or}(1) with $k$
auxiliary variables at width $d$? By \cref{rem:radius-strict} it is at most $R_d(k)-1$ for $d\ge2$ and
$k\ge1$. The constants of \cref{thm:fourblock} are also far apart, and their exact values are
open.
\end{enumerate}

\section*{Disclosure on AI Use}

AI systems were used in this work under the author's direction. The proofs were found and
formalised in Lean~4 with large language models, and the Lean kernel checked every formalised
statement. The text was drafted with Claude (Anthropic) from the formal proofs, and the literature
search and the reference list were prepared with its assistance. The author assumes responsibility
for all content.

\printbibliography

\appendix
\crefalias{section}{appendix}

\section{Correspondence with the Lean development}\label{app:lean}

Files under \texttt{B0007/}, \texttt{B0012/}, \texttt{B0013/} and \texttt{B0022/} belong to the
directories \texttt{batches/B0007}, \texttt{batches/B0012}, \texttt{batches/B0013} and
\texttt{batches/B0022} of \cite{clarelab2026math}. Files under \texttt{P0001/} belong to the
directory \texttt{papers/P0001/lean} and files under \texttt{P0001Solvers/} to the directory
\texttt{papers/P0001/lean-solvers} of \cite{li2026math}.

\begin{small}\raggedright
\begin{itemize}[leftmargin=8.5em,labelwidth=8em,labelsep=0.5em,align=left,itemsep=0.1em]
\item[\cref{thm:algorithm}] \path{thm_algorithm}, \path{TapeSolver}, \path{R0043}, \path{tape_solver}, \path{SingleTape.upper}, \path{Register.upper}, in \path{P0001/Theorems.lean}, \path{B0013/Statements/Basic.lean}, \path{B0013/Verify.lean}, \path{B0013/Results.lean}, \path{B0013/TapeUpper.lean}, \path{B0013/RegisterUpper.lean}
\item[\cref{thm:reduction}] \path{thm_reduction}, \path{TapeReduction}, \path{R0044}, \path{tape_reduction}, \path{SingleTape.transfer}, \path{SingleTape.transducer}, in \path{P0001/Theorems.lean}, \path{B0013/Statements/Basic.lean}, \path{B0013/Verify.lean}, \path{B0013/Results.lean}, \path{B0013/TapeRate.lean}, \path{B0013/BitsToTape.lean}
\item[\cref{def:sparse}] \path{SparseSH}, \path{PowerBound}, in \path{P0001/Statements.lean}
\item[\cref{cor:sh}] \path{cor_sh}, \path{FourBlockSH}, \path{four_block_sh}, \path{envelope}, \path{envelope_power}, \path{power_scale}, in \path{P0001/Complexity.lean}, \path{P0001/Statements.lean}, \path{P0001/SH.lean}
\item[\cref{thm:rounds}] \path{thm_rounds}, \path{RoundGameSolver}, \path{R0062}, \path{Alternation.solver}, \path{Alternation.reach_le}, \path{Alternation.count_eq}, in \path{P0001Solvers/Theorems.lean}, \path{B0022/Statements/Main.lean}, \path{B0022/Verify.lean}, \path{B0022/Alternation.lean}
\item[\cref{thm:kernel}] \path{thm_kernel}, \path{PolyKernel}, \path{R0038}, \path{Kernel.poly_kernel}, \path{Kernel.kernel}, \path{Kernel.equivalent}, \path{Kernel.size}, \path{Kernel.active}, \path{Kernel.trim_plays}, in \path{P0001/Theorems.lean}, \path{B0012/Statements/Basic.lean}, \path{B0012/Verify.lean}, \path{B0012/Kernel.lean}
\item[\cref{thm:twoblock}] \path{thm_twoblock}, \path{FailedCylinder}, \path{R0022}, \path{failed_cylinder}, in \path{P0001/Theorems.lean}, \path{B0007/Statements/Basic.lean}, \path{B0007/Verify.lean}, \path{B0007/Failed.lean}
\item[\cref{thm:twoblock-time}] \path{thm_twoblock_time}, \path{TwoGameSolver}, \path{TwoBlocks}, \path{TwoGameTrue}, \path{TwoGameAccepts}, \path{R0061}, \path{solver}, \path{count_budget}, in \path{P0001Solvers/Theorems.lean}, \path{B0022/Statements/Main.lean}, \path{B0022/Verify.lean}, \path{B0022/Game.lean}
\item[\cref{thm:fourblock}] \path{thm_fourblock}, \path{SharpWidth}, \path{R0041}, \path{sharp_width}, \path{Wide.sharp}, in \path{P0001/Theorems.lean}, \path{B0013/Statements/Basic.lean}, \path{B0013/Verify.lean}, \path{B0013/Results.lean}, \path{B0013/WideSharp.lean}
\item[\cref{thm:or}] \path{thm_or}, \path{OrBound}, \path{R0024}, \path{or_lower}, \path{WideOr}, \path{R0042}, \path{wide_or}, \path{Wide.disjunction}, \path{Wide.disjunction_spec}, in \path{P0001/Theorems.lean}, \path{B0007/Statements/Basic.lean}, \path{B0007/Verify.lean}, \path{B0007/OrBound.lean}, \path{B0013/Statements/Basic.lean}, \path{B0013/Verify.lean}, \path{B0013/Results.lean}, \path{B0013/WideSharp.lean}
\item[\cref{def:basic}] \path{Literal}, \path{CNF}, \path{Assignment}, \path{eval}, \path{Width}, \path{Holds}, \path{ClauseSet}, \path{vars}, \path{Miss}, in \path{B0013/Statements/Basic.lean}
\item[\cref{def:override}] \path{put}, \path{step}, in \path{B0013/Statements/Basic.lean}
\item[\cref{def:completion}] \path{Completes}, in \path{B0007/Statements/Basic.lean}
\item[\cref{def:radius}] \path{radius}, in \path{B0007/Statements/Basic.lean}
\item[\cref{def:prefix}] \path{Block}, \path{scope}, \path{exist}, \path{Lose}, in \path{B0012/Statements/Basic.lean}
\item[\cref{def:fails}] \path{remaining}, \path{Fails}, in \path{B0013/Statements/Basic.lean}
\item[\cref{def:budget}] \path{Ordered}, \path{Budget}, in \path{B0013/Statements/Basic.lean}
\item[\cref{lem:layers}] \path{layers}, \path{layers_eq}, in \path{B0007/Layers.lean}, \path{B0012/Layers.lean}, \path{B0013/Layers.lean}
\item[\cref{lem:layer-count}] \path{layer_count}, in \path{B0007/Layers.lean}, \path{B0012/Layers.lean}, \path{B0013/Layers.lean}
\item[\cref{lem:layer-bound}] \path{layer_bound}, in \path{B0012/Layers.lean}, \path{B0013/Layers.lean}
\item[\cref{cor:radius-order}] \path{count_order}, in \path{B0012/Layers.lean}, \path{B0013/Layers.lean}
\item[\cref{lem:private-rows}] \path{private_rows_bound}, \path{row}, \path{monomials}, \path{row_mem}, \path{supports}, in \path{B0007/PrivateRows.lean}, \path{B0012/PrivateRows.lean}, \path{B0013/PrivateRows.lean}
\item[\cref{cor:minimal-pair}] \path{cor_minimal_pair}, \path{MinimalPair}, in \path{P0001/Additions.lean}, \path{P0001/Statements.lean}
\item[\cref{def:obstruction}] \path{Obstruction}, \path{Active}, \path{Impossible}, \path{inner}, \path{outer}, \path{pins}, in \path{B0007/Cylinder.lean}
\item[\cref{lem:obstruction}] \path{obstruction}, in \path{B0007/Cylinder.lean}
\item[\cref{lem:unique-test}] \path{Obstruction.unique_test}, \path{Obstruction.injective}, in \path{B0007/Cylinder.lean}
\item[\cref{lem:blocks}] \path{Obstruction.outside}, \path{Obstruction.blocks}, in \path{B0007/Cylinder.lean}
\item[\cref{lem:sharp}] \path{Obstruction.sharp}, \path{pins_le_sum}, \path{split_length}, \path{projectRows}, in \path{B0007/Failed.lean}, \path{B0007/PinBound.lean}
\item[\cref{cor:projection}] \path{rem_projection}, in \path{P0001/Additions.lean}
\item[\cref{cor:or-order}] \path{thm_or_order}, in \path{P0001/Additions.lean}
\item[\cref{lem:mask}] \path{mask}, \path{step_off}, in \path{B0012/Game.lean}, \path{B0013/Game.lean}
\item[\cref{cor:lift}] \path{lift_loss}, \path{monotone}, in \path{B0012/Game.lean}, \path{B0013/Game.lean}
\item[\cref{lem:witness}] \path{witness}, in \path{B0012/Game.lean}, \path{B0013/Game.lean}
\item[\cref{lem:copy}] \path{copy_loss}, \path{mem_vars}, in \path{B0012/Game.lean}, \path{B0013/Game.lean}
\item[\cref{lem:outside}] \path{outside}, in \path{B0012/Game.lean}, \path{B0013/Game.lean}
\item[\cref{lem:trim}] \path{Kernel.trim_iff}, in \path{B0012/Kernel.lean}
\item[\cref{lem:bunch}] \path{bunch}, in \path{B0012/Core.lean}, \path{B0013/Core.lean}
\item[\cref{lem:vars-bound}] \path{vars_bound}, in \path{B0012/Core.lean}
\item[\cref{lem:barrier}] \path{private_barrier}, \path{front}, \path{base}, \path{barrier}, in \path{B0012/Core.lean}, \path{B0013/Core.lean}
\item[\cref{lem:barrier-bound}] \path{barrier_bound}, in \path{B0012/Core.lean}
\item[\cref{def:bound}] \path{bound}, in \path{B0012/Statements/Basic.lean}
\item[\cref{prop:extend-core}] \path{extend_core}, \path{CoreBound}, in \path{B0012/Core.lean}
\item[\cref{prop:small-core}] \path{small_core}, in \path{B0012/Core.lean}
\item[\cref{thm:cores}] \path{thm_cores}, \path{SmallCores}, \path{R0037}, \path{small_cores}, \path{shared_pins}, in \path{P0001/Theorems.lean}, \path{B0012/Statements/Basic.lean}, \path{B0012/Verify.lean}, \path{B0012/Core.lean}
\item[\cref{def:kernel}] \path{Plain}, \path{accept}, \path{pack}, \path{reduce}, \path{trim}, \path{plays}, in \path{B0012/Statements/Basic.lean}
\item[\cref{lem:cap-insert}] \path{Kernel.Cap.inserted}, \path{Kernel.supersets}, \path{Kernel.Cap}, in \path{B0012/Pack.lean}
\item[\cref{lem:cap-size}] \path{Kernel.Cap.size}, in \path{B0012/Pack.lean}
\item[\cref{lem:cap-free}] \path{Kernel.Cap.free}, in \path{B0012/Pack.lean}
\item[\cref{lem:discarded}] \path{Kernel.discarded}, in \path{B0012/Pack.lean}
\item[\cref{lem:plain}] \path{Kernel.plain_iff}, in \path{B0012/Pack.lean}
\item[\cref{lem:represents}] \path{Kernel.represents}, \path{Kernel.Represents}, in \path{B0012/Pack.lean}
\item[\cref{lem:swap}] \path{Kernel.swap}, \path{Kernel.forbidden}, in \path{B0012/Kernel.lean}
\item[\cref{lem:shrink}] \path{Kernel.shrink}, in \path{B0012/Kernel.lean}
\item[\cref{lem:last-obstruction}] \path{last_obstruction}, in \path{B0012/Outer.lean}, \path{B0013/Outer.lean}
\item[\cref{def:critical}] \path{Critical}, in \path{B0012/Outer.lean}, \path{B0013/Outer.lean}
\item[\cref{lem:dead}] \path{Critical.dead}, in \path{B0012/Outer.lean}, \path{B0013/Outer.lean}
\item[\cref{lem:touches}] \path{Critical.touches}, in \path{B0012/Outer.lean}, \path{B0013/Outer.lean}
\item[\cref{lem:critical-barriers}] \path{Critical.barriers}, in \path{B0012/Outer.lean}, \path{B0013/Outer.lean}
\item[\cref{lem:group}] \path{group_bound}, \path{mixed}, in \path{B0012/Outer.lean}, \path{B0013/Outer.lean}
\item[\cref{lem:pin-count}] \path{Critical.pin_count}, \path{outerRadius}, in \path{B0012/Outer.lean}, \path{B0013/Outer.lean}
\item[\cref{prop:outer-pins}] \path{outer_pins}, in \path{B0012/Outer.lean}, \path{B0013/Outer.lean}
\item[\cref{lem:outer-order}] \path{outer_order}, in \path{B0012/Cubic.lean}, \path{B0013/OuterOrder.lean}
\item[\cref{prop:outer-cert}] \path{prop_outer_cert}, \path{FailedMoves}, \path{R0039}, \path{outer_certificates}, in \path{P0001/Theorems.lean}, \path{B0012/Statements/Basic.lean}, \path{B0012/Verify.lean}, \path{B0012/Cubic.lean}
\item[\cref{lem:ceiling}] \path{Wide.ceiling}, in \path{B0013/WideSharp.lean}
\item[\cref{lem:ladder}] \path{Address.chain}, \path{Address.select}, \path{Address.reach}, \path{Address.point}, \path{Address.chosen}, \path{Address.has_point}, in \path{B0012/AddressTiny.lean}, \path{B0012/AddressGame.lean}, \path{B0013/Address.lean}
\item[\cref{def:gadget}] \path{Wide.startRows}, \path{Wide.guardRows}, \path{Wide.tableRows}, \path{Wide.witnessRows}, \path{Wide.groupRows}, \path{Wide.dataRows}, \path{Wide.emit}, \path{Wide.Wire}, \path{Wide.Choice}, \path{Wide.Tables}, \path{Wide.Proof}, in \path{B0013/WideEmit.lean}, \path{B0013/WideGame.lean}
\item[\cref{lem:pointer-game}] \path{Wide.game}, \path{Wide.win}, \path{Wide.certify}, \path{Wide.sound}, \path{Wide.Check}, \path{Wide.Ready}, \path{Wide.Explain}, \path{Wide.sat_emit}, in \path{B0013/WideTruth.lean}, \path{B0013/WideGame.lean}, \path{B0013/WideEmit.lean}
\item[\cref{lem:gadget-count}] \path{Wide.emit_cost}, \path{Wide.costs}, \path{Wide.nvars_eq}, \path{Wide.rows}, \path{Wide.linear}, \path{Wide.row_bound}, in \path{B0013/WideSize.lean}, \path{B0013/WideCount.lean}
\item[\cref{lem:bridge}] \path{Wide.ordered}, \path{Wide.scope_eq}, \path{Wide.closed}, \path{Wide.within}, \path{Wide.region_card}, \path{Wide.charged}, \path{Wide.lift}, \path{Wide.projection}, \path{Wide.suffix}, \path{Wide.fails}, \path{Wide.four}, in \path{B0013/WideIndex.lean}, \path{B0013/WideCount.lean}, \path{B0013/WideBridge.lean}
\item[\cref{lem:floor}] \path{Wide.floor}, in \path{B0013/WideSharp.lean}
\item[\cref{cor:or-upper}] \path{cor_or_upper}, in \path{P0001/Additions.lean}
\item[\cref{cor:width-three-upper}] \path{cor_width_three_upper_sum}, \path{cor_width_three_upper}, \path{FailedMoves}, \path{R0039}, \path{width_three}, \path{upper}, \path{cubic}, in \path{P0001/Additions.lean}, \path{P0001/Theorems.lean}, \path{B0012/Statements/Basic.lean}, \path{B0012/Verify.lean}, \path{B0012/Cubic.lean}
\item[\cref{lem:radius-three}] \path{radius_three}, in \path{B0012/Sharp.lean}
\item[\cref{def:address}] \path{Addr}, \path{Track}, \path{Early}, \path{Cell}, \path{Late}, \path{Var}, \path{chain}, \path{select}, \path{early}, \path{challenge}, \path{check}, \path{input}, \path{first}, \path{table}, \path{last}, in \path{B0012/AddressMatrix.lean}
\item[\cref{lem:address-game}] \path{yes}, \path{only}, \path{bypass_ok}, \path{bypass}, \path{normal}, \path{point}, \path{chosen}, \path{location}, \path{loc}, in \path{B0012/AddressGame.lean}
\item[\cref{lem:build}] \path{build}, \path{read_matrix}, \path{lift}, \path{encoded}, \path{one}, \path{two}, \path{three}, \path{every}, \path{tag}, \path{injective}, \path{outerBits}, \path{selectors}, \path{query}, \path{inputs}, \path{cost}, \path{separate}, \path{ordered}, in \path{B0012/AddressLower.lean}, \path{B0012/AddressIndex.lean}, \path{B0012/AddressMatrix.lean}, \path{B0012/AddressTiny.lean}, \path{B0012/Sharp.lean}
\item[\cref{lem:necessary}] \path{lower}, \path{Address.necessary}, in \path{B0012/AddressLower.lean}, \path{B0012/Sharp.lean}
\item[\cref{prop:width-three-lower}] \path{prop_width_three_lower}, \path{FailedMoves}, \path{R0039}, \path{cubic_sharp}, \path{failed_moves}, in \path{P0001/Theorems.lean}, \path{B0012/Statements/Basic.lean}, \path{B0012/Verify.lean}, \path{B0012/Sharp.lean}
\item[\cref{prop:width-three-or}] \path{prop_width_three_or}, \path{OrEncoding}, \path{R0040}, \path{or_encoding}, in \path{P0001/Theorems.lean}, \path{B0012/Statements/Basic.lean}, \path{B0012/Verify.lean}, \path{B0012/Sharp.lean}
\item[\cref{cor:width-three-general}] \path{rem_width_three}, in \path{P0001/Additions.lean}
\item[\cref{def:round-instance}] \path{LabelledInstance}, \path{labelledWord}, \path{labelBlock}, \path{labelPrefix}, \path{LabelLegal}, \path{RoundGameTrue}, \path{oddLabels}, \path{decodedOdd}, \path{RoundGameAccepts}, in \path{B0022/Statements/Main.lean}
\item[\cref{lem:codes}] \path{Bits.Format.get_put}, \path{decode_eq_some}, \path{encode_injective}, \path{Raw.encode_eq}, in \path{B0013/Binary.lean}, \path{B0013/Raw.lean}
\item[\cref{def:universal}] \path{UniversalOn}, in \path{B0007/TestFamily.lean}, \path{B0013/Radii.lean}
\item[\cref{lem:good}] \path{exists_good}, \path{nonzero}, in \path{B0007/Universal.lean}, \path{B0013/Powers.lean}
\item[\cref{lem:independent}] \path{independent_of_good}, \path{Powers.exists_independent}, in \path{B0007/Universal.lean}, \path{B0013/Powers.lean}
\item[\cref{lem:interpolate}] \path{interpolate}, in \path{B0007/Universal.lean}, \path{B0013/Powers.lean}
\item[\cref{lem:scaled}] \path{scaled_surjective}, in \path{B0007/Universal.lean}
\item[\cref{lem:family}] \path{exists_family}, \path{row}, \path{rows}, in \path{B0007/Universal.lean}
\item[\cref{prop:test-family}] \path{test_family}, \path{asAssignment}, in \path{B0007/TestFamily.lean}
\item[\cref{thm:testsets}] \path{thm_testsets}, \path{TwoBlocks}, \path{R0023}, \path{two_blocks}, in \path{P0001/Theorems.lean}, \path{B0007/Statements/Basic.lean}, \path{B0007/Verify.lean}, \path{B0007/TwoBlocks.lean}
\item[\cref{def:lfsr}] \path{Register.dot}, \path{Register.advance}, \path{Register.read}, \path{Register.stream}, \path{Register.family}, in \path{B0013/RegisterBits.lean}, \path{B0013/RegisterWords.lean}
\item[\cref{lem:lfsr}] \path{Register.follows}, \path{Register.dot_eq}, in \path{B0013/RegisterCover.lean}, \path{B0013/RegisterBits.lean}
\item[\cref{lem:recurrence}] \path{Register.recurrence}, in \path{B0013/RegisterSpan.lean}
\item[\cref{lem:realize}] \path{Register.realize}, \path{Register.rows}, \path{Register.generated}, in \path{B0013/RegisterCover.lean}, \path{B0013/RegisterWords.lean}
\item[\cref{lem:outer-rows}] \path{outer_rows}, in \path{B0013/Radii.lean}
\item[\cref{lem:inner-rows}] \path{inner_rows}, in \path{B0013/Radii.lean}
\item[\cref{prop:two-radii}] \path{two_radii}, \path{Four}, \path{four_semantics}, in \path{B0013/Radii.lean}
\item[\cref{lem:reply}] \path{Register.reply}, \path{Register.ordinary}, in \path{B0013/RegisterGame.lean}
\item[\cref{lem:sufficient}] \path{Register.sufficient}, \path{Register.enough}, in \path{B0013/RegisterBudget.lean}
\item[\cref{def:miss}] \path{Register.Misses}, in \path{B0013/RegisterGame.lean}
\item[\cref{prop:complete}] \path{Register.complete}, in \path{B0013/RegisterGame.lean}
\item[\cref{def:solve}] \path{Register.load}, \path{Register.solve}, \path{Register.check}, \path{Register.judge}, \path{Register.challenge}, \path{Register.leaf}, \path{Register.atBit}, \path{Register.level}, \path{Register.pairs}, in \path{B0013/RegisterRun.lean}, \path{B0013/RegisterJudge.lean}, \path{B0013/RegisterLeaf.lean}, \path{B0013/RegisterWords.lean}
\item[\cref{lem:solve-correct}] \path{Register.solve_iff}, \path{Register.judge_iff}, \path{Register.challenge_iff}, \path{Register.leaf_ok}, \path{Raw.language_iff}, in \path{B0013/RegisterRun.lean}, \path{B0013/RegisterJudge.lean}, \path{B0013/RegisterLeaf.lean}, \path{B0013/Raw.lean}
\item[\cref{lem:scale}] \path{Register.scale_poly}, in \path{B0013/RegisterUpper.lean}
\item[\cref{lem:scale-word}] \path{Register.scale_word}, \path{Register.digits}, \path{count_eq}, in \path{B0013/RegisterUpper.lean}, \path{B0013/Results.lean}
\item[\cref{lem:sufficient-two}] \path{twoStrength}, \path{twoStrength_le}, \path{depth_enough}, in \path{B0022/Game.lean}
\item[\cref{lem:complete-two}] \path{misses_iff}, \path{tail_step}, \path{reply}, \path{ordinary}, in \path{B0022/Game.lean}
\item[\cref{def:solve-two}] \path{twoJudge}, \path{twoBlocks}, \path{spread}, \path{solve}, \path{machine}, \path{accepts_iff}, in \path{B0022/Game.lean}, \path{B0022/Driver.lean}
\item[\cref{lem:lose-on}] \path{Alternation.LoseOn}, \path{Alternation.lose_on_iff}, \path{Alternation.bound_mono}, in \path{B0022/Prefix.lean}
\item[\cref{lem:bound-le}] \path{Alternation.growth}, \path{Alternation.bound_le}, in \path{B0022/Prefix.lean}
\item[\cref{def:solve-rounds}] \path{Alternation.verdict}, \path{Alternation.admits}, \path{Alternation.reach}, \path{Alternation.sweep}, \path{Alternation.accepts_iff}, \path{Alternation.sweep_lose}, in \path{B0022/Alternation.lean}, \path{B0022/Sweep.lean}
\item[\cref{lem:side}] \path{Wide.side}, \path{Wide.side_pos}, \path{Wide.capacity}, \path{Wide.padding}, in \path{B0013/WideReduction.lean}
\item[\cref{def:negate}] \path{Wide.index}, \path{Wide.onto}, \path{Wide.negate}, in \path{B0013/WideReduction.lean}
\item[\cref{lem:negation}] \path{Wide.negation}, in \path{B0013/WideReduction.lean}
\item[\cref{def:instance}] \path{Wide.colour}, \path{Wide.labels}, \path{Wide.packet}, in \path{B0013/WidePacket.lean}
\item[\cref{lem:instance}] \path{Wide.valid}, \path{Wide.heads}, \path{Wide.tails}, \path{Wide.packet_budget}, \path{exponent_cost}, in \path{B0013/WidePacket.lean}, \path{B0013/WideBits.lean}
\item[\cref{lem:reduction-size}] \path{Wide.dimension}, \path{Wide.clause_bits}, \path{Wide.formula_bits}, \path{Wide.packet_bits}, \path{Wide.scale}, \path{Wide.charge}, \path{Raw.bit_length}, in \path{B0013/WideBits.lean}, \path{B0013/Raw.lean}
\item[\cref{def:red}] \path{Wide.Uniform.implementation}, \path{emitProgram}, in \path{B0013/UniformCompiler.lean}, \path{B0013/UniformData.lean}
\item[\cref{lem:compose}] \path{SingleTape.Handoff.join}, \path{SingleTape.Handoff.compose}, \path{SingleTape.transfer}, in \path{B0013/TapeHandoff.lean}, \path{B0013/TapeRate.lean}
\end{itemize}
\end{small}

\end{document}